\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,textwidth=6.12in,textheight=8.9in,centering,headheight=15pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\hypersetup{pdftitle={The GNRS conjecture via prescribed heights},
  pdfsubject={Embeddings of minor-free graph metrics into L1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\HC}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\newcommand{\sfile}[1]{\texttt{#1.tex}}
\allowdisplaybreaks[1]

\begin{document}
\title[The GNRS conjecture via prescribed heights]{The GNRS conjecture via prescribed heights}
\author[Andrew Kim]{Contributed by Andrew Kim}
\hypersetup{pdfauthor={Andrew Kim}}
\date{}
\begin{abstract}
We prove that for every finite graph $H$, the shortest-path metrics of
finite connected graphs excluding $H$ as a minor embed into real $\ell_1$
with distortion bounded in terms of $H$ alone. Edge lengths may be arbitrary
positive real numbers. We prove a stronger statement about measures on
oriented cuts. Given any real $1$-Lipschitz function $h$, the mass of cuts containing
$x$ can be prescribed to equal $h(x)$ up to a common additive constant,
while the mass separating each pair lies between a uniform positive
multiple of its distance and the distance itself. The planar argument
uses the column construction and separation estimate of the OpenAI
planar preprint. We derive a bound on the union of directed separations,
then change lengths near selected endpoints and control the loss on
walks minimizing a signed cost. Separately we prove that the planar
prescribed-height theorem implies its analogue for every proper
minor-closed class. This reduction uses submodular comparison on
intersections and a refinement of the scalar lists of the OpenAI
treewidth preprint. Its constants are independent of the number of
pieces. The proof was found by GPT-6.3 Astra.
\end{abstract}
\maketitle

\noindent\textbf{AI disclosure.} GPT-6.3 Astra developed the ideas, solved the problem, and wrote most
of the Lean formalization and of this manuscript. Opus~5.6 completed
part of the Lean formalization. Fable~5.2 gave feedback on the exposition.

\section{Introduction}\label{sec:intro}

How well can a graph metric be represented by cuts? A cut separates a
pair at unit cost if the pair lies on opposite sides, and at zero cost
otherwise. A nonnegative linear combination of these costs is precisely
an $L_1$ distance on a finite set. Gupta, Newman, Rabinovich and
Sinclair~\cite{GNRS} conjectured that one can approximate all distances
in a graph by such a combination with bounded distortion whenever the
graph belongs to a fixed proper minor-closed class.

\begin{theorem}[GNRS]\label{thm:gnrs}
For every finite simple graph $H$ there is a constant $1\le C_H<\infty$
with the following property. Let $G$ be a nonempty finite connected
undirected simple graph with no $H$ minor. Give its edges arbitrary
positive real lengths and write $d$ for the shortest-path distance.
There are a finite set $I$ and a map $f\colon V(G)\to\ell_1^I(\mathbb R)$
such that, for all $x,y\in V(G)$,
\[
                 d(x,y)\le \|f(x)-f(y)\|_1\le C_H d(x,y).
\]
\end{theorem}

The minor relation ignores edge lengths. Each vertex of $H$ is represented
by a nonempty connected set in $G$. These sets are pairwise disjoint,
and every edge of $H$ requires an edge between the corresponding sets.
In particular, $H$ may be disconnected and may have isolated vertices.
For empty $H$ the theorem is vacuous, since every graph contains the empty minor.
Every proper minor-closed class omits some finite $H$.

The same bound with the same constant holds when edges may have length zero, although $d$
may then vanish on distinct vertices. Contract each connected component of
the subgraph formed by the edges of length zero, discard loops, and keep the shortest edge
between each pair of new vertices. Walks project to the
new graph and lift back along edges of length zero, so distances are preserved. The new graph is
a minor of $G$ and therefore excludes $H$. All its lengths are positive.
Theorem~\ref{thm:gnrs} embeds it, and all vertices of a component take the
same image.

\smallskip
\noindent\emph{Flows and cuts.}
For a fixed connected graph with at least two vertices, the
worst $L_1$ distortion over all positive lengths
equals the worst fractional multicommodity flow--cut gap over
capacities and demands~\cite[Theorem~3.2]{GNRS}. Thus the same
constant measures how well cuts detect a bottleneck for routing
many commodities at once. The connection between embeddings and
multicommodity flow was developed by Linial, London and
Rabinovich~\cite{LLR} and Aumann and Rabani~\cite{AR}.
For planar graphs a sharp special case goes back to Okamura and
Seymour~\cite{OS}. When the terminals lie on one face, their metric
admits an isometric $L_1$ embedding~\cite{HST}.

\smallskip
\noindent\emph{Which graph metrics admit a uniform bound?}
Building on the decompositions of Klein, Plotkin and Rao~\cite{KPR},
Rao~\cite{Rao} obtained distortion $O(\sqrt{\log n})$ for planar
graphs on $n$ vertices via Euclidean space. The intermediate space
matters. Start with an edge and repeatedly replace every edge by two
parallel paths of two edges each. The resulting diamond graphs
require Euclidean distortion
$\Omega(\sqrt{\log n})$~\cite{NR}, yet they are series-parallel.
Gupta et al.~\cite{GNRS} proved a uniform $L_1$ bound for the whole
series-parallel class. The sharp bound is two, by Chakrabarti,
Jaffe, Lee and Vincent~\cite{CJLV} and Lee and
Raghavendra~\cite{LR}. Uniform bounds also hold at fixed
outerplanarity~\cite{CGNRS} and at fixed pathwidth~\cite{LStree}.

\smallskip
\noindent\emph{Gluing.}
A different question asks whether the bound survives repeated
identification along cliques. For example, Chakrabarti et
al.~\cite{CJLV} treated arbitrary $2$-sums of copies of $K_4$.
Lee and Poore~\cite{LP} characterized distortion under $2$-sums in
terms of constrained embeddings of the pieces. Here the constraints
will be imposed on cuts. To see what can be passed from one piece
to the next, we begin by distinguishing the two sides of a cut.

\smallskip
\noindent\emph{Edge sums and prescribed heights.}
Partial results toward the general case were given by Cinna Davis using
OpenAI Codex~\cite{SC} on December 14, 2026. These results
give bounded distortion for graphs assembled along vertices and edges from
pieces whose components have bounded orientable genus after deleting at most
one vertex. The same work formulates the prescribed-height property for
planar graphs and shows it is equivalent to bounded distortion for edge sums
of pieces with any fixed genus and any fixed number of apices. It leaves that
property open. Our approach starts from this formulation.
Theorem~\ref{thm:planar} proves it for planar graphs, and
Theorem~\ref{thm:height} extends it to every proper minor-closed class.
Lemmas~\ref{lem:hit}, \ref{lem:center} and~\ref{lem:loc} adapt constructions
from~\cite{SC}, and Lemma~\ref{lem:radial} uses its observation about exact
root distances.

\subsection{Prescribing the mass on one side of a cut}
Let $V$ be a finite set. A \emph{law} is a finite nonnegative measure
$\mu$ on $2^V$, with no normalization of its total mass. We regard a set
$S$ as the binary row $(\one_S(x))_{x\in V}$ and put
\[
 m_\mu(x)=\int\one_S(x)\,d\mu(S),\qquad
 D_\mu(x,y)=\int|\one_S(x)-\one_S(y)|\,d\mu(S).
\]
We call $m_\mu(x)$ the one-mass at $x$ and $D_\mu$ the disagreement
distance. The law has \emph{height} $h$ if $m_\mu-h$ is constant.
Complementing a row preserves disagreement and reverses its contribution
to every height difference. This is why we keep the orientation.

\begin{definition}\label{def:height}
For $0<c\le1$ a connected graph has property $\HC(c)$ if, for every
positive weighting and every $1$-Lipschitz function $h\colon V\to\mathbb R$
for the resulting metric $d$, a single law of height $h$ satisfies
\begin{equation}\label{eq:height}
                  c d(x,y)\le D_\mu(x,y)\le d(x,y)
                     \qquad(x,y\in V).
\end{equation}
For a disconnected graph we require this on each component in its
intrinsic metric.
\end{definition}

\begin{theorem}[Prescribed heights]\label{thm:height}
For every finite simple graph $H$ there exists $c_H>0$ such that
every finite $H$-minor-free graph has property $\HC(c_H)$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:gnrs} from Theorem~\ref{thm:height}]
Take $h=0$ and put $f_S(x)=\mu(\{S\})\one_S(x)/c_H$ for $S\subseteq V$.
The $\ell_1$ distance of the images is $D_\mu(x,y)/c_H$, giving
$C_H=1/c_H$. A singleton admits the zero law and a constant map.
\end{proof}

The upper bound in \eqref{eq:height} has a useful equality case.
Write $A_x=\{S:x\in S\}$. Then
\begin{equation}\label{eq:directed}
 2\mu(A_x\setminus A_y)=D_\mu(x,y)+h(x)-h(y)
                       \le d(x,y)+h(x)-h(y).
\end{equation}
If $h(y)-h(x)=d(x,y)$, every row of positive mass that contains $x$
also contains $y$. For example, on a path on which $h$ rises by the
length of each edge, every such row restricts to a final interval.
The upper level sets of $h$ enforce this order, but they give zero distance
to every pair of equal height. The problem is to separate these pairs
while preserving all the forced implications.

On a tree we can realize the exact distance for every height. Root
the tree. For each edge of length $l$ from parent $x$ to child $y$,
delete it temporarily and distribute mass $l$ over the two sides.
Give the child's side $(l+h(y)-h(x))/2$ and the other side the
remaining mass. These two weights are nonnegative.
Only this edge's cuts affect the increment from $x$ to $y$, and the
total disagreement of any pair is the length of its unique path.
In a graph with cycles, separating the ends of one edge can affect
several others. Our construction must respect all their upper bounds.

\subsection{Two parts of the proof and their inputs}
Lee and Sidiropoulos~\cite[Theorems 1.6--1.8]{LS} related GNRS to
planar metrics and closure under repeated clique sums. We separate
the planar argument from the following implication.

\begin{theorem}[Reduction to planar prescribed heights]\label{thm:reduction}
Suppose there is a constant $c_{\rm pl}>0$ such that every finite
planar graph has $\HC(c_{\rm pl})$. Then for every finite simple graph $H$ all finite
$H$-minor-free graphs have $\HC(c_H)$, where $c_H>0$ depends only
on $H$ and $c_{\rm pl}$.
\end{theorem}

Sections~\ref{sec:assembly}--\ref{sec:surface} prove
Theorem~\ref{thm:reduction} independently of the planar construction.
They develop the scalar lists and reservations of the bounded-treewidth
preprint~\cite{OT}. We prove the order and variation estimates we need
there. An ordinary distortion bound on each piece would give no
control of the joint distribution of the bits on its intersections.
Prescribing a height lets us change edge lengths inside a piece while
retaining just this control.

Sections~\ref{sec:radial}--\ref{sec:planar} establish the planar
hypothesis. The external input is the specific construction in the
planar preprint~\cite{OP}, including its separation estimate.
We state the properties used in \sect{sub:chart} and check them
against the cited revision in \app{app:charts}. The new step is to
control a union of exceptional sets over a whole ball. From
Lemma~\ref{lem:radial} onward the proof of planar heights uses only
the stated radial law and padded partitions.

\smallskip
\noindent\emph{The planar argument.}
For a radial height $\bar h$ we first bound the mass of rows that drop
from $x$ to \emph{some} $y$ with $d(x,y)+\bar h(x)-\bar h(y)\le r$.
The bound is linear in $r$. It allows us to remove a controlled
amount of mass at each vertex to change the prescribed height.
Minimizing a maximum over suffixes of a walk then gives a local
separation criterion (Lemma~\ref{lem:suffix}).

Different pairs may satisfy the criterion at different scales.
We process pairs in decreasing order of distance. A pair whose
larger scales already offer enough successful tests needs no new
center. At the other centers we shorten the metric locally.
The key estimate, Lemma~\ref{lem:loss}, bounds the length lost by a
minimizing walk. A walk meeting many selected neighborhoods would
have many running maxima of suitable functions on short subarcs.
Each such maximum supplies a successful test for a nearby smaller
pair. The selection rule bounds the total weight of these tests. We prove the
estimate even for a signed cost that rewards uphill motion. Its
potentials preserve the direction of every tight edge. A common
random shift then combines the local laws at all scales.

\smallskip
\noindent\emph{Assembly.}
Suppose two pieces meet on a clique $A$. Gluing requires the same
measure on all $2^{|A|}$ patterns there. Instead of prescribing this
measure in advance, we keep an upper bound for it in the order
defined by submodular tests. Partial minimization preserves
submodularity, so this bound extends from $A$ to a whole piece.
We apply the extension separately for each random perturbation,
before averaging. The resulting fluctuations of the one-masses
give the lower bound. A second argument keeps certain scalar sweeps
unchanged along paths of the decomposition tree and estimates
distances to the intervening separators. Together these give
Theorem~\ref{thm:assembly} with constants independent of the depth.

\smallskip
\noindent\emph{Surfaces and vortices.}
For a sphere with one vortex, contracting the planar part onto
the perimeter produces a bounded-treewidth approximation on the
vortex. To extend a law from this subset we prove a strengthened
treewidth theorem controlling both variation on balls and order on
pairs with large height increase. A cut along a bounded number of
shortest paths in the ambient graph reduces the general surface
case to this one. We finish by applying the graph minor structure
theorem to the original graph. Figure~\ref{fig:proof}
summarizes the dependencies.

\clearpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  every node/.style={align=center,font=\small,inner xsep=2pt,inner ysep=3pt},
  dep/.style={-{Stealth[length=4.5pt]},thin,shorten >=1pt,shorten <=1pt}]
\node (radial) at (-5.0,0) {Suffix criterion\\Lemma~\ref{lem:suffix}};
\node (width) at (0,0) {Bounded treewidth\\Theorem~\ref{thm:width}};
\node (lift) at (5.0,0) {Submodular extension\\Lemma~\ref{lem:lift}};
\node (retire) at (2.5,1.55) {Retirement estimate\\Lemma~\ref{lem:retire}};
\node (planar) at (-5.0,-1.55) {Planar heights\\Theorem~\ref{thm:planar}};
\node (ext) at (0,-1.55) {Terminal extension\\Lemma~\ref{lem:extend}};
\node (term) at (-5.0,-3.1) {Planar terminal\\contraction~\cite{CCLMST}};
\node (vortex) at (0,-3.1) {One vortex on the sphere\\Lemma~\ref{lem:sphere}};
\node (core) at (0,-4.65) {Surface reduction\\Proposition~\ref{prop:surface}};
\node (asm) at (5.0,-4.65) {Assembly\\Theorem~\ref{thm:assembly}};
\node (main) at (2.5,-6.2) {\textbf{Prescribed heights}\\Theorem~\ref{thm:height}};
\draw[dep] (radial) -- (planar);
\draw[dep] (width) -- (ext);
\draw[dep] (lift) -- (asm);
\draw[dep] (retire) -- (width);
\draw[dep] (retire.east) -- ++(3.2,0) |- (asm.east);
\draw[dep] (lift) -- (width);
\draw[dep] (planar) -- (vortex);
\draw[dep] (term) -- (vortex);
\draw[dep] (ext) -- (vortex);
\draw[dep] (vortex) -- (core);
\draw[dep] (core) -- (main);
\draw[dep] (asm) -- (main);
\end{tikzpicture}
\caption{Main implications. Localization (Lemma~\ref{lem:loc}) enters
twice, first at a vortex and then along the shortest paths used to cut
the surface. The graph minor structure theorem supplies the tree of
pieces in the last step.}\label{fig:proof}
\end{figure}

\tableofcontents

\clearpage
\subsection*{Notation by part of the proof}
We write $d(x,S)=\inf_{z\in S}d(x,z)$, with $d(x,\varnothing)=+\infty$.
In citations to papers with a listed arXiv version, theorem and page
numbers refer to that version.

\begin{center}
\small
\renewcommand{\arraystretch}{1.24}
\begin{tabular}{@{}p{.28\linewidth}p{.65\linewidth}@{}}
\hline
Symbols & Meaning and first use \\ \hline
$H,\ \HC(c)$ & Excluded graph and prescribed-height property
(\sect{sec:intro}).\\
$A_x,\ m_\mu,\ D_\mu$ & Rows containing $x$, one-mass and
disagreement of the law $\mu$ (\sect{sec:intro}).\\
$\alpha,\pi,\ R$ & Padding radius $\alpha R$, success probability
$\pi$ and diameter bound $R$ (\sect{sec:tools}).\\
$\bar h,\ s_u,\ K$ & Starting height, directed distance for a height
$u$ and directed variation constant (\sect{sec:radial}).\\
$x_i,y_i,\ d_i,\ r_i$ & Ordered demand, distance and dyadic scale
(\sect{sub:tight}).\\
$B_*,k_*,A_*,M_*$ & Window length factor, initial depth, padding
factor and scale separation (\sect{sub:parameters}).\\
$\psi_R,\ \nu_{<R},\ \Phi$ & Cutoff near selected centers, shortening
density and signed potential
(\sect{sub:selection}, \sect{sub:induction}, \sect{sub:potential}).\\
$J,\ Z_J,\ A$ & Piece, exceptional vertices and input adhesion
(\sect{sec:assembly}).\\
$D_{\rm loc},D_{\rm aux},D_{\rm run}$ & Disagreements from the local
law, the mixture with temporary laws and the active scales
(Sections~\ref{sub:core}--\ref{sub:frozen}).\\
$P,\ E,\ T_0$ & Station, separator disagreement and sweep cutoff in
the assembly proof (\sect{sec:separator}).\\
$M,\ A,\ m_{\rm grid}$ & Cover bound, marker offset factor and grid
modulus (\sect{sub:markers}).\\
$h_{\rm ext},\ \alpha_{\rm ord}$ & Unperturbed levels including
markers, and the slope forcing order on true vertices
(\sect{sec:treewidth}).\\
$G_Z,\ \Lambda,\ \Gamma$ & Terminal graph, its stretch and the
surface cut graph (\sect{sub:extend}, \sect{sub:cut}).\\ \hline
\end{tabular}
\end{center}

\section{Tools for cut measures}\label{sec:tools}

All graphs and vertex sets below are finite. We may discard loops
and keep a shortest edge among parallel edges. A \emph{contraction}
is a real $1$-Lipschitz function, and increasing means nondecreasing.
Balls are closed. Constants are local to their argument unless
explicitly carried forward.

\subsection{Sweeps and padding}
The \emph{sweep} $[u]$ of a real function on a finite set uses the
rows $\{u>t\}$ with Lebesgue measure on $[-T,T]$ containing its range.
Including both constant rows, the total mass is $2T$, the one-mass
is $T+u$, and the distance is $|\Delta u|$, where $\Delta$ denotes
the difference at the pair in question. We can average sweeps of
random functions with a common cutoff. In particular,
\begin{equation}\label{eq:paired}
 \tfrac12([h+f]+[h-f])\quad\text{has height }h
 \quad\text{and distance }\max\{|\Delta h|,|\Delta f|\}.
\end{equation}
A contraction $u$ on a nonempty subset $A$ extends to the whole space
by $x\mapsto\min_{z\in A}(u(z)+d(x,z))$. For the empty subset use a
constant.

\smallskip
\noindent\emph{Correcting the height.}
For any preliminary law $\nu$ write $m=m_\nu$ and
$a_{xy}=\nu(A_x\setminus A_y)$. Adding $[h-m]$ gives height $h$.
For $h_{xy}=h(x)-h(y)$ the new distance is
\begin{equation}\label{eq:correct}
\begin{aligned}
 D_{\nu+[h-m]}(x,y)
 &=a_{xy}+a_{yx}+|h_{xy}-a_{xy}+a_{yx}|\\
 &=\max\{2a_{xy}-h_{xy},2a_{yx}+h_{xy}\}.
\end{aligned}
\end{equation}
Thus correction is nonexpanding precisely when
$2a_{xy}\le d(x,y)+h_{xy}$ for all ordered pairs.

\smallskip
\noindent\emph{Fractional rows.}
We record the form used in Lemmas~\ref{lem:erosion} and
\ref{lem:extend}. Suppose a finite measure $\sigma$ on functions
$f\colon V\to[0,1]$ satisfies
\[
 \int(f(x)-f(y))_+\,d\sigma(f)
       \le c_{\rm drop}\big(d(x,y)+h(x)-h(y)\big)
\]
for all ordered pairs and some $c_{\rm drop}>0$. Sweep each $f$ on $[0,1]$,
integrating with measure $\sigma/(2c_{\rm drop})$. The resulting directed
loss $a_{xy}$ is the integral on the left divided by $2c_{\rm drop}$, since
the thresholds giving a drop form an interval of length
$(f(x)-f(y))_+$. Correcting by \eqref{eq:correct} therefore gives
a law of height $h$ with
\begin{equation}\label{eq:fractional}
 \frac{1}{2c_{\rm drop}}\int |f(x)-f(y)|\,d\sigma(f)
       \le D(x,y)\le d(x,y).
\end{equation}
The lower bound holds because the correcting sweep only adds mass.

We use the weighted padded decomposition theorem of Abraham,
Gavoille, Gupta, Neiman and Talwar~\cite[Theorem 3]{AGGNT}.
For a fixed excluded clique there are constants
$0<\alpha\le1/8$ and $\pi>0$ such that at every scale $R>0$
there is a distribution of partitions into parts of weak diameter
at most $R$ satisfying
\begin{equation}\label{eq:padding}
             \Pr[B_d(x,\alpha R)\subseteq \mathcal P(x)]\ge\pi
                       \qquad(x\in V).
\end{equation}
Weak diameter uses the ambient metric. The same distribution works
for every center. There are only finitely many partitions of $V$.

\subsection{Sampling a bit in a cell}
We will use the same conversion from a measure to a random bit
in the planar argument, in assembly, and near a vortex. It adapts the
hit experiments of~\cite{SC}, including the split at a reference point.

\begin{lemma}\label{lem:hit}
Let $\mu$ be a law on a cell $T$ with $D_\mu(x,o)\le 2R$ for all
$x\in T$, where $o\in T$ and $R>0$. There are jointly distributed
bits $Y_x$ such that
\begin{align}
 \frac{e^{-4}}{2R}D_\mu(x,y)
 &\le\Pr[Y_x\ne Y_y]\le \frac{D_\mu(x,y)}{2R},\label{eq:hits}\\
 \Pr[Y_x>Y_y]&\le\frac{\mu(A_x\setminus A_y)}{2R}.\label{eq:hitdrop}
\end{align}
In particular the bits preserve every implication of the original rows.
\end{lemma}
\begin{proof}
Mark each atom of mass $v$ independently with probability $1-e^{-v/R}$.
For an event $U$ let $B(U)$ indicate that it contains a mark. With a
single fair coin for the entire cell take either
$Y_x=B(A_x\setminus A_o)$ for all $x$, or
$Y_x=1-B(A_o\setminus A_x)$ for all $x$. For tested events $U,W$,
each of mass at most $2R$,
\[
 \Pr[B(U)>B(W)]=e^{-\mu(W)/R}(1-e^{-\mu(U\setminus W)/R}).
\]
This lies between $e^{-4}\mu(U\setminus W)/R$ and
$\mu(U\setminus W)/R$. For a drop from $x$ to $y$ the two exclusive
sets partition $A_x\setminus A_y$ according to membership in $A_o$.
Average the two bounds and sum over the two directions for disagreement.
\end{proof}

\subsection{Submodular order and extension}\label{sub:lift}

The \emph{trace} on a subset is the pushforward of a law by restriction.
On a three-point intersection give unit mass to each of the four rows
of even parity. Do the same with odd parity. Both laws have total mass
four, one-masses two and every pair distance two. Yet their supports
are disjoint, so they cannot be the two traces of a single law.
We need a way to extend an \emph{exact} trace under an inequality
that passes from piece to piece.

A real function of subsets is submodular if $F(S\cup T)+F(S\cap T)\le F(S)+F(T)$,
and modular if equality always holds. On a finite interface write $\mu\preceq\nu$
if $\int F\,d\mu\le\int F\,d\nu$ for every real submodular $F$. Both signs of
constants and coordinate bits are modular, so both total and all individual
one-masses agree. Pair disagreement is submodular. Restriction preserves the
order. The parity laws above are incomparable. The submodular tests
$\min(1,|S|)$ and $\min(2,|S|)$ give respectively $3$ versus $4$ and
$6$ versus $5$.

For any scalar $u$ order the coordinates decreasingly, breaking ties
deterministically. Subtract the modular support of a test $F$ along that prefix
chain, with constant $F(\varnothing)$ and coefficients given by the successive
increments. The residual $F_0$ vanishes on the whole chain. Diminishing returns
applied one chosen vertex at a time gives $F_0\ge0$ on every other set.

\begin{lemma}[Extension in submodular order]\label{lem:lift}
Let $A\subseteq B$ be finite, let $\sigma$ be a law on $B$, and suppose
$\mu\preceq\sigma|_A$. There is a law $\lambda$ on $B$ with
$\lambda|_A=\mu$ and $\lambda\preceq\sigma$. In particular, $\lambda$
has the one-masses of $\sigma$ and preserves every implication of its rows.
\end{lemma}

\begin{proof}
For a law $\sigma$ on $B$ with restriction $\nu$ to $A$ and $\mu\preceq\nu$, the
extensions of $\mu$ to $B$ form a nonempty compact convex set $X$. If disjoint
from
\[
 Y=\sigma+\{v:\langle v,F\rangle\le0\text{ for all submodular }F\},
\]
strict separation gives a function $F$ with
$\inf_X\langle\cdot,F\rangle>\sup_Y\langle\cdot,F\rangle$. The separator is
submodular directly. For every $S,T$, the vector $\delta_{S\cup T}+\delta_{S\cap
T}-\delta_S-\delta_T$ is a recession direction of $Y$, so boundedness above on $Y$
implies the defining inequality. Partial
minimization $F_A(a)=\min_{S\cap A=a}F(S)$ preserves submodularity by testing the
union and intersection of minimizers. The minimum of $F$ on $X$ equals $\int
F_A\,d\mu\le\int F_A\,d\nu\le\int F\,d\sigma$, a contradiction.

The assertion about implications follows by applying the order to the
submodular indicator $\one_S(x)(1-\one_S(y))$ of a violation.
\end{proof}

\subsection{A bound for repeated averaging}\label{sub:list}

Several constructions update a list of scalar functions. We call a position
in such a list a \emph{slot}. The following form of the averaging argument
in \cite[\S3]{OT} allows us to change more than two entries at once.

\begin{lemma}[List bound]\label{lem:list}
Start with $N$ zero functions on a metric space. In one step choose $n$
slots, replace their entries by their average and add to those entries
functions of sum zero, each with Lipschitz constant at most $a$. After
any number of steps every entry has Lipschitz constant at most $(N-1)a$.
The same assertion holds for the supremum norm.
\end{lemma}

\begin{proof}
Fix an ordered pair at distance $l>0$. Divide each increment by $al$,
assuming $a>0$ since the case $a=0$ is immediate. Put $B(i)=i(N-i)$.
We maintain that the sum over every $i$ slots is at most $B(i)$. If a
subset uses $j$ unchanged and $0<t<n$ changed slots, its new sum is at most
\[
 (1-t/n)B(j)+(t/n)B(j+n)+t
       =B(j+t)-t(n-t)+t\le B(j+t).
\]
Indeed the contribution of the old values is a convex combination of the
sums on the unchanged slots alone and on their union with the chosen
slots. If $t=0$ or $t=n$ the sum is unchanged. Take a singleton in both
orientations. For the supremum norm, apply the same proof to the signed
values at one point divided by $a$.
\end{proof}

\subsection{Cells at a distance scale}\label{sub:cells}
We use one construction to localize several perturbations. In a finite
metric space with \eqref{eq:padding} fix a nonnegative contraction
$\rho$, a subset $Y$ and $0<\lambda_0\le1$. Choose a fair parity
of the integers. For each $j$ of this parity with a nonempty band
\[
       2^j<\rho<4\cdot2^j
\]
on $Y$, intersect the band in $Y$ with a fresh padded partition of
diameter $R=\lambda_0 2^j/16$. Call the resulting sets \emph{cells}.
They are disjoint. In a cell $C$ put $w_x=\min(R,d(x,Y\setminus C))$,
and put $w_x=0$ at uncovered points of $Y$.

\begin{lemma}[Padded cells]\label{lem:cells}
The weight $w$ is a contraction on $Y$. For each $x\in Y$ with
$\rho(x)>0$, with probability at least $\pi/2$ its cell contains the
ball in $Y$ of radius $\alpha R$ about $x$ and
\[
     \lambda_0\rho(x)/48\le R\le\lambda_0\rho(x)/16,\qquad
     w_x\ge\alpha R.
\]
Assigning each cell an independent fair bit and multiplying its
weight by that bit gives a contraction $f$. On the stated event, if
$d(x,y)>R$, then $\mathbb E_{\rm bits}|f(x)-f(y)|\ge\alpha R/4$.
\end{lemma}
\begin{proof}
Choose $j$ with $4\cdot2^j/3\le\rho(x)\le8\cdot2^j/3$. The margin to
each band boundary is at least $2^j/3$. Correct parity and padding
at $x$ suffice. Across cells each weight is at most the mutual
distance, so both nonnegative functions are contractions. If $d(x,y)>R$,
choosing one at $x$ and zero at $y$ has probability at least $1/4$,
including the case of an uncovered $y$.
\end{proof}

The next lemma records the centered perturbation used in~\cite{SC}.

\begin{lemma}[Centering a cell bit]\label{lem:center}
Fix the cells. Let $Y_x$ be bits of means $p_x$ with
$\Pr(Y_x\ne Y_y)\le2l/R$ for $l=d(x,y)$ inside a cell.
Set $X_x=w_x(Y_x-p_x)$ there and zero off the cells. Then
\[
 |X_x-X_y-w_x(Y_x-Y_y)|\le3l,\qquad
 \mathbb E|X_x-X_y|\le5l
\]
within a cell, and $|X_x-X_y|\le2l$ across cells or at an uncovered
endpoint. If $w_x\ge\alpha R$, $l\le\alpha R/12$ and the bits differ
in the same cell, then $|X_x-X_y|\ge3\alpha R/4$.
\end{lemma}
\begin{proof}
The two error terms are $(w_x-w_y)(Y_y-p_y)$ and $w_x(p_y-p_x)$.
Use $|p_y-p_x|\le\Pr(Y_x\ne Y_y)$ and $w_x\le R$. Across cells each
weight is at most $l$.
\end{proof}

\section{From a radial height to a walk criterion}\label{sec:radial}

In this section $\bar h$ denotes a height. For any contraction $u$ put
$ s_u(x,y)=d(x,y)+u(x)-u(y)$. This directed distance is nonnegative
and satisfies the triangle inequality. The bound in \eqref{eq:directed}
controls one ordered pair. To change the height we will need to control
all drops from a fixed vertex in a directed ball at once.

\begin{lemma}[Suffix criterion]\label{lem:suffix}
Let a nonempty finite connected plane graph have positive lengths, distance $d$,
a 1-Lipschitz function $U$, and a nonempty connected vertex set $Z$. Let
$C\subset V\setminus Z$ be such that each pair of points of $C$ admits a
$d$-geodesic avoiding $Z$. For each $0<a'<1$ there are constants
$c_{a'},\theta_{a'}>0$ depending only on $a'$ such that one finite nonnegative
measure on subsets of $C$ has one-mass differences equal to those of $U$,
disagreement at most $d$ everywhere on $C$, and disagreement at least
$c_{a'}d(x,y)$ for every ordered pair $(x,y)$ in $C$ admitting a walk
$P$ from $Z$ to $x$ such that at each visit to a vertex $z$ we have
\begin{equation}\label{eq:suffix}
   a'\ell(P[z,x])+U(z)-U(x)\le\theta_{a'}d(x,y).
\end{equation}
\end{lemma}

Here $P[z,x]$ is the suffix starting at the indicated visit to $z$.
A single law works even when the witnesses depend on the ordered pair.
For $|C|\le1$ take the zero law. In particular we may assume
$Z\ne V$ below.

\subsection{Comparison on a whole ball}\label{sub:chart}

Fix a finite connected planar graph with positive edge lengths and a
root $o$. We describe the input from~\cite{OP} and the extra estimate
we need from it. A \emph{column} is a copy of the real height line. At certain
heights one may switch between specified columns at zero cost, identifying
the switch points. A path in the resulting space $X$ consists of
vertical segments and switches. Its length is the total vertical
travel. Write $\bar h$ for height and $d$ for the induced distance.
The construction has the following properties, with source details
and the displacement calculation in \app{app:charts}.

\begin{enumerate}
\item The graph is realized isometrically. On its vertices
$\bar h=d(o,\cdot)$ and every vertex is reached from $o$ by an ascending
path. Shortest paths in $X$ are attained. In particular $\bar h$ is a
contraction on $X$.
\item A \emph{schedule} is a finite decreasing list of scales. An
\emph{execution} fixes the random updates at those scales. For each
execution there are two systems A and B. In each system a label
determines an active subset of $X$, increasing along columns and
consistent at switches. On a vertical segment the measure of labels
whose activity changes is its length.
\item In system A, join two columns whenever they have an active switch.
For each label take one row per component of this column graph,
consisting of the active vertices in that component. In system B take
one row of all active vertices. For each system integrate over labels
and average over the schedules and executions of~\cite{OP}. The sum of
the resulting disagreement distances is at least $\beta_*d$ on graph
vertices for an absolute $\beta_*>0$.
\end{enumerate}

The extra point is to compare an entire ball using the same label
coordinate. Each update uses \emph{charts}. A chart gives its points
common label functions $(Z,\sigma)$ distributed as Lebesgue measure
times a fair sign. In these variables activity at $v$ means
$Z<\bar h(v)+\sigma\kappa P(v)$, where $P$ is a scalar field. A change
of chart can change both label functions. For a fixed execution the
chart choices are independent of the label.

\smallskip
\noindent\emph{Common comparison.}
In either system fix $B=B_X(x,r)$, $r>0$. Compare just after the first
field update of scale at least $10r$ that splits $B$ into different
charts, before recording the new charts. If there is no such split,
compare at the end of these scales. In the resulting common variables
$(Z_0,\sigma_0)$, let $T_\sigma(v)$ be the comparison threshold.
For each $v\in B$ the final decision can be written
$Z_0<T_{\sigma_0}(v)+e_v$ with
\begin{equation}\label{eq:comparison}
\begin{aligned}
 |T_\sigma(v)-T_\sigma(x)-\bar h(v)+\bar h(x)|&\le10^{-4}d(x,v),\\
 |e_v|&\le r/100 .
\end{aligned}
\end{equation}
The errors may depend on the label. The bounds hold for every label.
In \app{app:charts} we prove the first estimate along a geodesic inside
$B$ and the second by returning all later thresholds to the comparison
coordinate.

\smallskip
\noindent\emph{Two consequences.}
If activity varies anywhere on $B$, the label lies in the event
\[
          |Z_0-T_{\sigma_0}(x)|\le(1+10^{-4}+1/100)r .
\]
This single event has measure less than $3r$ by the common distribution
of $(Z_0,\sigma_0)$. We call it the \emph{detector} for $B$. Its size
does not depend on the number of charts eventually meeting $B$.

Next let $\bar h(y)-\bar h(x)\ge d(x,y)/2$ with $r=d(x,y)>0$. The comparison
threshold at $y$ exceeds that at $x$ by at least $(1/2-10^{-4})r$ in
both signs. Even after the two errors, activity of $x$ implies activity
of $y$. This conclusion concerns activity. To deduce equality of
component bits in A we will also need an active path.

\subsection{The directed variation estimate}\label{sub:variation}

That the planar construction can keep all distances to the root exact was
observed in~\cite{SC}. We use this together with a bound on the union of drops.

\begin{lemma}[Radial law]\label{lem:radial}
Let $\bar h=d(o,\cdot)$ on the vertices of a finite connected weighted planar
graph. There is a law $\mu$ of height $\bar h$ with $\beta_0d\le D_\mu\le d$
for an absolute $\beta_0>0$, such that for every vertex $x$,
\begin{equation}\label{eq:variation}
  \mu\{C:x\in C,\ \exists y\notin C,\ s_{\bar h}(x,y)\le a\}\le K a
       \qquad (a\ge0).
\end{equation}
Here $K=6$ suffices.
\end{lemma}

\begin{proof}
On a single column the sweep of $\bar h$ realizes $d$. A drop with
$s_{\bar h}(x,y)\le a$ then requires a threshold in $[\bar h(x)-a/2,\bar h(x)]$.
Otherwise use the rows in
\sect{sub:chart}, giving the two systems equal weights. For a label
in A an active point and an inactive one contribute one, and two
active points in distinct components contribute two. These are exactly
the costs in the refined system of~\cite{OP}. Thus $\beta_0=\beta_*/2$
works, decreasing it to at most one if necessary.

Along a vertical segment, two active points belong to the same
component. The only cost is the change of activity, whose integral
equals the length of the segment. Switches have zero cost. The triangle
inequality along paths gives $D_\mu\le d$. On an ascending path,
activity once gained persists in the same component. Thus every
label contributes to at most one change along the path, and the
distance from the root to each vertex equals its height. If the
root is active, every vertex is active in its component. Discarding
constant rows therefore leaves only rows missing the root. At each
vertex the one-mass now equals the distance from the root. The remaining
mass is finite, bounded by the sum of those distances.

Suppose $s_{\bar h}(x,y)\le a$ for $a>0$. Use a column geodesic from $x$ to
$y$. At distance $b$ from $x$ along this path, the remaining length
and the height bound give $\bar h(v)-\bar h(x)\ge b-a$. For $b\ge 2a$ the
steep comparison forces unrefined activity of $v$ whenever $x$ is
active. The rest of the path is in the ball of radius $2a$ about $x$.
Outside the detector for that one ball, activity of $x$ thus implies
activity along the entire path for every such $y$ at once. The active
switches along each path keep its points in the component of $x$.
For a fixed label at most one component row contains $x$. Thus the
entire union of drops costs at most one per label inside the detector
and zero outside, in each system. The detector has measure at most
$6a$, and averaging preserves this bound. Let $a$ decrease to zero
for the remaining case.
\end{proof}

\subsection{Changing the height by erosion}\label{sub:erosion}

\begin{lemma}[Erosion]\label{lem:erosion}
Suppose a law of height $\bar h$ on a finite metric space satisfies \eqref{eq:variation}
with $K\ge1$ and $\beta d\le D\le d$, where $0<\beta\le1$.
For any contraction $h\le \bar h$ there is a law of height $h$ with distance
at most $d$ and at least $\gamma d(x,y)$ whenever
\[
 \min\{\bar h(x)-h(x),\bar h(y)-h(y)\}\le\beta d(x,y)/(24K).
\]
Here $\gamma>0$ depends only on $\beta,K$.
\end{lemma}

\begin{proof}
Discard constant cuts. Define
\[
 r_x=\bar h(x)-h(x),\qquad
 g_C(x)=\min_{z\notin C}s_{\bar h}(x,z),\qquad
 f_C(x)=\Pr_{\omega\ {\rm uniform\ on}\ [2,3]}[g_C(x)>\omega r_x].
\]
A positive-weight row has $g_C(x)>0$ exactly at its active vertices
by \eqref{eq:variation} at zero. For $r_x>0$ the fraction is
$\min(1,\max(0,g_C(x)/r_x-2))$. At zero gap it is the original bit.
Use the original row weights on these functions.

For an ordered pair write $r=r_x,t=r_y,p=g_C(x),q=g_C(y)$ and
$s=s_h(x,y)$. Directed triangle inequalities and $s_{\bar h}(x,y)\ge0$ give
\[
                     t-r\le s,\qquad p-q\le s+r-t .
\]
Put $u=f_C(x),v=f_C(y)$. If $u>v$, then $p>0$,
$(2+u)r\le p$ and $q\le(2+v)t$. Hence
\begin{equation}\label{eq:erode}
             0<p\le4(t+s),\qquad (t+s)(u-v)\le4s.
\end{equation}
Indeed $2r\le s+r+2t$ bounds $r$ and then $p$.
Also $t(u-v)\le s+(1+u)(t-r)\le3s$.
By \eqref{eq:variation} the mass of all rows with positive loss is at most $4K(t+s)$.
Thus
\begin{equation}\label{eq:erodeloss}
                  \int (u-v)_+\,d\mu(C)\le16K s .
\end{equation}
If $t+s=0$ a positive loss is impossible by the strict inequality
in \eqref{eq:erode}.

Apply \eqref{eq:fractional} to \eqref{eq:erodeloss} with $c_{\rm drop}=16K$.
At $x$ only rows with $0<g_C(x)\le3r_x$ can lose active mass,
so \eqref{eq:variation} bounds this loss by $3Kr_x$.
By the triangle inequality the resulting disagreement is at least
\begin{equation}\label{eq:erodebound}
            \frac{\beta d(x,y)-3K(r_x+r_y)}{32K}.
\end{equation}
\emph{A single endpoint suffices.} Give weight $1/2$ to this law and $1/4$ to each of the sweeps
of $h\pm r/2$. The latter two, averaged together, have
height $h$ and distance $\max(|\Delta h|,|\Delta r|/2)\le d$.
If $r_x\le\beta d(x,y)/(24K)$, either $r_y\le\beta d(x,y)/(8K)$
and \eqref{eq:erodebound} gives at least $\beta d(x,y)/(64K)$ before averaging,
or $|r_y-r_x|/2\ge\beta d(x,y)/(24K)$. Thus we may take
$\gamma=\beta/(128K)$ in the estimate $D_{\rm new}(x,y)\ge\gamma d(x,y)$
whenever this condition holds at \emph{either} endpoint.
\end{proof}

\subsection{Realizing the suffix maximum as a distance}\label{sub:maximum}

\begin{proof}[Proof of Lemma~\ref{lem:suffix}]
Return to the graph and height $u=U$ in the lemma and write $a=a'$.
Take a nonempty connected proper set $Z$ of vertices. Let $W=V\setminus Z$
and $A$ consist of all vertices of $W$ adjacent to $Z$. Each component
of $G[W]$ meets $A$. Set
\begin{equation}\label{eq:suffixmax}
 \bar h(v)=\min_{P:A\leadsto v\text{ in }W}
           \max_{w\in P}\{u(w)+a\,\ell(P[w,v])\}.
\end{equation}
Here the maximum is over vertex visits. The minimum is attained. Deleting a loop
from a walk only removes
terms and shortens suffixes for earlier points. In particular
$\bar h\ge u$, with equality on $A$ by paths of length zero.
The gap $\bar h(v)-u(v)$ is precisely the least suffix deficit in $W$.

For an edge $wv$ of $G[W]$, append it to a minimizer at $w$. Then
\[
              \bar h(v)\le\max\{u(v),\bar h(w)+a\ell_{wv}\}.
\]
As $u(v)\le u(w)+\ell_{wv}\le \bar h(w)+\ell_{wv}$, applying the bound
in both orders gives $|\bar h(v)-\bar h(w)|\le\ell_{wv}$.
For $v\notin A$ take the penultimate vertex $w$ on a minimizing path
to $v$. Removing the last edge bounds $\bar h(w)$ above by the maximum
on the prefix. Adding the edge length times $a$ to that maximum
shows $\bar h(v)\ge \bar h(w)+a\ell_{wv}$.

We can realize the suffix maximum by changing only the edge lengths.
Choose a root $o\in Z$. On $Z$ let $p$ be distance from $o$ in the
original metric of the induced graph $G[Z]$. On $W$ put
$p(v)=L+\bar h(v)$, taking $L$ so large that $p(v)-p(z)\ge a\ell_{vz}$
on every edge from $v\in W$ to $z\in Z$. Give every edge of $G$ length
\[
                 \ell'_{wv}=\max\{a\ell_{wv},|p(v)-p(w)|\}.
\]
The new distance $d'$ satisfies $d'(o,v)=p(v)$. Indeed $p$ is
1-Lipschitz for $d'$ and $p(o)=0$. Every other vertex has a neighbor
$w$ with $p(v)-p(w)\ge a\ell_{wv}$, hence with equality
$p(v)-p(w)=\ell'_{wv}$. In $W\setminus A$ use the predecessor above,
in $A$ any neighbor in $Z$, and in $Z$ the next vertex on a shortest
path to $o$ in $G[Z]$. Following these edges strictly decreases $p$
and must reach $o$, giving a path of length $p(v)$.

On the set $C$ in the lemma the new distance satisfies
\[
                          a d\le d'\le d .
\]
The lower bound holds edge by edge everywhere. For the upper bound
use the original geodesics avoiding $Z$, since $\ell'_{wv}\le\ell_{wv}$
within $W$.
Apply Lemma~\ref{lem:radial} on the same graph with these new lengths
and restrict to $C$.
After dropping the additive shift we have a law of height $\bar h$ with lower factor
$a\beta_0$ and upper bound one in the \emph{original} metric, where
$\beta_0$ is the radial lower factor. Its directed variation constant
$K\ge1$ still works in that metric. Indeed
$d'(x,y)+\bar h(x)-\bar h(y)\le d(x,y)+\bar h(x)-\bar h(y)$ on $C$, so the directed ball
in the original metric is contained in the one used by the radial law.

Apply Lemma~\ref{lem:erosion} on the restricted original metric,
where both $\bar h$ and $u$ are 1-Lipschitz. Using $d'$ here could
fail since $u$ need not respect the shortened edges. With
$\theta=a\beta_0/(24K)$, erosion gives a law of height $u$ paying
a positive fraction depending only on $a$ of every distance $l$
with $\bar h(x)-u(x)\le\theta l$ at \emph{one} endpoint. For a walk
from $Z$ to $x$ as in \eqref{eq:suffix}, start just after the last visit to $Z$.
The resulting walk in $W$ is admissible in \eqref{eq:suffixmax}, so the gap is at
most $\theta l$. This proves the lemma.
\end{proof}

\section{Selecting centers in a planar graph}\label{sec:centers}

\begin{theorem}[Planar heights]\label{thm:planar}
There is an absolute $c_{\rm pl}>0$ such that every finite planar
graph has $\HC(c_{\rm pl})$.
\end{theorem}

More precisely, we prove the implication from the radial law of
Lemma~\ref{lem:radial} to this theorem. The only use of that law
in Sections~\ref{sec:centers}--\ref{sec:planar} is through
Lemma~\ref{lem:suffix}. The other planar input is padding.
Fix a connected weighted planar graph with at least two vertices and a
contraction $h$. The padding constants in \eqref{eq:padding} are absolute
and apply after subdivision and after every change of lengths.

\subsection{Tight edges and demands}\label{sub:tight}

It suffices to treat graphs with every edge tight, meaning its length is the
absolute difference of the endpoint heights. Indeed split each nontight edge
$xy$ at a new point of height $(\ell_{xy}+h(x)+h(y))/2$ and take its two new
lengths to be the absolute increments. Both are positive, and their sum is the
original length. Planarity and distances between original vertices are
unchanged. Interpolate $h$ linearly along the tight edges and direct these
edges uphill.

Index all ordered pairs $x_i,y_i$ of distinct vertices and set
$d_i=d(x_i,y_i)$. Call $x_i$ the center of this demand. The goal is a single
random real function $F$ on a finite subdivision with
\begin{equation}\label{eq:goal}
 \begin{gathered}
         F\text{ increasing on every uphill edge},\qquad \mathbb E F=h,\\
          \mathbb E|F(x_i)-F(y_i)|\ge c d_i\quad\text{for every }i .
 \end{gathered}
\end{equation}
We use finite distributions. Given such $F$, take its upper level sets with
Lebesgue measure on one sufficiently large finite interval containing all
values, averaged over outcomes. The one-mass differences are those of $h$. Edge
disagreements are exactly the edge lengths by monotonicity and the mean. Paths
give the upper bound everywhere. The lower estimate follows by sweeping, then
restricting to the original vertices. In particular it
suffices to use a fixed mixture of random functions, each increasing with mean
$h$, if every pair has the lower estimate for one of them.

\smallskip
\noindent\emph{Why change lengths?}
A perturbation at one scale is easy to afford. If many scales act on
an edge, their downward increments may add up to more than its height
gain. We charge a large scale less wherever smaller scales are already
active. This makes the edge estimate summable, but can bring the very
pair we want to separate too close in the new metric.

We process pairs from long to short. When larger scales already supply
enough chances of separation we pass over the pair. Otherwise we mark
its first endpoint and shorten lengths nearby. A nearly shortest walk
spending too much time near marked endpoints would supply many successful
larger-scale tests for a pair we marked, contradicting the rule for
marking it. We first prove this estimate for nearly shortest walks,
then use induction to show it applies to the minimizers of the modified
costs. A signed cost gives a potential that preserves uphill directions.
The two classes of pairs will finally be handled by two random functions.

Use the geometric graph with $h$ interpolated and arclength $ds$, and fix a
vertex $o$. All distances without subscripts use its original metric $d$. We
will use finite vertex sets including arbitrary subdivisions. For $z$ on the
graph, $E_s(z)$ is the component of $o$ in the closed set of points at distance
at least $s$ from $z$, empty if $o$ is outside. A continuous walk witnessing
membership may always be taken piecewise along edges. All walks below are
finite edge walks allowing partial edges.

\subsection{Parameters and scales}\label{sub:parameters}

The letters $c,C$ in estimates denote positive constants depending only on
the fixed parameters and may change from line to line.

We specify the order of choices. Numerical slack in the parameters is used to
keep several estimates independent.
Take $B_*=32$ and $\zeta=10^{-3}$. Set $C_0=8/\alpha$ and $\epsilon=\alpha/8$. Choose
\[
        0<a<\min(1/100,\epsilon/(1000 C_0)).
\]
For later use put $\delta=a/8$, $c_0=\delta\zeta/8$ and $a'=a/16$. Choose
\[
  0<\kappa<\min(1/100,c_0\theta_{a'}/100),\qquad
  0<b<\min(10^{-6},\kappa/100,c_0/1000).
\]
Take an integer $k_*$ large enough that $W_*:=B_*2^{-k_*}$ satisfies
$C_0 W_*<b/1000$. Put $A_*=10^5/\alpha$. Choose a constant $J$ so large that
\[
               J W_* >10^5 A_*,\qquad J b>10^5 A_*.
\]
Take $M_*>100J$. The remaining choices are made in the following order.
\begin{center}\small
\begin{tabular}{@{}lp{0.69\linewidth}@{}}
\hline
Parameter & Role and choice \\ \hline
$H_*$ & Limits the cumulative weight between a pair and a usable
scale. Choose it after Lemma~\ref{lem:integral} to absorb its last term.\\
$\tau$ & Relative loss allowed on a minimizing walk.
Take $0<\tau<\min(\kappa,b)/1000$.\\
$\lambda$ & Rate of shortening. Take it small enough for
\sect{sub:induction} and \sect{sub:marks} with all other parameters fixed.\\
\hline
\end{tabular}
\end{center}
All choices are independent of the graph and the number of demands.

Use the dyadic scales $R=r_i=2^{\lfloor\log_2 d_i\rfloor}$ in the list. Thus
$r_i\le d_i<2r_i$. All scale sums use this finite list without repetitions.

\subsection{Local tests}\label{sub:tests}

We use a new probe at each scale and location.
\app{app:probes} gives planar graphs on which every fixed list of
contractions has little oscillation on some geodesic window.
The auxiliary index $n\ge0$ is an integer. Put
\[
               l=l_{R,n}=W_*2^{-n} R.
\]
Take a random padded partition $\mathcal C$ at diameter $C_0l$ and an
independent padded partition $\mathcal D$ at diameter $l/8$, in the original
metric. These use one sufficiently fine finite subdivision. We explain
finiteness below. Give every part of $\mathcal D$ an independent fair bit. On
its vertices define
\[
  k(v)=\mathrm{bit}_{\mathcal D(v)}
      \min\{l/8,d(v,V\setminus\mathcal D(v))\},
\]
using infinite distance to an empty complement. This is a nonnegative
contraction by comparison with the complement in different parts. Extend it to
all points by the maximum of zero and the cones $k(v)-d(v,\cdot)$ from
subdivision vertices. For a part $C\in\mathcal C$ put
\[
         f_C(z)=\tfrac12\big(k(z)-d(z,C)\big).
\]
This too is a contraction, piecewise linear on a finite subdivision. Choose an
independent fair sign $\eta\in\{1,-1\}$ and use on the \emph{whole graph} the
function
\[
                  u=(2\eta h+f_C)/3,\qquad h_0=\eta h .
\]
Along every oriented edge of $h_0$, $du/ds$ is between $1/3$ and one. In
particular, on every walk
\begin{equation}\label{eq:probe}
             |du|-du\le ds-dh_0.
\end{equation}
For demand $i$ the local test succeeds at $(R,n)$ if its part $C$ at $x_i$
contains the closed ball of radius $100A_* d_i$ there in $d$ on the entire
initial test subdivision (including its mesh vertices) and there is a walk $P$
from $E_R(x_i)$ to $x_i$ with
\begin{equation}\label{eq:test}
       a\ell(P[z,x_i])+u(z)-u(x_i)\le\kappa d_i
                   \qquad\text{at every visit to }z .
\end{equation}
Let $p_{R,n,i}$ be its probability. In particular this probability does not
depend on any future metric changes.

\subsection{Descending selection}\label{sub:selection}

Process scales in decreasing order. Choose a subset of the centers $x_i$ at
each scale, keeping the demand index when centers coincide. With $X_R$ the
chosen set define on the entire graph
\[
          \psi_R(v)=\big(2-d(v,X_R)/(bR)\big)_{[0,1]},
\]
where the subscript denotes clipping, and the function is zero if $X_R$ is
empty. These functions are $1/(bR)$-Lipschitz. For $t>0$ set
\[
        N(t)=\{n\ge0:2^{-n-3}\le t\le 2^{-n+2}\}.
\]
Set $N(0)=\varnothing$. Each set has at most six members. For each $i$ at its
step call $R$ available if
\begin{equation}\label{eq:available}
 \begin{aligned}
    R> M_* d_i,\qquad \psi_R(x_i)R\ge J d_i,\qquad
           \sum_{M_*d_i<s<R}\psi_s(x_i)\le H_* .
 \end{aligned}
\end{equation}
Only larger scales have appeared here. \emph{Select} $i$ if and only if
\begin{equation}\label{eq:select}
        \sum_{R\ \mathrm{available}}
           \psi_R(x_i)\sum_{n\in N(\psi_R(x_i))}p_{R,n,i}<1 .
\end{equation}
The sum in \eqref{eq:available} restricts the use of a larger scale to
demands with bounded cumulative shortening since that scale. There is no
monotonicity of \eqref{eq:test} between different scales.

All random tests can use finite sets. The demand list has a positive minimum
$d_{\min}=\min_i d_i$. For any potential use of \eqref{eq:available} we need only finitely many
$n$ since $2^{-n}\ge Jd_{\min}/(4R)$. Also fix in advance a subdivision
containing all vertices where the distance to $o$ changes slope and with mesh
much smaller than the least $l$ needed. We may include arbitrarily many
additional test values $n$ before choosing the mesh. In \sect{sub:windows} we will use all $n$
with $2^{-n}R\ge \sigma d_{\min}$ for a fixed small $\sigma>0$. We count the
rest there as an error. It is enough to take mesh at most $10^{-4}\epsilon l$
for every test used. All partitions can be taken finitely supported. After
selection, refine the subdivision to contain all breakpoints, and the start of
a witness for each successful outcome, leaving the original partitions
unchanged. This is possible since eligibility was defined on the geometric
graph. Removing loops from a witness can only improve \eqref{eq:test}. When using an
original partition on a finer vertex set, assign each new vertex to the part of
a nearest old subdivision point by fixed tie breaking. For this convention
require also initial mesh less than $d_{\min}/100$. A ball of original radius
$100 A_* d_i$ padded at an old center still includes the finer ball of radius
$90 A_* d_i$ in its part. The functions $f_C$ continue to use the original parts.

\subsection{Counting records on a walk}\label{sub:records}

A test at a point of a walk will have two uses. Its running maximum
certifies a suffix inequality, and the distance to $o$ certifies that
the walk starts in the required exterior component.

For $l=l_{R,n}$ and a fixed walk $Q$ parametrized by original arclength, we
define a probability $p_{R,n}(z)$ at a position $z$ on $Q$. We allow it to
depend on the position even if the graph point repeats. It is zero if the test
was omitted. Otherwise use the experiment in \sect{sub:tests}. Require some part
$C\in\mathcal C$ to contain every original subdivision vertex at distance at
most $l$ from $z$. This determines the part uniquely by the mesh. Require also
that a subwalk of $Q$, in either direction, from $z'$ to $z$ satisfies
\begin{equation}\label{eq:record}
 \begin{aligned}
 d(z',z)+d(o,z)-d(o,z')&\ge 6R,\\
            a\ell(Q[w,z])+u(w)-u(z)&\le0
                  \quad\text{on the subwalk}.
 \end{aligned}
\end{equation}
The probability refers to these events together. The first inequality implies
$z'\in E_{3R}(z)$ by the triangle inequality along a shortest path to $o$. The
functions of position are measurable. Each fixed part test on a finite vertex
list is Borel. For the walk test with that part, compactness of candidate
parameter pairs and continuity of running maxima give a closed condition.

Write $n_R(z)$ for the integer with $2^{-n_R-1}<\psi_R(z)\le2^{-n_R}$ on
positive scales. Set
$p_R^*(z)=\sum_{n:\ 2^{-n-2}\le\psi_R(z)\le2^{-n+1}}p_{R,n}(z)$.

\begin{lemma}[Record count]\label{lem:count}
On any initial segment of the increasing list of scales, at every
position $z$ of $Q$,
\begin{equation}\label{eq:count}
      \sum_{R:\psi_R(z)>0}\psi_R(z)p_R^*(z)
       \ \le\ C_1\left(1+\frac{1}{H_*}\sum_R\psi_R(z)\right).
\end{equation}
The constant $C_1$ is independent of $H_*\ge100$.
\end{lemma}

\begin{proof}
In increasing order of $R$ group
positive scales into consecutive blocks, starting a new block when the next
addition would exceed $H_*/2$. Each completed block has sum at least $H_*/2-1$.
For a block let $r$ be its smallest scale and $k$ a selected index there with
$d(x_k,z)\le2br$. For $R\ge r$,
\[
       |\psi_R(z)-\psi_R(x_k)|\le 2r/R.
\]
Before the factor of at most four from $p_R^*$, scales $R\le M_* d_k$ in the
block cost at most $2+\log_2(2M_*)$. Scales with $\psi_R(z)R< 4J d_k$ cost at
most $8J d_k/r\le16J$ by the dyadic sum. In the rest, $\psi_R(x_k)$ is within a
factor two of $\psi_R(z)$, every index $n$ in $p_R^*(z)$ belongs to
$N(\psi_R(x_k))$, and \eqref{eq:available} holds at $k$. Indeed every intervening
scale with positive
weight at $z$ lies in this block, and the sum of the errors $2r/s$
over all intervening scales $s$, including those of zero weight at
$z$, is at most four. Also $l_{R,n}\ge 2JW_* d_k> 10^4 A_* d_k$. Thus the padding event at
$z$ suffices at $x_k$. A witness in \eqref{eq:record} can be followed by a shortest path to
$x_k$. Its start is still exterior at radius $R$ about $x_k$, and the suffix
deficit increases by at most $4br\le\kappa d_k$. Hence
$p_{R,n}(z)\le p_{R,n,k}$. By \eqref{eq:select} the remaining terms sum to at most two. This
proves \eqref{eq:count}, with the same proof for any initial list of scales in increasing
order.
\end{proof}

\section{Length loss on minimizing walks}\label{sec:loss}

We first bound the integral of $\sum_R\psi_R$ on walks whose short
subarcs are nearly geodesic. We then prove that minimizing walks in
the changed metric meet this condition, by induction on the largest
scale. Throughout this section the centers are fixed by \eqref{eq:select}.

\subsection{Affine approximation along a walk}\label{sub:affine}

\begin{lemma}[Square integral]\label{lem:square}
Let $F$ be a real contraction on $[0,L]$, extended constantly on the
two exterior rays. For $s>0$ put
\[
       E_F(t,s)=s^{-1}\inf_{\ell\ {\rm affine}}
                     \sup_{|v|\le s}|F(t+v)-\ell(t+v)|.
\]
Then
\begin{equation}\label{eq:square}
           \int_{\mathbb R}\sum_{s\in 2^{\mathbb Z}}
                         E_F(t,s)^2\,dt\le 12 L.
\end{equation}
\end{lemma}

\begin{proof}
For each window use its chord of slope $m$, with
uniform deviation divided by $s$ denoted by $e$. Write $p$ for the signed
midpoint deviation divided by $s$ and $e_1,e_2$ for the corresponding
normalized errors of the half windows. The two child slopes are $m\pm p$.
The difference between a child chord and the old one is affine and bounded
by $s|p|$ at both ends. Thus $e\le |p|+\max(e_1,e_2)/2$. Give each window
energy $\mathcal E=3e^2+12m^2$. Then
\[
                 e^2+\mathcal E\le (\mathcal E_1+\mathcal E_2)/2,
\]
using $4(|p|+x/2)^2\le12p^2+3x^2/2$ with $x=\max(e_1,e_2)$.
Also $e\le 2(1-|m|)$ by comparing with both endpoints using the
contraction bound, negating the function first if $m<0$. Hence $\mathcal E\le12$.
The integral of the mean child energy is the integral at half the radius
by translation. Telescope from any large dyadic radius down to any smaller
one. The last energy integral is at most $12(L+2s_{\min})$ since the
energy vanishes on constant intervals. Letting $s_{\min}\downarrow0$ and
the largest radius tend to infinity proves \eqref{eq:square} by monotone convergence
and $E_F\le e$. The continuous chord errors are measurable, and the
infimum defining $E_F$ is upper semicontinuous.
\end{proof}

\subsection{Windows with small affine error}\label{sub:windows}

\begin{lemma}[Integrated record estimate]\label{lem:integral}
Let $Q\colon[0,L]\to G$ be parametrized by original arclength. For the
scales through $R_{\max}$ suppose
\begin{equation}\label{eq:quasi}
       d(Q(s),Q(t))\ge0.9|s-t|
                       \quad (|s-t|\le 2B_*R_{\max}).
\end{equation}
Then
\begin{equation}\label{eq:integral}
 I:=\int_0^L\sum_{R\le R_{\max}}\psi_R(Q(t))\,dt
             \le C_4(L+R_{\max})+\frac{C_4}{H_*} I .
\end{equation}
Here $C_4$ is independent of $H_*\ge100$.
\end{lemma}

\begin{proof}
Take $\sigma=1/100$ in the truncation rule of \sect{sub:selection}. At a point
$q=Q(t)$ with $\psi_R(q)>0$, write $n=n_R(q)$ and $l=W_*2^{-n}R$. Omitted tests
with $2^{-n}R<\sigma d_{\min}$ contribute at most
$\sum_R \sigma d_{\min}/R\le4\sigma$ at a point. Windows $[t-B_*R,t+B_*R]$ not
fitting the walk cost at most $4B_*R_{\max}$ after integration and dyadic
summation.

Apply Lemma~\ref{lem:square} to $F=h\circ Q$ and $F=d(o,Q(\cdot))$.
For $0\le k\le k_*+n$ use $s_k=B_*R\,2^{-k}$, all dyadic. Take $\gamma>0$
sufficiently small depending on $a,\epsilon,C_0$. Say the window is good if
fitted and tested and
\[
             E_F(t,s_k)\le\gamma/(k_*+n+1)
                  \qquad (0\le k\le k_*+n,\ \text{both }F).
\]
The total integral of $\psi_R$ over all fitted and tested failures is at most
$C_2 L$. Indeed for fixed $n,k$ the $s_k$ are distinct as $R$ varies. Charge
failures by $2^{-n}(k_*+n+1)^2/\gamma^2$ times the sum of squared errors. Now use
\eqref{eq:square} and $\sum_n 2^{-n}(k_*+n+1)^3<\infty$.

On a good window each $F$ admits one coefficient $c_F$, of absolute value at
most $1+2\gamma$, with
\begin{equation}\label{eq:affine}
  |F(t+v)-F(t)-c_F v|\le 20\gamma\max(|v|,l)
                                    \quad(|v|\le B_*R).
\end{equation}
Indeed consecutive approximating slopes differ by at most $6\gamma/(k_*+n+1)$ by
comparing both ends of the shorter interval. Use the largest-window slope,
subtract the center value and take the shortest interval containing $v$.
Reverse the walk in this argument if necessary to make $c_{d(o,\cdot)}\ge0$.

\subsubsection*{A local perturbation}

For this orientation, with probability bounded below independently of
everything except the fixed parameters, all of the following events occur.

\begin{itemize}
\item All subdivision vertices within $4l$ of $q$ are in one $C$. This uses padding
  at a nearest subdivision vertex, since $\alpha C_0=8$.
\item $k(q)\ge 0.9\epsilon l$, and $k(Q(t-v))\le\epsilon l/4$ for $l\le v\le 4 C_0 l$.
\item The sign $\eta$ makes $\eta c_h\ge0$.
\end{itemize}

For the middle event use padding in $\mathcal D$ at a subdivision vertex
nearest $q$ and choose bit one there. Its cone, even allowing all vertices in
that part, cannot reach any of the indicated earlier points by \eqref{eq:quasi} and the
diameter bound. To identify the other parts whose bits we must control,
provisionally set every bit to one. Only a bounded number of other parts
can then give a cone above $\epsilon l/4$ anywhere on the indicated arc.
Indeed if the cone from $w$ is
that large then every subdivision vertex within $\epsilon l/8$ of that arc
point lies in the part of $w$, by the definition using distance to the
complement. Positions witnessing different parts are separated in arclength by
at least $\epsilon l/16$ by the mesh bound. Thus forcing all their bits to zero
costs at most a fixed factor. The use of the diameter bound for the first part
is valid since its cones have height at most $l/8$.

For $l\le v\le4 C_0l$ the probe satisfies
$f_C(q)-f_C(Q(t-v))\ge\epsilon l/4$, using the mesh. For $4C_0l\le v\le B_*R$ it
gives at least $v/5$ since every member of $C$ is within $(C_0+1)l$ of $q$ and
\eqref{eq:quasi} applies. Consequently, by \eqref{eq:affine} and the choice of $a$, taking $40\gamma<a$
gives
\begin{equation}\label{eq:tilt}
                 u(q)-u(Q(t-v))-a v\ge a v
                                  \qquad(l\le v\le B_*R).
\end{equation}
\subsubsection*{First hits of tilted levels}

Write $g(s)=u(Q(s))-as$ in the chosen orientation. By \eqref{eq:tilt} the maximum
of $g$ on $[t-B_*R,t-l]$ is at most $g(t)-al$. Every level in
$(g(t)-al,g(t)]$ has a first hit in $[t-l,t]$, and there $g$ equals
its running maximum from $t-B_*R$ (Figure~\ref{fig:hits}). Call any
point of equality a \emph{contact}. On the compact set of all contacts
in $[t-l,t]$, $g$ is nondecreasing. Its increase between two contacts is
at most their arclength separation by the contraction bound for $u$.
Thus $g$ restricted to that set is 1-Lipschitz. Its image contains the
whole interval of levels, so the contact set has length at least $al$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,x=1cm,y=.9cm]
\draw[->] (0,0)--(10.7,0) node[right] {$s$};
\draw[->] (0,0)--(0,3.05) node[above] {$g(s)$};
\draw[dashed] (0,1.05) node[left] {$g(t)-al$} -- (10,1.05);
\draw[dashed] (0,2.55) node[left] {$g(t)$} -- (10,2.55);
\draw[dotted] (5.5,0)--(5.5,2.85);
\draw[dotted] (10,0)--(10,2.55);
\foreach \x/\name in {0/t-B_*R,5.5/t-l,10/t}
  \draw (\x,0)--++(0,-.10) node[below] {$\name$};
\draw (0,.35)--(1,.8)--(1.9,.4)--(3,.87)--(4.2,.48)--(5,.75)
  --(5.5,.55)--(6,1.05)--(6.9,1.75)--(7.5,1.25)--(8,1.75)
  --(8.7,2.15)--(9.15,1.93)--(9.55,2.15)--(10,2.55);
\draw[line width=1.6pt] (6,1.05)--(6.9,1.75) (8,1.75)--(8.7,2.15)
  (9.55,2.15)--(10,2.55);
\end{tikzpicture}
\caption{First hits in the last interval, drawn with that interval
magnified. The thick portions cover a vertical range of length $al$.
The corresponding positions on the walk need not be consecutive.}
\label{fig:hits}
\end{figure}

Every such position satisfies the last
inequality of \eqref{eq:record}. The start $z'=Q(t-B_*R)$ also satisfies the first
by \eqref{eq:quasi} and
\eqref{eq:affine}, since for $z=Q(s)$ in this last interval,
\[
   d(z',z)\ge0.9(B_*R-l),\qquad
   d(o,z')-d(o,z)\le20\gamma B_*R+l .
\]
The padding requirement of \eqref{eq:record} holds in the same $C$.

For $|s-t|\le l$, $\psi_R(Q(s))$ differs from $\psi_R(q)$ by at most
$l/(bR)<\psi_R(q)/10$. Thus the index $n$ is among those counted by
$p_R^*(Q(s))$. To integrate over centers, retain the index of the
actual test. Extend the following function by zero off the walk,
\[
 g_{R,n}(s)=\psi_R(Q(s))p_{R,n}(Q(s))
       \mathbf1_{\{2^{-n-2}\le\psi_R(Q(s))\le2^{-n+1}\}} .
\]
The successful event has probability bounded below, and on it the
contact length is at least $al$. Taking expectations gives at each
good center using $n$
\begin{equation}\label{eq:contacts}
  \psi_R(q)\le \frac{C_3}{l_{R,n}}\int_{|s-t|\le l_{R,n}}
                 g_{R,n}(s)\,ds .
\end{equation}
For every fixed $R,n$ the radius $l=l_{R,n}$ is fixed. Integrating the
right side over \emph{all} centers on the line gives exactly
$2 C_3\int g_{R,n}$ by Fubini, since each $s$ occurs in an interval
of centers of length $2l$. Sum over $n$ only now. The sum of $g_{R,n}$
is precisely the contribution of $R$ in \eqref{eq:count}. Applying \eqref{eq:count} for the scales
through $R_{\max}$ and adding the three error estimates gives \eqref{eq:integral}.
\end{proof}

The constants $C_1,C_4$ are uniform in $H_*\ge100$ and independent
of $\tau,\lambda$. Indeed the block estimate spends the selection
bound once per block, and the affine and contact estimates use only
the earlier parameters. No metric has yet been shortened. Choose
$H_*\ge\max(100,2C_4)$ once and for all. Absorbing the last term of
\eqref{eq:integral} gives $I\le2C_4(L+R_{\max})$ under \eqref{eq:quasi}.

\subsection{Induction on the largest scale}\label{sub:induction}

For a cutoff $R$ and $0\le\lambda'\le\lambda$ put
\[
           \nu_R=\exp\left(-\lambda'\sum_{r\le R}\psi_r\right).
\]
Use $\nu_{<R}$ for the list with $r<R$ and density one on an empty list. We use
the following cost elements $\omega$, including both choices $h_0=\pm h$,
\[
           ds,\qquad ds-dh_0,\qquad ds-(1+\zeta)dh_0 .
\]
\begin{lemma}[Loss of length]\label{lem:loss}
Take $\lambda>0$ sufficiently small in terms of the earlier parameters
and $0\le\lambda'\le\lambda$. Let $w>0$ satisfy
$\Lip_d(\log w)\le4\lambda/(bR)$. For any of the three cost elements,
if a walk $Q$ of original length $L$ minimizes $\int w\nu_R\omega$
between its endpoints, then
\begin{equation}\label{eq:loss}
                   \int_Q (1-\nu_R)ds\le \tau(L+R).
\end{equation}
\end{lemma}

\begin{proof}
Every subwalk minimizes between its own endpoints. The factor $w$ allows us
to keep the same minimizing walk as the cutoff changes.

Induct up the scale list, with the empty case immediate. To verify \eqref{eq:quasi} for $Q$
take any subwalk of positive original length $l_0\le2B_*R$. Discard all density
factors at $s\ge D=\min(l_0,R)$, retaining $\nu_{<D}$. Absorb the discarded
factors into $w'$. The logarithm of this product including $w$ has Lipschitz
bound $4\lambda/(bR)+2\lambda/(bs_0)$ where $s_0$ is the smallest discarded
scale. At the largest retained scale $R'<s_0$ this is at most $4\lambda/(bR')$,
since $R'\le s_0/2$. Induction applies on the very same subwalk. Hence
\[
              \int_{\text{subwalk}}(1-\nu_{<D})ds
                       \le 2\tau l_0
\]
because $R'<D\le l_0$, with zero loss if there are no retained factors. The
ratio of $w'$ to its initial value on the subwalk or on an original shortest
competitor is between $1-\tau$ and $1+\tau$, taking $\lambda$ small in terms of
$\tau,b,B_*$ since $l_0/D\le2B_*$.

Write $\omega=ds-\xi dh_0$ with $\xi=0,1$ or $1+\zeta$ and let $d_0$ denote the
endpoint distance. On the subwalk, after dividing out the initial value of
$w'$, the cost is at least $l_0-\xi\Delta h_0-10\tau l_0$, since
$|\omega|\le3ds$. On the competitor it is at most
$d_0-\xi\Delta h_0+(\zeta+3\tau)d_0$. Indeed $\nu_{<D}\le1$
can only decrease the positive part, and erasing the entire negative
part costs at most $\zeta d_0$. The variation of $w'$ costs at most
$3\tau d_0$. Optimality cancels the common height increment and gives
$(1-10\tau)l_0\le(1+\zeta+3\tau)d_0$, which implies \eqref{eq:quasi}.
Apply \eqref{eq:integral} on $Q$
and use $1-\nu_R\le\lambda\sum_{r\le R}\psi_r$. Taking $2\lambda C_4\le\tau$
proves \eqref{eq:loss}. For a cutoff between list entries use the largest included
entry. The assumed bound on $\Lip_d(\log w)$ then implies the one at that
entry, and the additive term decreases. An empty list gives zero loss.
\end{proof}

\subsection{An increasing potential for the shorter metric}\label{sub:potential}

\begin{lemma}[Signed potential]\label{lem:potential}
For $w=1$ the signed cost $\nu_R(ds-(1+\zeta)dh_0)$ is positive on
every nontrivial closed walk. For $\nu=\nu_R$ or $\nu_{<R}$ and either
sign of $h_0$, every finite subdivision admits a potential $\Phi$ satisfying
\begin{equation}\label{eq:potential}
       \zeta\int_e\nu ds\le \Phi(w)-\Phi(v)
                   \le (2+\zeta)\int_e\nu ds
                          \quad\text{if }h_0(v)<h_0(w),\ e=vw.
\end{equation}
\end{lemma}

\begin{proof}
At $\lambda'=0$ every nontrivial cycle has cost its original length. On a fixed
finite subdivision, the integrated costs vary continuously with $\lambda'$.
There are finitely many simple directed cycles, allowing both directions of
each edge. At the first occurrence of zero cost there are no negative cycles,
and arbitrarily many repetitions of a zero cycle are minimizing. Interior
reversals on an edge can be removed since the sum of opposite costs on that
segment is twice its positive weighted length. Thus even for competitors with
arbitrary turns inside edges there is no negative closed walk. Apply \eqref{eq:loss} to
repetitions and divide by the number of traversals, letting it tend to
infinity. On a cycle of length $l_0$ this gives loss at most $\tau l_0$, so its
discounted signed cost is at least $(1-3\tau)l_0>0$, a contradiction. The
argument applies to every finite subdivision and cutoff.

For any of these densities $\nu$ and either $h_0$,
shortest signed costs from each vertex \emph{to} a fixed vertex give a potential
$\Phi$ as in \eqref{eq:potential}. The uphill traversal from $v$ to $w$ costs
$-\zeta\int_e\nu\,ds$, so $\Phi(v)\le \Phi(w)-\zeta\int_e\nu\,ds$.
The reverse traversal gives the other inequality.
\end{proof}

\subsection{Removing the additive error at a demand}\label{sub:marks}

From now on set $\lambda'=\lambda$.

Fix $R$. Write $\nu=\nu_{<R}$, let $d^m$ denote the symmetric length metric of
$\nu ds$, and let $\sigma$ be directed distance for $\nu(ds-dh_0)$, choosing
$h_0=\pm h$. The estimates hold on the whole geometric graph. By \eqref{eq:loss}, on a
minimizing walk for either cost of original length $L$ we have
\begin{equation}\label{eq:global}
                       \int_Q(1-\nu)ds\le\tau(L+R).
\end{equation}
In particular $d\le (d^m+\tau R)/(1-\tau)$ everywhere. For $x=x_i$ satisfying
\eqref{eq:available}, \eqref{eq:global} has the following improvement on shortest paths \emph{starting at $x$},
for every other endpoint $v$,
\begin{equation}\label{eq:marks}
 \begin{aligned}
   L&\le 2d^m(x,v)+2\tau L+\tau d_i
                       &&\text{for the symmetric cost},\\
   L-h_0(v)+h_0(x)&\le 2\sigma(x,v)+4\tau L+2\tau d_i
                       &&\text{for the directed cost}.
 \end{aligned}
\end{equation}
For $D=\max(L,d_i)$, the sum over scales $D\le s<R$ of $\psi_s$ at $x$ is at
most $H_*+2+\log_2 M_*$ by \eqref{eq:available}. At any point of $Q$ it increases by at most $2/b$
by the dyadic series. Decrease $\lambda$ so the product of corresponding
density factors lies between $1/2$ and one. Move that product into the external
weight as in \sect{sub:induction} and apply \eqref{eq:loss} at the largest scale
below $D$ in this list. The
retained loss is at most $\tau(L+D)\le 2\tau L+\tau d_i$. The cost for the
retained factors is at most twice the actual cost, by nonnegativity. The
directed integral loses at most twice the lost length. This proves \eqref{eq:marks}
including the case of no retained factors.

\section{A single law for all planar pairs}\label{sec:planar}

We now apply Lemma~\ref{lem:suffix} in a new metric. Its height must
follow the original edge orientations. Its distances must be large enough
at the pairs that passed the test. The potential from \eqref{eq:potential} enforces the
first condition and the two estimates in \eqref{eq:marks} enforce the second.

\begin{center}\small
\begin{tabular}{@{}lp{0.70\linewidth}@{}}
\hline
Distance & Role at scale $R$ \\ \hline
$d$ & Original distances for tests, exterior sets and the target estimate.\\
$d^m=d_{<R}$ & Shortened lengths for summing perturbations.
$(1-\tau)d-\tau R\le d^m\le d$. At available centers use \eqref{eq:marks}.\\
$\sigma$ & Directed cost for the envelope. Uphill travel is free.\\
$d_U$ & Metric constructed below to make every edge tight for $U$.
It satisfies $c_0d^m\le d_U\le d^m$.\\ \hline
\end{tabular}
\end{center}

\subsection{The local law}\label{sub:local}

\begin{lemma}[Transfer to the shorter metric]\label{lem:transfer}
Fix $(R,n)$ and one outcome of \sect{sub:tests}, including the sign. Consider any set $T$ of
refined vertices, all assigned to the same part $C$ of $\mathcal C$, with
$d^m$-diameter at most $bR$. There exists a law on $T$ with disagreement bounded
by $d^m$, increasing on each uphill subdivision edge with both ends in $T$. Its
disagreement will be at least $c d_i$ on every $x_i,y_i\in T$ satisfying \eqref{eq:available}
and passing the local test for this outcome.
\end{lemma}

\begin{proof}
If the list of requirements is empty, use the zero law.

Use $u$ for $C$ and let $I$ index the requirements. For all refined vertices set
\[
      \widehat u(v)=\max_{i\in I}
             \big\{u(x_i)-2\tau d_i-2\sigma(x_i,v)\big\}.
\]
Then $\widehat u\le u$ everywhere and $\widehat u(x_i)\ge u(x_i)-2\tau d_i$ for
$i\in I$. Indeed on a $\sigma$-shortest path from $x_i$ use \eqref{eq:probe} and
\eqref{eq:marks} to get
\[
 \begin{aligned}
   u(x_i)-u(v)
       &=\int_Q(|du|-du)-\int_Q|du|\\
       &\le2\sigma(x_i,v)+2\tau d_i+(4\tau-1/3)L .
 \end{aligned}
\]
On every $h_0$-uphill edge, $\widehat u$ is increasing with increment at most
$4\int_e\nu ds$ by the two triangle inequalities for $\sigma$. Using \eqref{eq:potential} with
the same sign, put
\[
                    U=(\widehat u+\delta \Phi)/8 .
\]
Give each subdivision edge length $\ell_U=|\Delta U|$. These lengths lie
between $c_0\int_e\nu ds$ and $\int_e\nu ds$ and are strictly positive, with
$U$ increasing in the $h_0$ orientation. In the resulting metric $d_U$ one has
$c_0 d^m\le d_U\le d^m$, so $d_U(x_i,y_i)\ge c_0 d_i/3$ by \eqref{eq:marks} and $L\ge d_i$.

Take $p\in T$. Let $Z$ be the component of $o$ induced on the refined vertices
at original distance at least $R/3$ from $p$. By \eqref{eq:global} the original diameter of
$T$ is at most $2bR$. Use the loop-erased witnesses \eqref{eq:test} chosen in
\sect{sub:selection} for
the demands in $I$. Their starts are refined vertices and all belong to $Z$.
Indeed the geometric continuation to $o$ stays at distance at least
$R-2bR$ from $p$, and a geometric path between subdivision vertices induces a
graph path by taking its edge traversals. Also every vertex of $T$ has
$d^m$-distance at least $R/4$ from $Z$ by \eqref{eq:global}. Thus $Z$ is nonempty, $T$ is
disjoint from it and no $d_U$-geodesic between vertices of $T$ meets it, since
$b<c_0/1000$.

On any original witness in \eqref{eq:test} for $x_i$ and a suffix of original length $l_0$,
\[
          U(z)-U(x_i)\le
                 \frac{(\kappa+2\tau)d_i-(a-3\delta)l_0}{8}
\]
by \eqref{eq:potential} and the comparison of $\widehat u$ with $u$. Its $\ell_U$-length is at
most $l_0$. Since $a'=a/16$ and $\delta=a/8$, \eqref{eq:suffix} holds, using the choices of
$\tau,\kappa$ and $d_U(x_i,y_i)\ge c_0 d_i/3$. Vertex checks suffice by linear
interpolation with the new lengths. Apply Lemma~\ref{lem:suffix} on this new
graph. Complement the rows if $\eta=-1$. The resulting law on $T$ has the
assertions above, including monotonicity because the new edge lengths equal the
absolute increments of $U$.
\end{proof}

\subsection{Combining the scales}\label{sub:combine}

Write $S_{>R}(v)=\sum_{s>R}\psi_s(v)$. Choose
$\theta$ uniform in $[0,1)$ and let $U_R$ consist of refined vertices $v$ for
which
\[
       [S_{>R}(v),S_{>R}(v)+\psi_R(v))\cap(\theta+\mathbb Z)\ne\varnothing .
\]
The probability at $v$ is $\psi_R(v)$. At every vertex and in every outcome
\begin{equation}\label{eq:lattice}
                \sum_{R:v\in U_R}\nu_{<R}(v)\le C_\lambda .
\end{equation}
Indeed in decreasing scale order each selected interval contains a distinct
point of the translated integer lattice. If $k$ later intervals were selected,
the sum of subsequent lengths is at least $k-1$. Sum the resulting geometric
bound. Take the refined mesh so small that each $\nu_{<R}$ varies by at most a
factor two on a subdivision edge. This uses the bound $2\lambda/(b\min_i r_i)$
on its logarithmic Lipschitz constant. In particular on an edge $v w$,
\begin{equation}\label{eq:edge}
    \sum_{R:v\in U_R\ \mathrm{or}\ w\in U_R}
                          d_{<R}(v,w)\le 4 C_\lambda\ell_{vw},
\end{equation}
where $d_{<R}=d^m$ at scale $R$. Take all the experiments of \sect{sub:tests} independently
of $\theta$. Use the finitely many retained $(R,n)$ from \sect{sub:selection} in this section and
the remaining sums, assigning zero perturbations at omitted indices. At each
retained $(R,n)$ use the region
\[
   V_{R,n}=\{v\in U_R:2^{-n-5}<\psi_R(v)<2^{-n+4}\}.
\]
Each selected vertex occurs for at most ten values of $n$. Split $V_{R,n}$ by
its partition $\mathcal C$ with the nearest-vertex convention. Write $V(v)$ for
the resulting part at $v$ for this fixed $(R,n)$. Set
\[
      w_0(v)=\min\big(bR,d^m(v,V_{\rm all}\setminus V(v))\big)
\]
on the region, and zero off it. Here $V_{\rm all}$ is the full refined vertex
set. The function is 1-Lipschitz in $d^m$, including across parts.
Apply Lemma~\ref{lem:cells} in $d^m$ on $Y=V_{\rm all}$ to
$\rho=w_0$ with $\lambda_0=1$ and call the cell diameter bound
$E=2^j/16$. Intersect each cell
also with the parts $V(v)$, defining $w$ from these smaller cells.
Only covered vertices occur and $E\le bR$. If $w_0(x_i)\ge A_* d_i$,
then with probability at least $\pi/2$ the $d^m$-ball about $x_i$ of
radius $\alpha E$ lies in its cell even after the intersection, since
$\alpha E<w_0(x_i)$. As $E\ge w_0(x_i)/48$, we have
$d^m(x_i,y_i)\le d_i\le\alpha E/4$. Both weights are then at least
$\alpha E/2$.

In each cell $T$ use Lemma~\ref{lem:transfer} and apply
Lemma~\ref{lem:hit} with $R$ there replaced by $E$. The resulting bits
increase on uphill edges within the cell. Writing $D_T$ for the local
disagreement, we have
\begin{equation}\label{eq:bits}
    c D_T(v,w')/E\le\Pr(Y_v\ne Y_{w'})\le D_T(v,w')/E .
\end{equation}
Let $\mathcal G$ consist of all partitions, probe experiments, cells
and $\theta$. For each $(R,n)$ independently draw the hit bits and
a further independent fair zero-one bit $\xi$. Write $W(v)=w(v)Y_v$,
extended by zero off cells. Set
\[
  Z=\xi W,\qquad L_{R,n}=Z-\tfrac12\mathbb E[W\mid\mathcal G].
\]
On an uphill edge $vw'$, the increment of $Z$
is at least $-d^m(v,w')$ and the expected absolute increment is at most
$2d^m(v,w')$. Within one cell use the weight Lipschitz bound, monotonicity and
\eqref{eq:bits}. Across cells or next to the uncovered set each weight is at most that
same distance. Thus the increment of $L_{R,n}$ is at least $-3d^m(v,w')$ and
zero if both ends miss $V_{R,n}$. By \eqref{eq:edge} and the bounded number of active
indices $n$ there is a fixed $\chi>0$ such that
\begin{equation}\label{eq:planarf}
                      F=h+\chi\sum_{R,n}L_{R,n}
\end{equation}
is increasing in every outcome. Its conditional mean is $h$. Fix choices of
local laws once per possible cell and discrete outcome. Although $\theta$ is
continuous, it enters the construction only through membership in a finite list
of intervals. There are finitely many membership patterns, so this produces a
finitely supported random function.

\subsection{Pairs covered by the larger scales}\label{sub:unselected}

For a given $i$ failing \eqref{eq:select}, the full intervals of the available radii lie in a
common interval of length $H_*+1$ on the cumulative axis at $x_i$. Indeed all
the lengths after the earliest available radius down to the last one above
$M_* d_i$ have sum at most $H_*$ by \eqref{eq:available}. Thus at most $H_*+2$ available radii
select $x_i$ via $\theta$ in any outcome, even if availability or success has
gaps.

Fix such an available $R$ and $n\in N(\psi_R(x_i))$. Given $x_i\in U_R$, except
on a fraction at most $1/4$ of those $\theta$, the entire $d^m$-ball about
$x_i$ of radius $A_* d_i$ belongs to $U_R$. Indeed by \eqref{eq:marks} all its points are at
$d$-distance at most $4A_* d_i$. The two interval endpoints are
$2/(bR)$-Lipschitz in $d$. Removing $\theta$ within $8A_* d_i/(bR)$ modulo one of
either endpoint costs at most $32A_* d_i/(bR)\le\psi_R(x_i)/4$ by \eqref{eq:available}. Also the
change of $\psi_R$ on the ball is less than $\psi_R(x_i)/10$, so this ball lies
in $V_{R,n}$. On success of the local test it lies in the same part of
$\mathcal C$, independently of $\theta$, and $bR\ge A_* d_i$. It follows that
$w_0(x_i)\ge A_* d_i$ there.

Count the successful $(R,n)$ with this padding by $\theta$ among the terms of
\eqref{eq:select}. The expected count is at least $3/4$, and the count is bounded by
$6(H_*+2)$ in every outcome. Thus the probability of at least one
success is at least $1/(8(H_*+2))$. Choose one by the information so far.
With probability at least $\pi/2$ the additional partitions put both ends in a
cell with both weights at least $\alpha E/2$. Its law gives disagreement at least
$c d_i$ by \sect{sub:local}. Thus
\eqref{eq:bits} gives $\mathbb E|w(x_i)Y_{x_i}-w(y_i)Y_{y_i}|\ge c' d_i$ for this cell.

The chosen term is determined by $\mathcal G$. Condition on everything
except its coin $\xi$, including its hit bits. The pair difference
in \eqref{eq:planarf} is $B_0+\chi\xi\Delta W$, where $B_0$ includes
the centering term and is fixed under this conditioning. Hence
\[
 \mathbb E_\xi |B_0+\chi\xi\Delta W|
 =\tfrac12(|B_0|+|B_0+\chi\Delta W|)
 \ge\tfrac{\chi}{2}|\Delta W|.
\]
Averaging gives
\begin{equation}\label{eq:unselected}
        \mathbb E|F(x_i)-F(y_i)|\ge c d_i
                       \quad\text{for every $i$ failing \eqref{eq:select}}.
\end{equation}
The choice of a successful term depends on $i$ only in the analysis. The
function in \eqref{eq:planarf} uses the same sum for every pair.

\subsection{Pairs with selected centers}\label{sub:selected}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:planar}]
At scale $R$ use a padded partition in $d_{<R}$ of diameter $D=bR/16$. Activate
just the parts containing a selected $x_i$ of that scale. On each active part
$C$ give vertices the value
\[
              F_R(v)=\sigma_C\min(D,d_{<R}(v,V_{\rm all}\setminus C))
\]
with independent fair signs across parts and scales. Use zero elsewhere. This
function is 2-Lipschitz in $d_{<R}$. By \eqref{eq:global} its support has $\psi_R=1$. At a
fixed vertex, the sum of $\nu_{<R}$ over scales in whose support it lies is at
most $(1-e^{-\lambda})^{-1}$ by geometric summation in increasing scale order.
The edge comparison as in \eqref{eq:edge} shows that $\sum_R F_R$ has bounded Lipschitz
constant for $d$ in every outcome.

For a selected $i$, its active part cannot contain $y_i$ by \eqref{eq:global}. On the
padding event at $x_i$ the coefficient of the independent sign of that part in
the difference of the sum is at least $\alpha b r_i/16$. Averaging first over
that sign gives at least the absolute value of the coefficient. Divide the sum by its uniform
Lipschitz bound to give a random contraction $f$. Put $F'=h+f$.
It is increasing on every uphill edge, and $f$ has a symmetric law by
the independent part signs. Thus $\mathbb E F'=h$ and
$\mathbb E|\Delta F'|=\mathbb E\max(|\Delta h|,|\Delta f|)$. Therefore
$\mathbb E|F'(x_i)-F'(y_i)|\ge c d_i$ for every selected $i$. Mix $F'$ and \eqref{eq:planarf}
with equal weights. Together with \eqref{eq:unselected} this gives
\eqref{eq:goal} on all pairs, as required.
\end{proof}

The constants are universal and no estimate here depends on the length of the
scale list. In particular the weighted blocks in \eqref{eq:count} and the choice of a
function depending on both $R$ and $n$ avoid assuming that a fixed family of
contractions changes appreciably along all nearly minimizing arcs.

\section{Prescribed heights on a tree of pieces}\label{sec:assembly}

A tree decomposition consists of vertex sets called bags indexed by a finite tree.
They cover the vertices, both ends of each edge occur together, and the bags of
each vertex induce a connected subtree. The maximum bag size minus one is its
width. Adhesions are the intersections on tree edges. A torso adds clique edges on
the adhesions in a bag.

We call the connected occurrence condition \emph{running intersection}.
A tree of pieces is a tree decomposition together with a graph on each
bag, such that the pieces cover the edges. We allow clique edges of
adhesions to be deleted after gluing.

\begin{theorem}[Assembly]\label{thm:assembly}
Suppose a connected weighted graph has a tree of pieces with nonempty
adhesions of size at most $k$, each a clique on both sides before any
deletions of joining edges. For each piece $J$ suppose there is a set
$Z_J$ of size at most $a_{\rm exc}$ such that every component of $J-Z_J$ has
$\HC(\beta)$, with the same $\beta>0$ for all pieces. Assume the final graph's
metric $d$ admits partitions as in \eqref{eq:padding}. Then for each
contraction $h$ on the final graph there is a law of height $h$ satisfying
\eqref{eq:height}, with $c>0$ depending only on $k,a_{\rm exc},\beta,\alpha,\pi$.
\end{theorem}

The quantifier over all positive reweightings in the core hypothesis
is essential. We will choose new weights in each piece as a function of
the data arriving from its parent. We take $k\ge1$ and assume that the
final graph has at least two vertices. In this section we obtain a lower
bound for pairs in a common bag. In \sect{sec:separator} we control the
cost of moving both endpoints into such a bag.

\subsection{Metrics and conditional gluing}\label{sub:metric}

Throughout the proof $\Delta$ by itself is the diameter, while $\Delta u$ denotes
a pair difference of a scalar. Restore deleted joining edges at the distance of
their endpoints in the final graph and reduce all edges to endpoint distances.
Every new edge is realized in the old graph by a shortest path, so distances are
unchanged. In a given piece, a segment of a path between two piece vertices with
no interior vertex in that piece lies in one branch of the tree off the piece,
unless the segment is a single edge of the piece itself. Indeed each exterior
vertex has its occurrence subtree in one branch, and an edge forces a common
occurrence of its ends. Both endpoints of an exterior segment belong to the same
adhesion, by running intersection. This also covers an edge whose two endpoints
are in the piece but which is recorded somewhere else. Use the corresponding
clique edge, or erase a return to the same point. Thus the intrinsic metric of the
completed piece equals $d$ restricted to it.

Root the tree. Write $A$ for a piece's intersection with its parent
and set $A=\varnothing$ at the root. If the bag laws have equal total mass
and agree on adjacent intersections, we glue them by dividing by their
common mass, sampling the root row, and sampling the children independently
conditional on the bits already assigned on their intersections. Every
pattern sampled with positive probability has the required conditional law.
Running intersection gives a consistent global assignment. Restoring the
mass gives all the specified marginals. For zero mass take the zero law.
In particular, edge upper bounds in the bags imply the global upper bound,
and a common one-mass prescription survives gluing.

\subsection{Comparing a random sweep with a short list}\label{sub:compare}

\begin{lemma}[Comparison on an adhesion]\label{lem:compare}
Let $\delta>0$. Suppose an interface contains at most $k$ points. Put $m=2^k$, $n=2m$,
$\zeta=1/n$. Suppose a finitely supported random scalar $\widetilde u$ has mean
$u$ there and satisfies
\begin{equation}\label{eq:flat}
 \mathbb E|\widetilde u_i-\widetilde u_j|\le\max\{|u_i-u_j|,2\delta d(i,j)\}
\end{equation}
for every interface pair. There are $m$ functions $e_S$ on the whole
metric space with $\Lip(e_S)\le4\delta$ such that on the interface
\begin{equation}\label{eq:compare}
 (1-\zeta)[u]+\zeta\mathbb E([\widetilde u])\preceq
 \frac1{2m}\sum_S([u+e_S]+[u-e_S]).
\end{equation}
We may normalize each $e_S$ to vanish at a fixed vertex $o$. All sweeps
use a common interval large enough to contain their values.
\end{lemma}

\begin{proof}
Order the points by decreasing $u$ and subtract the modular support of a
submodular test $F$ as in \sect{sub:lift}. The resulting $F_0$ has zero
integral against $[u]$. Write $w_S$ for the mass of $S$ in $\mathbb E([\widetilde u])$.

If a nonconstant row $S$ has $w=w_S>0$, for every $i\in
S,j\notin S$ one has
\[
 w\le {\mathbb E}(\widetilde u_i-\widetilde u_j)_+\le u_i-u_j+4\delta d(i,j).
\]
Indeed a mean gap of magnitude at least $2\delta d(i,j)$ forces the sign almost
surely by equality in the absolute-value estimate. A smaller mean gap gives
$w\le2\delta d(i,j)$. The function $e_S(x)=\max_{i\in S}(w-u_i-4\delta d(i,x))$
has Lipschitz constant at most $4\delta$ on the whole graph. On $S$ we have
$u+e_S\ge w$ by testing the point itself. On its complement in the interface we
have $u+e_S\le0$ by the displayed inequality. The plus sweep has at least the gap
$w$ for that row.

Give one pair of slots to each such $S$ and pad the list with zero
perturbations. The plus sweeps alone contribute at least
$\zeta\sum_S w_S F_0(S)$ on the right of \eqref{eq:compare}. Every other
term is nonnegative. Equal total masses and one-masses restore the modular
part. Subtracting $e_S(o)$ from each perturbation translates its threshold
interval and leaves the paired mean unchanged.
\end{proof}

\subsection{Passing a law to the next piece}\label{sub:pass}

Normalize $\min h=0$. We use $[-4\Delta,4\Delta]$ for all sweeps and
write $T_0=4\Delta$. The list at a piece consists of functions on the whole
vertex set. The trace passed to it is a measure on its input $A$. We
maintain the inequality
\begin{equation}\label{eq:incoming}
 \mu_A\preceq\left.\frac1N\sum_{i=1}^N[h+F_i]\right|_A.
\end{equation}
At the root the sole pattern on $\varnothing$ has mass $2T_0$.

Use $N=(n-1)k!+1,\ a=1/(16N),\ 0<\delta<a/100$. Initialize the list with $N$
copies of $h$ and assign weight $1/N$ to each sweep. Maintain that the actual
incoming trace is dominated in submodular order by this list mixture restricted to
the input. Among the $N$ entries $h+F_i$ choose $n$ with a common order on
$A$ and average them to $u$. Such entries exist since there are at most
$k!$ orders after breaking ties. Every sweep mass, including the mass
of each constant row, is affine in a fixed ordering. Consequently this
averaging preserves the whole trace on $A$.

In a cell construction below we will draw a scalar $\widetilde u$ of mean $u$
which agrees with $u$ on $A$ in every outcome and satisfies \eqref{eq:flat}
on each restored piece edge. For each realization form $\sigma_{\widetilde u}$ on
this bag by leaving the unchosen terms in the list unchanged and replacing
the chosen contribution by
\[
             \frac nN\big((1-\zeta)[u]+\zeta[\widetilde u]\big).
\]
Its restriction to $A$ is exactly the right side of \eqref{eq:incoming}.
Lemma~\ref{lem:lift} gives an extension $\lambda_{\widetilde u}$ of $\mu_A$ with
$\lambda_{\widetilde u}\preceq\sigma_{\widetilde u}$. Take $\lambda=\mathbb E\lambda_{\widetilde u}$ for the
bag law. The order of these operations gives, simultaneously for all pairs,
\begin{equation}\label{eq:fluctuate}
 \mathbb E|\Delta m_{\sigma_{\widetilde u}}|\le D_\lambda\le\mathbb E D_{\sigma_{\widetilde u}}.
\end{equation}
Indeed the lift preserves the individual one-masses in each realization,
and disagreement is submodular. Averaging $\sigma_{\widetilde u}$ before lifting would
lose the lower bound from the fluctuations.

For example, take an empty input and a sweep of $(1,0)$ or $(0,1)$
with equal probabilities. Any lift preserving the individual one-masses
in each outcome has disagreement at least one. After averaging, the
sweep of $(1/2,1/2)$ is a permissible smaller law by submodularity on
the two singleton rows. Its disagreement is zero.

For each child pass the actual trace $\lambda|_T$ on its adhesion $T$.
Apply Lemma~\ref{lem:compare} to $\widetilde u|_T$, using that every pair of $T$ is a
restored edge. Replace the chosen slots by $u\pm e_S$ on the whole graph,
separately for this child. Transitivity gives \eqref{eq:incoming} for its
new list. Normalize the perturbations at a fixed $o$. By Lemma~\ref{lem:list},
$\sum_i F_i=0$ and $\Lip(F_i)\le(N-1)a<1/16$, since $4\delta<a$.
Thus $|F_i|\le\Delta/16$. The additional random term below is bounded by
$\Delta$, so the common cutoff is sufficient.

\subsection{The local estimate inside a core}\label{sub:core}

Fix the incoming data. All statements about means in this construction
are conditional on the choice of cells, which we make first.

Write $Q=A\cup Z_J$, adding any one root vertex if empty, and $\rho=d(\cdot,Q)$.
On each component of the core $J-Z_J$ write $d_*$ for the distance
with edge lengths $\max(|\Delta u|,\delta d)$. These lengths are
positive, make $u$ 1-Lipschitz and give $d_*\ge\delta d$. Apply
Lemma~\ref{lem:cells} with $Y=V(J)$, $\lambda_0=1$ and the whole-graph
partitions. Use the resulting cells and weights.
Any two cell points are within $R$ in $d$. Their shortest path in the piece avoids
$Q$ because $\rho>16R$, so it lies in the core and $d_*\le2d$ there.

Restrict the core law of height $u$ to each cell. Lemma~\ref{lem:hit}
produces bits $Y_x$ with the order of every tight core edge. As
$\delta d\le d_*\le2d$ within a cell, for $l=d(x,y)$ we have
\[
       e^{-4}\beta\delta l/(2R)\le\Pr(Y_x\ne Y_y)\le2l/R.
\]

Set $\theta=\delta/16$ and $\widetilde u=u+\theta X$ with the centered bit
field of Lemma~\ref{lem:center}. In a cell, on an edge with
$|\Delta u|\ge\delta l$ the new length is $|\Delta u|$, so the bits
are nested in this order. The error of at most $3\theta l$ cannot
reverse it. Hence $\mathbb E|\Delta \widetilde u|=|\Delta u|$. On a flatter
edge $\mathbb E|\Delta \widetilde u|\le\delta l+5\theta l\le2\delta l$.
Across cells or at an uncovered point the perturbation has mean zero
and magnitude at most $2\theta l$. Convexity bounds the expected
absolute increment by the average at those two extremes, namely
$\max(|\Delta u|,2\theta l)$. This proves \eqref{eq:flat} on every
restored piece edge, including those incident to $Q$.

For edges with $|\Delta h|\ge l/2$ the increments of all unperturbed scalars have the
same sign and magnitude at least $7l/16$, so the average upper cost is exactly
$|\Delta h|$. On all other edges the individual expected costs are at most $5l/8$.
In the first case the common sign and mean give equality. In the second
case $|\Delta u|\le9l/16$ and \eqref{eq:flat} suffices. Thus by
\eqref{eq:fluctuate} the expected bag law is nonexpanding on edges.
Its one-masses equal $T_0+h$. For every preparation of cells and lists,
glue the actual bag laws as in \sect{sub:metric}, and then average over
preparations. Denote the resulting law by $\mu_0$ and its distance by $D_{\rm loc}$.

Put $\tau=\alpha/576$. For a pair in the piece with $l\le\tau\rho(x)$, the event
of correct parity and padding gives $l\le\alpha R/12$,
forcing $y$ into the cell. With $l>0$, a changed bit gives
$|\Delta(\widetilde u-u)|\ge3\theta\alpha R/4$. Therefore, given these cells,
\[
 {\mathbb E}|\Delta(\widetilde u-u)|\ge c_2l,\qquad
 c_2=3\theta\alpha e^{-4}\beta\delta/8.
\]
The one-masses before averaging equal $T_0+h+(\widetilde u-u)/N$ since $n\zeta=1$. For a
centered variable $X$, $\mathbb E|v+X|\ge\mathbb E|X|/2$ by Jensen and the
triangle inequality. The distance $D_{\rm loc}$ consequently has lower factor
$\gamma_0=\pi c_2/(4N)$ on every such local pair, independently of the incoming
data.

\subsection{Auxiliary sweeps and reservations}\label{sub:reserve}

A \emph{station} is a bag of size at most $k$ at which we update a list.
Here we use the input $A$ as the station. We use a separate list for
each auxiliary law. Following \cite[\S\S3--5]{OT}, we reserve pairs of
indices to keep a perturbation fixed over a sequence of updates.

For each auxiliary law separately take $N_q=2q+(k!)^2+2$ scalar functions
$F_i$, initially zero, and $L_q=3(N_q-1)$. Here $q$ is an upper bound on
the number of simultaneously reserved pairs, including temporary ones.
Slots in such a pair cannot be updated until released. Every update chooses
two free indices with the same order for $h+F_i/L_q$ and the same order for
$h-F_i/L_q$ on the current station. There are at most $(k!)^2$ such order pairs.
Choose the indices before drawing any fresh noise. Replace the selected $F_i,F_j$
by $f\pm g$ with $f$ their average, $g$ zero on the station,
$\operatorname{Lip}(g)\le3$ and $|g|\le3\Delta$. Lemma~\ref{lem:list} for two
changed indices, applied both to differences and to values, gives Lipschitz
constant $L_q$ and magnitudes at most $L_q\Delta$. Thus $[-4\Delta,4\Delta]$ works
with margin greater than the diameter after shifting $\min h=0$.

For each index give weight $1/(2N_q)$ to each of the two sweeps $h\pm F_i/L_q$.
The full oriented trace on the station is preserved, since both orders are
respected in averaging. Total mass is $8\Delta$ and one-mass is $4\Delta+h$. The
average over the two signs has distance $\max(|\Delta h|,|\Delta F_i|/L_q)\le d$.
While the new pair stays untouched, its contribution to any pair in the recorded
bag is at least $2|\Delta g|/(N_qL_q)$ by the triangle inequality. Releasing
indices leaves their values in the list. At a branch pass a separate copy of the
current memory to each child. These updates therefore glue to nonexpanding height
laws. For a temporary update at each input use $q=1$ and record the resulting law
on its piece before the next update.

Now consider a pair in a bag at distance $l=d(x,y)>0$ with
$d(x,A)\ge l/16$. We use two temporary laws together with $D_{\rm loc}$.

\begin{itemize}
\item If $\rho(y)<l/64$, choose $z$ uniformly in $Q$ and take
  $g(v)=\min(d(v,z),d(v,A))$. With probability at least $1/(a_{\rm exc}+k+1)$ the chosen $z$
  is nearest to $y$, giving gap at least $3l/64$.
\item If $l\le\tau\rho(y)$ use the local bound from $D_{\rm loc}$ with the endpoints swapped.
\item Otherwise $l/64\le\rho(y)<l/\tau$. Use the random contraction
  of Lemma~\ref{lem:cells} on the whole graph with $\lambda_0=\tau$.
  On its good event at $y$ the diameter satisfies
  $\tau l/3072\le R<l$. The expected gap is at least
  $\pi\alpha\tau l/24576$.
\end{itemize}

The temporary scalars vanish on $A$ and their magnitudes are at most $\Delta$.
Let $\mu_1$ be the equal mixture of the two temporary laws and $\mu_0$.
Its distance $D_{\rm aux}$ has lower factor
\[
 \gamma=\tfrac14\min\left\{\gamma_0,\quad
 \frac{2}{N_1 L_1}\frac{3}{64(a_{\rm exc}+k+1)},\quad
 \frac{2}{N_1L_1}\frac{\pi\alpha\tau}{24576}\right\}>0
\]
whenever at least one endpoint is at distance at least $l/16$ from the
input. This also covers an empty input and a piece contained in $Q$.

\subsection{Keeping a scale active}\label{sub:frozen}

In a rooted decomposition, the \emph{input} of a bag is its intersection
with its parent, empty at the root. A dyadic $s$ is \emph{active} if
some input pair has distance in $[s/2,4s]$. Each input pair accounts
for at most four scales. A \emph{run} begins at a bag where $s$ is active
and its parent has inactive input. It continues down each branch as
long as activity persists. Write $S$ for the input at the start of
the run.

\begin{lemma}[Common bags]\label{lem:common}
Let $D_0,D_1$ be pseudometrics on the graph with $D_0\le Ud$ for some $U>0$.
Suppose for every pair in a bag at distance $l>0$ we have
$D_0(x,y)\ge\gamma l$ if either point is at distance at least $l/16$
from the input. Fix $0<\epsilon\le\min(1/8,\gamma/(8U))$.
If the scale $s\le l<2s$ is active and either point is at distance
at least $\epsilon s$ from $S$, suppose $D_1(x,y)\ge\omega l$.
Then on every common-bag pair
$\max(D_0,D_1)\ge\min(\gamma/4,\omega)d$.
\end{lemma}
\begin{proof}
At an inactive input, if both points were closer than $l/16$ to it,
their nearest representatives would be at distance in
$[7l/8,9l/8]\subset[s/2,4s]$, a contradiction. At an active input
it remains to consider two points within $\epsilon s$ of $S$.
Their nearest representatives in $S$ are at distance
$l'\in[3s/4,9s/4]$. In the parent of the first bag of the run, $s$ is
inactive and $[7l'/8,9l'/8]\subset[s/2,4s]$. The same argument gives
$D_0\ge\gamma l'$ there. Returning to the original pair costs at most
$2U\epsilon s$, leaving at least $\gamma s/2\ge\gamma l/4$.
\end{proof}

For the scale law take $q_{\rm run}=4\binom k2$, release inactive pairs
before new launches, and retain a pair of indices for each continuing
scale. Fix $0<\epsilon<\min(1/8,\gamma/16)$. At the start of a run
take a padded partition at $r=\epsilon s$ with independent fair
bits on parts $Q'$. For $v\in Q'$ use the scalar
\[
 g(v)={\rm bit}(Q')\min(d(v,S),d(v,V\setminus Q'),r).
\]
The bound $s\le2\Delta$ follows from activity. This is 1-Lipschitz, vanishes on
$S$, and is frozen along exactly this run in each branch. Write
$\mu_{\rm run}$ for this law and $D_{\rm run}$ for its distance. For a pair in a bag
at $s\le l<2s$, if one endpoint is at distance at
least $\epsilon s$ from $S$, that endpoint is padded with probability at least
$\pi$ at launch. The parts are distinct. Choosing the bits one and zero in that
order has probability $1/4$, giving
\[
 D_{\rm run}(x,y)\ge\pi\alpha\epsilon s/(2N_{q_{\rm run}}L_{q_{\rm run}}).
\]
All scale choices, including selection of the run to test, depend on geometry alone.

Apply Lemma~\ref{lem:common} with $D_0=D_{\rm aux}$, $D_1=D_{\rm run}$ and $U=1$.
Thus the sum of distances satisfies on each bag
\[
 F=D_{\rm aux}+D_{\rm run}\ge c'd,\qquad
 c'=\min\{\gamma/4,\pi\alpha\epsilon/(4N_{q_{\rm run}}L_{q_{\rm run}})\}>0.
\]
The sum of laws has height $2h$. We normalize at the end of
\sect{sec:separator}.

\section{Distances to separators}\label{sec:separator}

For pairs in different bags we estimate distances to separating
intersections. The same geometric argument will also apply to the
small bags of a bounded-treewidth graph in \sect{sec:treewidth}.

\subsection{A schedule independent of the depth}\label{sub:schedule}

Subdivide each decomposition edge by its intersection bag and attach a
singleton leaf $\{x\}$ at each occurrence of a vertex $x$ in an original bag.
Add a singleton root above the old root, using a vertex of the old root bag.
Only the inserted bags are called stations. They all have size at most
$k$ even when an original piece is large. For the moment we need only
running intersection and edge coverage. In particular, every
path in the graph from a descendant vertex to a vertex on the other side
of a station meets that station.

A \emph{launch} proposes a pair of indices. Keep the pair unchanged
through its release station, called its \emph{retirement}, which may
be the launch itself. At a branch copy the list for each child. At a
singleton leaf retire all surviving pairs.

Let $E$ be a disagreement distance satisfying $E\le Ud$ with $U\ge1$.
For a constant $b_0>0$ set
\[
 K_0=1+(1+U)/b_0,\qquad H_0=200K_0,\qquad m_0=2k^2+2.
\]
On a downward path to a singleton $\{x\}$, distance from $x$ to the
successive stations decreases weakly. Every graph path to an earlier
station passes through each intervening station. Likewise, from a
vertex $p$ of the current station the distances to earlier launch
stations decrease weakly in chronological order.

\begin{definition}[Reservation schedule]\label{def:schedule}
Launch a permanent pair at the singleton root. At each later station
$P$ append its proposal to the list of surviving reservations. Let
$A_1,\ldots,A_m$ be their launch stations in order, including $A_m=P$.
If $m\le m_0$, retain the whole list. Otherwise, for each ordered pair
$p,q\in P$, $p\ne q$, and each
\[
          T\in\{4K_0d(p,q),\ d(p,q)/20\},
\]
protect index $j$ if $2\le j\le m$ and
\[
                d(p,A_{j-1})>T\ge d(p,A_j).
\]
Retire the youngest unprotected index other than the root, after all
tests at $P$. All protections expire at the end of this step.
\end{definition}
Monotonicity gives at most one protected index per threshold and
ordered pair. At most $2k(k-1)$ indices are protected, leaving
a permissible retirement whenever $m=m_0+1$.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.65cm,y=0.39cm,font=\small]
\draw[-{Stealth}] (-.55,0)--(5.6,0) node[right] {$j$};
\draw[-{Stealth}] (-.55,0)--(-.55,5.8) node[above] {$d(p,A_j)$};
\draw[dashed] (-.55,3)--(5.45,3) node[right] {$T$};
\draw[thick] (0,5)--(1,4.4)--(2,3.7)--(3,3)--(4,1.5)--(5,0);
\foreach \i/\h in {0/5,1/4.4,2/3.7,3/3,4/1.5,5/0}{
 \fill (\i,\h) circle (1.6pt);
 \node[below] at (\i,-.1) {$A_{\the\numexpr\i+1\relax}$};}
\draw[thick] (3,3) circle (4pt);
\draw[-{Stealth}] (3.8,5.2) node[right] {protected} -- (3.08,3.3);
\end{tikzpicture}
\caption{Last six entries, renumbered. Crossing the threshold
protects the fourth even at equality.}
\label{fig:protect}
\end{figure}

\begin{lemma}[Retirement estimate]\label{lem:retire}
Use the preceding schedule. Let $S$ be a separating station between a
parent-side occurrence of $y$ and the descendant leaf $\{x\}$, and put
$e=E(x,y)$. Assume the following estimates with $G\ge1$.
\begin{enumerate}
\item For a launch $A$ at or below $S$ on the path to $x$, and $z$ in a
station on that path from launch through retirement,
$E(y,z)\ge b_0d(z,A)$.
\item Suppose a reservation launched at $A$ is present at a station $P$
at or below $S$ on this path. Put $D=d(x,A)$, $t=d(x,P)>0$, and let
$r$ be the distance from $x$ to its retirement station. Then
\begin{equation}\label{eq:gaptest}
                      t\le G\max(e,r)
\end{equation}
whenever either $D\le H_0t$ or, for some nearest $p\in P$ to $x$,
each $q\in P$ has $d(p,q)<t/4$ or $d(p,q)>10D$.
\end{enumerate}
Then $d(x,S)\le(K_0G)^{m_0}E(x,y)$.
\end{lemma}

\begin{proof}
The case $x\in S$ is immediate. Take $s=d(x,S)>0$ and $e=E(x,y)$.
If $S$ is the singleton root, apply the second estimate there to the
permanent reservation, with $D=t=s$ and $r=0$. Otherwise count the
old reservations present on arrival at
$S$, before its proposal. Process these from youngest to oldest. For one old
anchor $A$ let $r$ be the distance from $x$ to its retirement station, zero at the
leaf, and $l$ the minimum of $s$ and the corresponding retirement distances for
younger old entries. The needed estimate is
\[
l\le K_0G\max(e,r).
\]
If $r\ge l$ it is immediate. Otherwise $D=d(x,A)\ge s$. For $D\le H_0s$ use the
first gap test at $S$ and $l\le s$.

For $D>H_0s$ we identify a successor to $A$.
If there are no younger old entries, take the proposal $A'$ at $S$ while it is
under consideration. Otherwise every younger old entry actually retires before
$A$, since $r<l$ and distances to stations weakly decrease along the path. At the
last such retirement its own station's proposal survives, since only one entry is
removed. Just after the removal take the first entry $A'$ after $A$. Its launch
occurred at or after $S$ and at or before this last retirement, so $l\le
d(x,A')\le s$. No later insertion can come between the two. The proposal rejected
at $S$ is also allowed in the case with no younger old entries.

Write $t$ for the retirement distance of $A'$, zero at the leaf. At a nearest
vertex of that station the launch estimate implies
\[
b_0(d(x,A')-t)\le e+Ut,\qquad l\le K_0\max(e,t).
\]
Here $y$ is on the parent side because $A'$ was launched at or below $S$. If
$t\le\max(e,r)$ this suffices. Otherwise $A'$ is actually removed at a station $P$
while $A$ immediately precedes it. Let $p$ be nearest to $x$ in $P$, $u=d(p,A')$,
$v_0=d(p,A)$. The same launch estimate gives $b_0u\le e+Ut$, so $u\le K_0t$. Also
$u\le2s$ and $v_0\ge D-s$. For any $q\in P$ with $t/4\le w=d(p,q)\le10D$, if
$w\le40s$ then
\[
u\le K_0t\le4K_0w\le160K_0s<D-s\le v_0 .
\]
If $w>40s$, then $u\le2s<w/20\le D/2<D-s\le v_0$. Either threshold would protect
$A'$, a contradiction. Thus the second gap test applies to $A$ at $P$, giving
$t\le G\max(e,r)$ as required.

Since $K_0G\ge1$, each previous minimum is at most $K_0G$ times the maximum of $e$
and the updated minimum. The permanent root takes the last minimum to zero. There
are at most $m_0$ decreases to account for. We obtain $d(x,S)\le C E(x,y)$ with
$C=(K_0G)^{m_0}$. All choices of tested reservations depend only on geometry and
the already averaged deterministic distance $E$, so no conditioning on success
across a long chain is used.
\end{proof}

\subsection{Passing a threshold down the tree}\label{sub:refresh}

For the separator law $\mu_E$ use the lists of \sect{sub:reserve} at
the inserted stations and the schedule of Definition~\ref{def:schedule}.
Take $q_E=m_0+1$, $N_E=N_{q_E}$ and $L_E=L_{q_E}$. The extra pair
allows a proposal while the retiring pair is still present.
At an update choose free slots before drawing the fresh perturbation.
A reserved pair is left out of all later updates through its retirement
station. We first fix the entire preparation of the lists. An original
piece uses the list passed down by its parent station.

\smallskip
\noindent\emph{Coupling the local sweeps.}
At the root, before its update, draw a triple $(i,\varepsilon,t)$
uniformly from
$\{1,\ldots,N_E\}\times\{-1,1\}\times[-T_0,T_0]$, where $T_0=4\Delta$.
The corresponding row in a piece uses the one scalar
$V=h+\varepsilon F_i/L_E$ and the bits $\one_{\{V>t\}}$.
At a branch pass the same triple to each child, using independent
fresh randomness in the child subtrees. At each station $P$ perform
the following operations in order.

\begin{enumerate}
\item If $i$ is in the pair being updated, keep $\varepsilon$ and
redraw $(i,t)$ from the uniform distribution on the outgoing pair
and interval conditional on the same bit pattern on $P$. Otherwise
leave the triple unchanged.
\item If the resulting index is reserved, including at launch and
retirement, keep its index and sign and redraw $t$ uniformly in the
interval containing it between consecutive distinct values in
$\{V(p):p\in P\}\cup\{-T_0,T_0\}$. Then release any retiring pair.
\end{enumerate}

In the first operation the summed station traces of the two chosen
sweeps agree before and after the update \emph{for each sign separately},
by the common order and vanishing perturbation of \sect{sub:reserve}.
Thus each pattern class has the same mass on the two sides. Resampling
within the class takes uniform input to uniform output. The second
operation preserves uniform measure on each interval. Null endpoints
may be ignored. Both operations preserve all station bits. Induction
and running intersection now give a global row with exactly the
required uniform triple marginal at each piece. Multiplying its law
by $2T_0$ gives one-masses $T_0+h$ and distance $D\le d$ for this
preparation. Write $E$ for the distance after averaging preparations.

\begin{lemma}[Frozen threshold]\label{lem:refresh}
Fix a signed index with scalar $V$ frozen from a station $P$ through a
descendant station $Z$, allowing $P=Z$. Let $y$ occur on the parent
side of $P$ and $z\in Z$. Write $\mathcal B_P(V)=V(P)\cup\{-T_0,T_0\}$.
For every fixed preparation,
\begin{equation}\label{eq:refresh}
  2N_E D(y,z)\ \ge\ \dist(V(z),\mathcal B_P(V)).
\end{equation}
\end{lemma}
\begin{proof}
At $P$, just before the second operation, restrict to the given signed
index. Its unnormalized threshold measure is $dt/(2N_E)$. Conditional
on this triple, the future draws on the branch to $Z$ are independent
of the parent-side bit, including when that bit lies on the interface.

Let $q(t)$ be the conditional probability of activity at $z$. To obtain
$q$, start with $\one_{\{t<V(z)\}}$ and work backwards from $Z$ through
$P$. Each step replaces a function by its mean on each interval of
the station. Indeed the index is unchanged along the segment, and the
threshold is uniform on its current interval after each refresh. Each
averaging operation preserves the integral and maps nonincreasing
functions to nonincreasing functions. Hence $q$ integrates to $T_0+V(z)$,
is nonincreasing, and is constant on the intervals at $P$.

For any parent-side bit the conditional error is at least
$\min(q(t),1-q(t))$. A minimizing prediction is a threshold at some
$b\in\mathcal B_P(V)$, by monotonicity and constancy on intervals.
Counting only the selected signed index gives
\[
\begin{aligned}
  2N_E D(y,z)&\ge\int_{-T_0}^{T_0}\min(q(t),1-q(t))\,dt\\
  &=\int_{-T_0}^{T_0} |q(t)-\one_{\{t<b\}}|\,dt
    \ge |V(z)-b|.
\end{aligned}
\]
The bound is independent of the number of stations traversed.
\end{proof}

\subsection{Verifying the two estimates}\label{sub:noise}

Set $w=1/(2N_E L_E)$, $b_0=w/(16k)$ and $U=1$. This fixes
$K_0=1+2/b_0$, $H_0=200K_0$ and the schedule before sampling.
Put $\eta=1/(2H_0)$. At a launch $A$ use $h_A=d(\cdot,A)$ and
$g=\xi h_A+v$,
using the uniform distribution on the $8k$ equally spaced points of $[1,2]$ for
$\xi$. For the dyadic bumps use padded partitions of diameter $\eta R$ and
independent coefficients on the
$8k$-point grid of $[0,1]$, all independent of $\xi$. Each bump on a part $Q'$ is
\[
 \min(d(\cdot,V\setminus Q'),\eta R,(h_A-R/2)_+,(4R-h_A)_+).
\]
At each scale the nonnegative weighted sum is 1-Lipschitz, including across
distinct parts. At most three scales are nonzero at any point. Dividing the sum by
six gives a 1-Lipschitz $v$ with $0\le v\le\eta h_A$. Consequently $g$ meets the
magnitude and Lipschitz bounds. For $D_A=h_A(x)>0$ take $R\le D_A<2R$. On padding
at $x$ its special bump has amplitude at least $a_*D_A$, where
$a_*=\alpha\eta/12$, and vanishes at distances greater than $\eta D_A$ from $x$.

Consider the outgoing sweep $V=h+(f+g)/L_E$.
Suppose for a true vertex $x$ and station $P$ that for each $p\in P$
the difference $V(x)-V(p)$ has absolute slope at least $cT/L_E$
in some fresh grid coefficient, with $0<c\le1$ and $0<T\le\Delta$.
We may condition on the partitions and separately for each comparison
on the other coefficients. The interval giving an absolute gap less
than $cT/(8kL_E)$ has length at most $1/(4k)$. It contains at most
three points of the $8k$-point grid. Thus with probability at least
$1/2$ all gaps are at least $cT/(8kL_E)$ simultaneously. The cutoff
endpoints have margin at least $\Delta$.

For the first estimate take $P=A$ and $x=z$ in a station through
retirement. If $T=d(z,A)>0$, the levels on $A$ are fixed and $\xi$
has slope $T/L_E$ at $z$. Use $c=1$ and average \eqref{eq:refresh}.
For every parent-side $y$ this yields
\[
                    E(y,z)\ge wT/(16k)=b_0d(z,A).
\]
The case $T=0$ is immediate.

For the second estimate take $c=a_*$ and $\vartheta=a_*/(8k)$.
Suppose the slopes above are available on a padding event of probability
at least $\pi$. The simultaneous gap $\vartheta T/L_E$ at $x$ then
has probability at least $\pi/2$. The occurrence of $x$ may be beyond
retirement. Let $Z$ be the retirement station and $z\in Z$ nearest to
$x$, with $r=d(x,z)$. A reservation surviving to the leaf uses $z=x$.
The scalar $V$ is defined on the entire graph and is $2$-Lipschitz,
so the gap at $z$ is at least the gap at $x$ minus $2r$. Averaging
\eqref{eq:refresh} at $z$ and using the triangle inequality gives
\[
  w\pi\vartheta T/2\le E(y,z)+r/N_E
       \le e+(1+1/N_E)r,\qquad e=E(y,x).
\]
Thus $T\le G\max(e,r)$ with $G=6/(w\pi\vartheta)$.

To obtain \eqref{eq:gaptest}, put $D_A=d(x,A)$, $t=d(x,P)>0$ and
$T=t$. If $D_A\le H_0t$, the distinguished bump at $x$ misses $P$
because $\eta D_A\le t/2$. Its coefficient has the required slope
for all comparisons. In the other case let $p$ be as in the second
hypothesis of Lemma~\ref{lem:retire}. A shortest path from $x$ to $A$
meets $P$ at some $z_0$ with $d(p,z_0)\le t+D_A$. Thus $z_0$ belongs
to the near group. For every near $z$ we have
\[
 h_A(x)-h_A(z)\ge d(x,z_0)-d(z_0,z)>t/2.
\]
Use $\xi$ for this comparison and the distinguished bump for every
far vertex, which lies outside its support. This verifies the second
hypothesis. The estimates concern the averaged distance, so simultaneous
success at many stations is unnecessary.

\subsection{Completion of the assembly argument}\label{sub:assembleend}

\begin{proof}[Proof of Theorem~\ref{thm:assembly}]
Use the distances $D_{\rm aux},D_{\rm run}$ of \sect{sub:frozen} and $E$ just constructed.
Put $C=(K_0G)^{m_0}$. For arbitrary vertices use the least common ancestor bag
$B$ of their topmost
original occurrences. Each endpoint outside $B$ has a first separating adhesion
below $B$, with the other endpoint on its parent side. Lemma~\ref{lem:retire}
implies $d(x,B),d(y,B)\le CE(x,y)$. Using nearest representatives in $B$, the
lower estimate $F\ge c'd$ on common bags, and $F\le2d$ globally proves
\[
 c'd(x,y)\le F(x,y)+2(c'+2)CE(x,y).
\]
Thus $(\mu_1+\mu_{\rm run}+\mu_E)/3$ has the required height, is nonexpanding and has lower factor
$c'/[3\max(1,2(c'+2)C)]$. A singleton uses the empty law. All constants depend
only on the announced parameters.
\end{proof}

\section{Order and variation on bounded-treewidth graphs}\label{sec:treewidth}

A law on the vertices of a vortex must eventually extend to the entire
ambient graph. For this operation we will use two properties stronger
than ordinary control of distances.

\begin{theorem}[Bounded treewidth]\label{thm:width}
Let a finite connected positively weighted graph
of metric $d$ admit a tree decomposition of bag size at most $k$. For any
contraction $h$ and fixed $0<\alpha_{\rm ord}\le1/4$ there is an oriented law with one-mass
increments $\Delta h$ and $cd\le D\le Ud$. The mass varying anywhere in
any given ball of radius $r$ is at most $Ur$. Every positive row is increasing on every ordered
pair with $h(y)-h(x)\ge\alpha_{\rm ord} d(x,y)$. The constants $c>0,U<\infty$ depend only on
$k,\alpha_{\rm ord}$.
\end{theorem}

Variation means the measure of the rows that are nonconstant on the ball.
In particular $D\le Ud$. Here $\alpha_{\rm ord}$ is an order threshold. Write $p>0$
for a common lower bound on both padding parameters in \eqref{eq:padding},
including for graphs obtained by adding pendant vertices. Their treewidth
is bounded by $\max(k-1,1)$. We develop the scalar list method of
\cite[\S\S3--5]{OT} to keep the order and variation estimates under
resampling. We call the original vertices \emph{true vertices} to
distinguish them from the auxiliary vertices used in the proof.

\subsection{Connected covers and markers}\label{sub:markers}

At each scale $R$ we use a cover by connected vertex sets of weak
diameter at most $MR$ and multiplicity at most $M$, with each ball of
radius $R$ contained in a member. Here $M$ depends only on $k$.
Indeed, by Distel~\cite[Theorem 13]{Distel}, at scale $4R$ we have
boundedly many families of $4R$-separated sets of diameter $O_k(R)$
covering the vertices. Enlarge each set by $R$ and split into induced
connected components. Sets in each family remain disjoint. The ball of
radius $R$ about a point in an original set remains in one component,
since the ball is connected by shortest paths.

We use lists of scalar levels on vertices, perturbed by functions called
fields. Start all fields at zero. Use positive dyadic scales. A station $B$ is a small
interface in the rooted decomposition. Write $B^+$ for $B$ together with the
markers described below. Along each branch, an update changes the list of fields
at a station. Reserving a pair of slots means forbidding their subsequent
selection until released. On branching copy the current list and reservations to
every child. The random preparations and the later resampling of rows will be
specified separately.

Write $A=100M$. At any dyadic scale $R$ the bags meeting a connected cover
set form a subtree by running intersection and edge coverage. At most $kM$ such
subtrees pass through a bag. Greedy coloring by increasing depth of their topmost
bags uses $kM$ colors, since every earlier neighbor contains the current topmost
bag. The same holds if the colors were chosen before inserting the extra
intersection and singleton bags, since their true vertex sets lie in existing
bags.

Use the dyadic scales immediately below and above each positive pair
distance, including that distance if dyadic. For each oriented shortest
path between true vertices let $u$ interpolate their heights linearly
in arclength. For each positive discrepancy $r=|u-h|$ at a path vertex,
also include the dyadic $R$ with $AR\le r<2AR$. There are only finitely
many simple paths. For each cover set $C$ at each included scale,
fix $c_C\in C$. The level of a leaf is an auxiliary scalar with no
Lipschitz requirement. Use one private leaf of length $MR$ at $c_C$ per marker of
level $bRj$, where $j$ ranges over the integers in the prescribed odd color
residue modulo a power of two $m_{\rm grid}>2kM$. Assign distinct odd residues to the
$kM$ colors. Take $b$ positive dyadic with $m_{\rm grid}b<\epsilon<\alpha_{\rm ord}/100$. Use
exactly the indices satisfying
\[
              (A-2M)R\le |bRj-h(c_C)|\le (2A+2M)R .
\]
In particular the \emph{levels themselves} lie on the common grid, including
for sets with different center heights. Enlarge every bag by all
markers whose cover sets meet it. Call these the \emph{recording bags}
and the markers in each bag its \emph{displayed markers}. The number
through a true vertex per scale is bounded in terms of $M,A,m_{\rm grid},b$ only.

For neighboring bags, markers in their intersection are exactly those whose sets
meet the ordinary intersection $B$. Indeed a connected set touching both sides of
the decomposition edge has to meet the separator, and an individual vertex
occurring on both sides belongs to $B$. If $m$ is through $v\in B$ then, for every
true $x$,
\[
d(x,v)\le d(x,c_C)+MR=d(x,m),\qquad d(v,m)\le2MR .
\]
This proves $d(x,B^+)=d(x,B)$, also valid for singleton stations. An arbitrary
assignment $\pi$ of each such marker to an incident true vertex, fixing true
vertices, is a contraction on the enlarged station. For two distinct leaves use
the path through their attachment points and the two pendant lengths. The enlarged
\emph{metric graph} only gains pendant leaves, keeping its treewidth bounded. Its
\emph{recording bags} may be arbitrarily large.

Distinct displayed markers in a station have unperturbed levels apart by at least
$b\min(R,R')$. At equal scale this uses distinct color residues or distinct grid
values within a single cell. At different dyadic scales it follows by factoring
out the smaller scale and comparing an odd integer with an even one. A field of
Lipschitz constant $L$ small enough leaves the magnitude of a marker's signed
offset from a true incident level between $AR/2$ and $3AR$. Indeed the shift from
moving to the incident point is at most $MR$ and the extra error is at most
$2LMR$. Markers assigned to one anchor keep a fixed strict order. For comparable
scales with minimum at least $1/100$ of the maximum $s$, use $bs/100>4MLs$. For
disparate scales the larger signed offset dominates. The true anchor has scale
zero.

At each station fix the assignment $\pi$ and call the true vertex $\pi m$
assigned to a marker $m$ its anchor. A true vertex is its own anchor.
An anchor and its assigned markers form a group. The scalar levels on a bag
will be the displayed levels plus a perturbation of Lipschitz constant at
most $L$.

\smallskip
\noindent\emph{Counting markers in a level interval.}
Fix one group and one such perturbation. There are at most $m_*$
markers per scale, where $m_*$ is $M$ times the maximum number of
grid indices per cover set. Indeed every assigned marker's set
contains the anchor. For $\rho>0$, an interval of length $W$ contains
levels of at most
\[
      m_*\big(1+\log_2(6+2W/(A\rho))\big)
\]
markers of scale at least $\rho$. To see this, let $R_1\le R_2$
be the smallest and largest such scales, if any. Comparing the
offsets from the same anchor gives $AR_2/2\le3AR_1+W$. Now count
dyadic scales between $R_1$ and $R_2$. We will use this estimate for
the mean level in \sect{sub:update} and for individual levels in
\sect{sub:avoid}.

\subsection{From comparisons in bags to comparisons in the graph}\label{sub:propagate}

An implication between two bits holds whenever their levels are
ordered in every slot. We identify the implications we need.
For a pair with $h(y)-h(x)\ge\alpha_{\rm ord} d(x,y)>0$ fix a shortest path and let $s_i$ be
its vertex arclengths. Use the linear interpolant $u$ between endpoint heights
along this path. Its slope is in $[\alpha_{\rm ord},1]$. At a vertex $v_i$ with discrepancy
$r_i=|u(s_i)-h(v_i)|>0$ take the dyadic $R_i$ with $AR_i\le r_i<2AR_i$, choose a
cover set containing its $R_i$-ball, and a marker within $\epsilon R_i$ of
$u(s_i)$. This is possible since moving to the center uses at most $MR_i$, leaving
$MR_i$ margin in the grid interval, and the spacing is $m_{\rm grid}bR_i$. At discrepancy
zero use the true bit with $R_i=0$. All the scales used are finite in number over
simple shortest paths.

From $i$ take the least later $j$ with $l=s_j-s_i\ge R_i/2$. The remaining
length suffices by $r_i\le2(d(x,y)-s_i)$. The edge bag for $v_{j-1}v_j$ contains
both chosen bits, since $v_{j-1}$ lies in the earlier cover set or $j=i+1$ for a
true bit. The discrepancy is $2$-Lipschitz along the path, giving $R_i\le2l$ and
$R_j\le2R_i+2l/A\le5l$. The unperturbed rise is at least $(\alpha_{\rm ord}-7\epsilon)l$ and
the perturbation error is at most $L(1+14M)l$. Choose $L$ small enough to preserve
the rise. Hence preserving common-bag implications throughout the row construction
propagates activation from $x$ to $y$.

For any closed ball of radius $r$ containing at least two true vertices, reduce
$r$ to the greatest attained distance from the center in that ball. Choose an
included dyadic $R\in[r,2r]$ and a set covering the ball. A lower and an upper
marker of this set bracket every true bit in that ball. A nonconstant row there
forces the two marker bits to differ in that order. If their averaged one-mass
differences equal their level differences, the varying mass is bounded by
$(4A+4M)R\le12Ar$. A singleton ball contributes zero. Thus $U=12A$ works for both
ball variation and $D\le Ud$, with no dependence on any yet-to-be-selected noise
scale.

\subsection{Selecting slots at an enlarged station}\label{sub:slots}

Take $n=2k$ and $N$ total slots, with $L=N^{-5}$, $a=L/(10N)$ and $\eta=L/N^2$.
Choose $N$ sufficiently large as a function of $k,\alpha_{\rm ord}$ only. Each level vector
is $U_i=h_{\rm ext}+F_i$, where $h_{\rm ext}$ is $h$ on true vertices and the grid level on leaves.
Only the fields $F_i$ must be $L$-Lipschitz.

\begin{lemma}[Simultaneous selection]\label{lem:slots}
Given a fixed bound on the number of reserved slots and $N$ sufficiently
large, one can select $n$ free slots at any enlarged station such that if
two selected slots strictly reverse the order of $p,q$, every selected
slot satisfies
\[
|U_i(p)-U_i(q)|\le\eta d(\pi p,\pi q).
\]
\end{lemma}

\begin{proof}
Fix anchors $v\ne w$, $D=d(v,w)$, $J=|h(v)-h(w)|$, and let $s$ be the larger scale
of points $p,q$ assigned to them. A reversal requires
\[
|h_{\rm ext}(p)-h_{\rm ext}(q)|\le L(D+4Ms).
\]
If both scales are at least $s/100>0$, then $bs/100\le L(D+4Ms)$ gives
$s\le200LD/b$. Otherwise a marker of scale $s>0$ has signed offset from its anchor
differing from the other offset by at least $As/3$ in magnitude. Thus
$(A/3-4ML)s\le J+LD$, implying $s\le4(J+LD)/A$. Both bounds give $4Ms\le D$ for
large $N$, using $A=100M$, $J\le D$. Consequently the gap of the $h_{\rm ext}$ values is at
most $2LD$, also true when both points are anchors.

\smallskip
\noindent\emph{Which comparisons must be recorded?}
Set $C_2=10^5(A+1)/b$. Call a point small for this anchor pair if
its scale is at most $C_3 LD$, for a constant $C_3$ chosen to dominate
$200/b$ and $4(C_2+1)/A$. Include the true anchors at scale zero.
We organize the possible reversals into the following finite families.
\begin{enumerate}
\item If $J\le C_2 LD$, both points are small by the preceding bounds.
Use one family comparing the two sets of small points.
\item If $J>C_2 LD$, the comparable-scale case is impossible, since
it would give $J\le2LD+6As$ and $s\le200LD/b$. The larger marker
therefore has scale in $[J/(10A),10J/A]$, by the offset bounds and
$|h_{\rm ext}(p)-h_{\rm ext}(q)|\le2LD$. There are boundedly many such markers. For each
one, say $p$ at $v$, put $J_p=|h_{\rm ext}(p)-h(w)|$.
If $J_p\le C_2 LD$, every reversing partner at $w$ is small, by
the lower offset bound $AR/2$ and the error $2LD$. Use one family
comparing this fixed $p$ to the small points at $w$.
If $J_p>C_2 LD$, a reversing partner has scale in
$[J_p/(10A),10J_p/A]$. Record the exact sign, including ties, on
each of these boundedly many pairs. Include both choices of the
anchor holding the larger marker.
\end{enumerate}

\smallskip
\noindent\emph{Encoding one family.}
On each side of a family use a common reference point $v'$ or $w'$,
the anchor for a small set and the point itself for a fixed marker.
Replace $F_i(p)$ by $F_i(v')$ at an error of at most $2MC_3L^2D$
on the first side, and likewise on the second. For a small marker of
scale below $\eta D/(1000A)$, replace $h_{\rm ext}(p)$ by its anchor height,
at a further cost of at most $3\eta D/1000$. Write $\widetilde h_{\rm ext}$
for these approximations, keeping fixed markers exact. The total
error in a comparison is below $\eta D/10$ for large $N$, since
$L^2/\eta=N^{-3}$.

The remaining small scales lie between $\eta D/(1000A)$ and $C_3LD$.
Their number is $O(1+\log N)$ since $L/\eta=N^2$, with boundedly
many markers per scale at an anchor. Form the sorted list of all
$\widetilde h_{\rm ext}(q)-\widetilde h_{\rm ext}(p)$ for this family and their translates
by $\pm\eta D/3$. The record of slot $i$ for this family is the position
of the single number $F_i(v')-F_i(w')$ in that list, distinguishing
equality from either neighboring interval. This gives at most
$C(1+\log N)^2$ choices.

\smallskip
\noindent\emph{Counting records.}
Concatenate the positions for all families and the exact signs above.
There are at most $k(k-1)$ ordered anchor pairs, each giving boundedly
many families and exact signs independently of $N$. Thus there are at
most $C'(1+\log N)^{C'}$ records. For sufficiently large $N$, after
deleting the boundedly many reserved slots, some record occurs at least
$n$ times. If two of those slots strictly reverse an actual comparison,
the common approximate sign puts one of their approximate differences
within $\eta D/10$ of zero. The two shifted comparisons then put
\emph{all} their approximate differences within $\eta D/3$. Restoring
the error proves the claim. Exact signs and the fixed order within a
group rule out all other reversals.
\end{proof}

\subsection{Updating the selected slots}\label{sub:update}

For the slots selected by Lemma~\ref{lem:slots} let $f$ be their mean level
vector. Replace them by pairs
$f\pm a d(\pi(\cdot),v)$, one per anchor in the station. Pad to $n$ with mean
pairs and use all mean pairs at the empty interface. Extend each distance field as
a contraction on the extended metric and add $\pm a g$ to one designated pair,
where $g$ vanishes on the enlarged station and has Lipschitz constant at most
three. Opposite signs cancel pointwise. In particular all modular integrals on the
station agree for the sums of the old and new sweeps with one common threshold
interval $[-T,T]$.

The perturbations about the mean are $4a$-Lipschitz and sum to zero.
Lemma~\ref{lem:list} bounds each field by $4a(N-1)<L$ in Lipschitz
norm and the field sum remains zero. Since all preparations are finite
and independent of the threshold, choose a common $T$ with margin
$2\diam(V_{\rm ext})+1$ beyond every possible level. This also covers
the intervals used below.

\begin{lemma}[Comparison at a station]\label{lem:station}
On the enlarged station, the sum of the old selected sweep laws is
dominated in submodular order by the sum of the new selected sweep laws.
\end{lemma}

\begin{proof}
Fix a submodular cost $\phi$
and order all station points by decreasing $f$, breaking ties. Subtract the
modular function with constant $\phi(\varnothing)$ and each coefficient equal to
that point's marginal gain after all earlier points. Diminishing returns makes the
residual $\phi_0$ nonnegative on all subsets. It vanishes on every prefix, including
empty and full. For an old selected slot $i$ and threshold $t$, let $S=\{U_i>t\}$.
For each group represented in $S$ take its last active point $p$ in this order and
the prefix $I_p$ ending there. If $I_p\subseteq S$ it covers that active group at
zero cost. Otherwise, for every inactive $q\in I_p$, the inequalities
$U_i(p)>U_i(q)$ and $f(p)\le f(q)$ force a strict reversal in another selected
slot. Their anchors differ, since group order is fixed. Let $v=\pi p$ and let $w$
be the anchor of an inactive point minimizing $D=d(v,\pi q)>0$ over these
inactive points. For $V_v=f-a
d(\pi(\cdot),v)$,
\[
V_v(q)\le f(p)-(a-\eta)d(v,\pi q)\le f(p)-aD/2.
\]
For almost every $z\in[f(p)-aD/2,f(p)]$, the set $I_p\cap\{V_v>z\}$ lies in $S$
and covers all active points of this group. Its cost is at most $\phi_0(\{V_v>z\})$ by
submodularity, $\phi_0(I_p)=0$, and nonnegativity. The union of the chosen subsets over
groups recovers $S$ and costs at most the sum.

Average each test with a nonempty inactive prefix over this interval.
Break witness ties by a fixed order. For fixed $i,v,w$ let $E_{ivw}$
be the set of thresholds $t$ for which group $v$ uses a witness
anchored at $w$. Write $p(t)$ for the last active point of the group.
Interchanging the two integrals, the coefficient at $z$ of
$\phi_0(\{V_v>z\})$ from this triple is
\[
 \frac{2}{aD}\left|\left\{t\in E_{ivw}:
             z\le f(p(t))\le z+aD/2\right\}\right|,
       \qquad D=d(v,w).
\]
Here the bars denote Lebesgue measure. Each contributing $t$ is
within $\eta D$ of $U_i(p(t))$ by the minimizing inactive witness.
Scales below $\eta D$, including the true anchor, put all
such $t$ within $(3A+1)\eta D$ of $U_i(v)$. For all remaining
scales apply the count in \sect{sub:markers} to $f$, whose field
is an average of $L$-Lipschitz fields. With $\rho=\eta D$ and
$W=aD/2$ there are $O(1+\log(a/\eta))$ candidates for $p(t)$.
Each contributes at most $2\eta D$ in length. Thus the density
at $z$ after multiplying the total allowed
$t$-length by $2/(aD)$ is at most
\[
C'\frac{\eta}{a}\left(1+\log\!\frac a\eta\right).
\]
Sum over the $n=2k$ old \emph{selected} slots and boundedly many anchors. Since
$\eta/a=10/N$, take $N$ so large this is below one. Hence the negative new sweeps alone dominate
the old residual integral. All other residual costs are nonnegative.
Restoring the modular part gives the old selected station law dominated by the new
one for every submodular cost.
\end{proof}

\subsection{Resampling and gluing}\label{sub:resample}

In \sect{sub:refresh} incoming and outgoing traces agreed on the
updated slots. Here we have just the inequality of
Lemma~\ref{lem:station}. We must first build the descendant rows and
then lift a prescribed trace onto them. The two directions of the
construction are shown in Figure~\ref{fig:transition}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,align=center]
\node (old) at (0,1.6) {Incoming levels};
\node (new) at (0,0) {Outgoing levels};
\node (bot) at (8,0) {Descendant rows};
\node (top) at (8,1.6) {Rows with incoming trace};
\draw[->,thick] (old) -- node[left]{prepare} (new);
\draw[->] (new) -- node[below]{glue prepared children} (bot);
\draw[->,thick] (bot) -- node[left]{resample, then lift} (top);
\draw[->,dashed] (old) -- node[above]{prescribed station bits} (top);
\end{tikzpicture}
\caption{One transition. The list travels down the tree. An assignment
returns up the tree. Only the selected slots enter the lift.}
\label{fig:transition}
\end{figure}

\smallskip
\noindent\emph{The random object.}
First prepare all lists down the tree. Choose the slots of an update
before its fresh noise. Preparation includes all levels, choices of
indices, reservations and releases. Insert a copy of the enlarged intersection between a
parent and a child whenever we update there. The copy receives the
parent's list, uses the new list on its descendant side, and has the
same vertices on both sides. For consecutive updates use a chain of
such copies. Include the station itself in its subtree. A launch
selects free slots, then excludes its designated pair from all
subsequent selections through its last test, including transitions
at the release station. An empty root interface is allowed.

Conditional on the preparation, use row space
$\mathcal L=\{1,\ldots,N\}\times[-T,T]$ with measure
$N^{-1}\sum_i\delta_i\otimes dt$, denoted by $\lambda$.
On the subtree below a transition, let $B$ be the union of its
recording bags. An assignment is a step function
$X:\mathcal L\to\{0,1\}^B$. Its column at $v$ is $X_v$.
At the root we take the law
\[
        \mu(S)=\mathbb E\,\lambda\{(i,t):
                  \{v:X_v(i,t)=1\}=S\}.
\]
The expectation includes the preparation and the independent draws
described below. We eventually restrict to true vertices.

\smallskip
\noindent\emph{Upward recursion.}
Give each recording bag its local bits $\one_{\{U_i(v)>t\}}$.
Starting at the leaves, glue the assignments returned by all children
pointwise to these bits. By induction they agree on the enlarged
intersections. Running intersection makes this consistent on the
whole subtree. At an update the resulting assignment has the
\emph{outgoing} scalar bits on the station. Perform two operations.
\begin{enumerate}
\item In each slot designated for resampling, partition the interval
at the distinct station levels in that slot. On each open interval $I$
copy the entire descendant row at a fresh uniform $t_I\in I$ to
every $t\in I$. Use independent draws across intervals, slots and
transitions conditional on the preparation. Station bits are constant
on $I$. Conditional on the assignment about to be resampled, every
column integral is preserved in expectation.
\item On the selected slots only, let $\sigma$ be the resulting
descendant law and let $\mu_{\rm in}$ be the incoming scalar trace
on the same slots. By Lemma~\ref{lem:station},
$\mu_{\rm in}\preceq\sigma|_{P^+}$ at this station $P$.
Lemma~\ref{lem:lift} supplies an extension dominated by $\sigma$.
Realize it by splitting the intervals with each incoming pattern
in the proportions of the extension over that pattern. This makes
the station columns equal the incoming scalar bits pointwise, up to
null endpoints. It preserves every column integral summed over the
selected slots exactly. All other slots pass through this operation
unchanged.
\end{enumerate}
For an identity transition only the first operation is needed.
Choose the extension and interval splitting deterministically from
the selected descendant rows and the fixed preparation alone. In
particular no unselected slot is read in step~2. Resampling copies
whole rows and lifting preserves all implications on its input rows.
Thus every implication holding throughout a local bag survives these
operations, which is what \sect{sub:propagate} requires.

For a fixed preparation there are finitely many possible assignments
at each stage. Inductively each resampled interval chooses one of
finitely many rows and each replacement is deterministic. This also
justifies measurability. We use independent uniform draws before
identifying outcomes with the same assignment. Interval endpoints
may be discarded. At each local occurrence the field sum is zero.
Following a column up the tree, the operations above preserve its
integral exactly or in conditional expectation. The averaged
one-masses are therefore $T+h_{\rm ext}$ and \sect{sub:propagate} gives the
asserted order and ball variation.

\subsection{Two conditional lower bounds}\label{sub:conditional}

\begin{lemma}[One frozen slot]\label{lem:frozen}
Fix the preparation $\mathcal P$. Suppose a plus slot stays frozen from
station $P$ through station $Z$ below it, with levels $V$. Let $z\in Z$
be a true vertex and $y$ occur on the parent side of $P$. Resample
this slot at $P$ and at the subsequent stations through $Z$. Let
$\mathcal R$ denote just these draws. For the final random column
integrals $m(v)=\int X_v\,d\lambda$ there is a random
$W_z\in V(P^+)\cup\{-T,T\}$ satisfying
\begin{align*}
 \mathbb E[W_z\mid\mathcal P]&=V(z),\\
 \mathbb E[m(z)-m(y)\mid\mathcal P,\mathcal R]
      &=W_z/N+c(\mathcal P).
\end{align*}
Consequently for the disagreement averaged over resamplings,
\begin{equation}\label{eq:onefrozen}
 \mathbb E[D(y,z)\mid\mathcal P]\ge
 \frac{\dist(V(z),V(P^+)\cup\{-T,T\})}{2N}.
\end{equation}
Here $D$ is disagreement in one realized assignment.
\end{lemma}
\begin{proof}
At $Z$ use the occurrence just before release. Its column in this
slot is the threshold at $V(z)$, since children return the prescribed
interface bits. Each interval resampling pulls the column back by a
nondecreasing step map. It remains a threshold, and the final such
resampling at $P$ puts its endpoint $W_z$ among the indicated levels.
Successive preservation of integrals in expectation gives the first
identity.

Induct upwards from $Z$ to the resampling at $P$. At each stage,
all other slots on the segment depend only on draws outside
$\mathcal R$ and on $\mathcal P$. This holds at the initial occurrence.
A resampling in another slot uses independent draws. A replacement
strictly inside the segment cannot select the frozen slot and its rule
reads only the selected slots. Gluing a sibling uses its own draws and
the common row parameter. These operations preserve the assertion.

Stop immediately after resampling at $P$, before any replacement at
launch. The frozen slot contributes $(T+W_z)/N$ to the integral at
$z$, and all other contributions have constant conditional expectation
given $\mathcal P,\mathcal R$ with $\mathcal P$ fixed. A launch
replacement may now involve this slot, but preserves the sum exactly.
At each earlier transition condition first on the entire assignment
about to be resampled. Its fresh draws remain independent of
$\mathcal R$, so the sum is preserved in conditional expectation.
The occurrence of $y$ comes from the parent side or has prescribed
interface bits at $P$. Its integral before earlier operations is
independent of $\mathcal R$ given $\mathcal P$, and the same argument
applies thereafter. This proves the second identity.

Now use $D(y,z)\ge|m(z)-m(y)|$, conditional Jensen and
$2\mathbb E|W-c|\ge\mathbb E|W-\mathbb EW|$ with the preparation fixed.
Every value of $W_z$ lies at least the indicated distance from its
mean, proving \eqref{eq:onefrozen}.
\end{proof}

\begin{lemma}[Two vertices below a launch]\label{lem:twofrozen}
Fix the preparation $\mathcal P$. Resample a designated slot at
its launch $S$ only, and keep it frozen through a recording bag
containing $x,y$. Write $V$ for its level function. If
\[
 \dist\big(V(x),V(S^+)\cup\{-T,T,V(y)\}\big)\ge u>0,
\]
then the final disagreement satisfies
\begin{equation}\label{eq:twofrozen}
  \mathbb E[D(x,y)\mid\mathcal P]\ge u/(2N).
\end{equation}
\end{lemma}
\begin{proof}
All expectations below condition on $\mathcal P$. At the launch,
resampling rounds each level $v$ inside an interval $(a,b)$ to $b$
if the uniform draw there is below $v$, and to $a$ otherwise.
Endpoints are fixed. Denote the rounded levels by $W_x,W_y$.
Each has mean its original level. Put $Y=W_x-W_y$.

The induction in Lemma~\ref{lem:frozen} applies to both columns.
Immediately before the launch replacement their integral difference
in this slot is $Y/N$. The other slots are independent of the launch
draws and the remaining operations preserve total integrals in
conditional expectation. Thus, given those draws, the expected
difference of the final one-masses is $Y/N$ plus a fixed constant.
By conditional Jensen and the triangle inequality,
\[
  2N\,\mathbb E D(x,y)\ge\mathbb E|Y-\mathbb E Y|.
\]

If the levels lie in different intervals, or $V(y)$ is an endpoint,
the two roundings are independent. Average first over $W_y$ at fixed
$W_x$. Jensen gives a lower bound of $\mathbb E|W_x-V(x)|\ge u$
on the right. If both levels lie in one interval of length $l$ they
use the \emph{same} draw. Put $q=|V(x)-V(y)|$. The variable $Y$
is zero except with probability $q/l$, when it equals $l$ times
the sign of $V(x)-V(y)$. Its mean absolute deviation is
$2q(l-q)/l$. Both $q$ and $l-q$ are at least $u$, so this is at
least $u$ as well.
\end{proof}

\subsection{Avoiding the levels at a station}\label{sub:avoid}

A station may display arbitrarily many markers. The count in
\sect{sub:markers} lets us choose a single grid size for all
stations, independently of their number of scales.

\begin{lemma}[Avoiding station levels]\label{lem:avoid}
Let $l>0$ and $0<c\le Q$. Let $v(\xi)$ be affine on a unit interval,
with absolute slope in $[cl,Ql]$. Fix at most $k$ anchor levels,
their marker levels as in \sect{sub:markers} and one optional extra
level, all independent of $\xi$. Write $F$ for this set of levels.
For every $\varepsilon>0$ there are
$\delta>0$ and $n_0$ such that a uniform choice from $n\ge n_0$
equally spaced points including the endpoints satisfies
\[
 \Pr\big[\dist(v(\xi),F)<\delta l\big]
 \le\varepsilon .
\]
The choices depend only on $c,Q,k,A,m_*,\varepsilon$.
\end{lemma}

\begin{proof}
Fix $0<\delta<1$ and put $\rho=\delta l/(3A)$. At each anchor,
markers of scale $R<\rho$ have offset at most $3AR<\delta l$.
Cover their forbidden intervals and the anchor's by the interval
of radius $2\delta l$ about the anchor. For $R\ge\rho$ keep only
markers within $\delta l$ of the range of $v$. Their levels lie
in an interval of length at most $(Q+2)l$. Give each a separate
interval of radius $\delta l$. By \sect{sub:markers}, including
the optional extra level we have at most
\[
 J_\delta=1+k\left[1+m_*\big(1+\log_2(6+6(Q+2)/\delta)\big)\right]
\]
intervals. Each inverse image has length at most $4\delta/c$.
An interval of length $s$ contains at most $1+(n-1)s$ grid points.
The union bound therefore gives
\begin{equation}\label{eq:gridavoid}
 \Pr\big[\dist(v(\xi),F)<\delta l\big]\le J_\delta(4\delta/c+1/n).
\end{equation}
Since $\delta J_\delta\to0$, first choose $\delta$ so that
$4\delta J_\delta/c\le\varepsilon/2$, then take
$n_0\ge\max(2,2J_\delta/\varepsilon)$.
\end{proof}

The same grid count applies to $J$ moving targets if the difference
between the test and each target is affine with absolute slope at
least $cl$. With tolerance $2\delta l$ the failure probability is
at most $J(4\delta/c+1/n)$. We use this for the near vertices below.
Throughout the rest of this section the random coefficient grids
are equally spaced and contain both endpoints.

\subsection{The separator law}\label{sub:widthsep}

Prune any empty branches of the decomposition of a nonempty connected
graph. A nonempty vertex set on each side of an empty intersection is impossible
by edge coverage and connectedness. Subdivide edges by the ordinary intersection
stations, add an occurrence leaf $\{x\}$ for each incidence of a true vertex with
a bag, and add a singleton root at a true vertex of the old root bag. Use the same
marker rule for all of these stations. Make one permanent launch with the new
singleton root as nonempty station. At every subsequent station propose a
reservation. Keep both indices of its designated pair frozen through retirement
and resample its plus slot at every station, including launch and retirement. One
may put a duplicate identity transition at the station for the old reservations so
every resampling is on frozen levels before release. The new proposal uses slots
that are currently free.

At launch $B$ put $r=d(\cdot,B^+)$ on the full extended metric, and $g=\xi r+v$
with $\xi$ uniform on a fine grid in $[1,2]$ and $v$ an independent nonnegative
$1$-Lipschitz function vanishing on $B^+$. At any true $z$ with $D=d(z,B)>0$, the
plus level has slope $aD$ and the station levels are fixed. The avoidance estimate
and \eqref{eq:onefrozen} imply
\[
E(y,z)\ge b_0d(z,B)
\]
when the reservation lasts through the occurrence at $z$ and $y$ is on the parent
side of the launch. Here $E$ is the averaged separator law's distance and one may
take $b_0=\delta/(4N)$ for an avoidance probability at least $1/2$. The estimate
is uniform in $v$. The geometric choices of the stations used later are
independent of all noise. Thus analyzing this particular reservation does not
condition on the success of a perturbation.

Use the schedule of \sect{sub:schedule} with $K_0=1+(1+U)/b_0$ and
$H_0=200K_0$. Take $\tau=1/(10H_0)$. This fixes the choices of
reservations from the geometry before drawing the coefficients below.

\emph{Bumps and gap tests.} For each relevant dyadic $R$ use a padded partition of
the extended graph of diameter $\tau R$. In part $Q$ set the bump to
\[
\min\{d(z,V_{\rm ext}\setminus Q),\,\tau R,\,(r(z)-R/2)_+,\, (4R-r(z))_+\}.
\]
Use $+\infty$ for an empty complement. Multiply by independent uniform grid
coefficients in $[0,1]$, sum all scales and divide by six to get $v$. Each scale
before division is $1$-Lipschitz because within one part this is clear and across
parts the nonnegative values are each at most the distance between the points. At
most three dyadic scales are positive at a given point, so the union of relevant
scales for a pair has size at most six. This gives the required bound for $v$. For
true $x$ at $D=d(x,B)>0$, at the scale $R\le D<2R$, padding with common constant
$p$ gives probability at least $p$ of a coefficient of amplitude at least $p\tau
D/12$ supported within $\tau D$ of $x$.

For both tests, $P$ is on the downward path from launch at $B$ to the
chosen occurrence leaf $\{x\}$, and the reservation is still present
at $P$, possibly retiring there. Every path in the graph from $x$ to $B$
therefore meets the true vertices of $P$.

The first test has $0<s=d(x,P)\le D\le H_0s$. On padding,
that coefficient misses every point of $P^+$ since $\tau D\le s/10$. It has slope
at least $ap\tau s/12$ in the plus level of $x$, with range at most $H_0s$. Hence
one obtains a gap $c_1s$ from all station levels with probability at least $p/2$.

In the second test put $t=d(x,P)>0$, $t\le D$. Let $u$ be nearest to $x$ in $P$
and suppose every true point there is within $t/4$ of $u$ or farther than $10D$. A
shortest path from $x$ to a nearest vertex of $B$ meets $P$ at some
$z_0$ within $D+t$ of $u$,
hence in the near group. For any near $z$, $r(x)-r(z)\ge d(x,z_0)-d(z_0,z)\ge
t/2$. Its markers at scales $R>10t/A$ cannot approach within $t$ of the tested
plus level. Their level differs from $z$ by more than $5t$, while $d(z,x)\le5t/4$
and true levels are at most $2$-Lipschitz. For the remaining near markers $m$,
$|r(m)-r(z)|\le2MR\le t/5$. The difference from the tested level has slope at
least $3at/10$ in $\xi$. Condition on the bump coefficients.
For each near anchor compare its level to the tested level with
tolerance $2\delta t$. This covers every assigned marker at scale
$R\le\delta t/(3A)$. For the others there are at most
$1+\log_2(30/\delta)$ remaining dyadic scales, with at most $m_*$
comparisons per scale. Use the moving-target estimate following
\eqref{eq:gridavoid} with $c=3a/10$, $l=t$ and
$J=k[1+m_*(1+\log_2(30/\delta))]$. For sufficiently small $\delta$
and a sufficiently fine grid the probability of any near failure
is at most $1/4$.

Every far vertex is at distance $>9D$ from $x$, and its assigned
markers are at least as far by the singleton metric identity.
On padding, condition on $\xi$, the partitions and all coefficients
except that of the distinguished bump. This coefficient misses all
far points and has slope at least $ap\tau D/12$ in the tested level,
with range at most $D$. Apply Lemma~\ref{lem:avoid} at $l=D$ with
$\varepsilon=1/4$. Since $D\ge t$, this suffices for the gap at
scale $t$. The two failure probabilities remain at most $1/4$
after averaging conditional on padding, which depends only on the
partitions. A union bound gives a simultaneous gap $c_1t$ with
probability at least $p/2$, after decreasing $c_1$ if necessary.

Let $z$ be a true vertex nearest to $x$ at the retirement station, or $x$ itself
for a reservation surviving to its singleton leaf. Put $r_*=d(x,z)$, $e=E(x,y)$.
For $l=s$ or $t$ in the tests the frozen plus levels at $z,x$ differ by at most
$2r_*$. Test the reservation at $P$ by \eqref{eq:onefrozen} with $y$ on the parent side. The
threshold interval ends have ample margin. Averaging and then using the triangle
inequality gives
\[
\frac{p c_1 l}{4N}-\frac{r_*}{N}\le E(y,z)\le e+U r_*.
\]
In particular $l\le G\max(e,r_*)$ with $G=\max(1,4N(U+2)/(pc_1))$. This accounts
for the proxy at retirement even if the reservation ends well before the
occurrence of $x$.

These are precisely the cases of \eqref{eq:gaptest}. Lemma~\ref{lem:retire}
now gives $d(x,S)\le CE(x,y)$ with $C=(K_0G)^{m_0}$ whenever $S$
separates the chosen occurrences.

\subsection{The law for pairs in a common bag}\label{sub:widthbag}

Use a second law with distance $D_{\rm run}$ and the same order and variation bounds. In
this schedule resample a plus slot only at the launch of its reservation.
Use the active scales and runs of \sect{sub:frozen}. At most
$4\binom{k}{2}$ scales are active at an input. Retain one pair for
each run, releasing inactive reservations before new launches.
Each bag gets one additional temporary pair after the scale updates, released
before descending. The root has empty input. The common $N$ can be chosen in
advance for both schedules, since only a bounded number of pairs are
simultaneously held. A new launch can be implemented on an extra copy of the same
enlarged interface.

At a bag with incoming $B$ choose a uniform true vertex $w$ in the bag and use
$g(z)=\xi\min(d(z,w),d(z,B^+))$ for its temporary pair, with a fresh grid
coefficient in $[0,1]$. The second distance is infinite at the root. If $x,y$ in
the bag have distance $l>0$ and $d(x,B)\ge l/16$, choose $w=y$ with probability at
least $1/k$. The slope at $x$ lies between $al/16$ and $al$, and both the station
and the level at $y$ are fixed. The avoidance estimate including that extra level,
followed by \eqref{eq:twofrozen}, gives $D_{\rm run}(x,y)\ge\gamma l$ for fixed $\gamma>0$. One may
interchange endpoints.

Choose $0<\epsilon_1\le\min(1/8,\gamma/(8U))$. For a run at $s$ starting at $S$,
take a padded partition at $r=\epsilon_1s$ on the extended metric graph. In each
part $Q$ set $g(z)=\xi_Q\min\{d(z,S^+),d(z,V_{\rm ext}\setminus Q),r\}$ with
independent fresh grid coefficients in $[0,1]$. This is a contraction as above and
vanishes on the launch station. If a later bag in the run contains $x,y$ with
$s\le l=d(x,y)<2s$ and $d(x,S)\ge r$, the points are in distinct parts. On padding
the slope at $x$ is at least $ap\epsilon_1s$ with $y$ and the station fixed. Again
avoidance and \eqref{eq:twofrozen} give a uniform lower factor.

Apply Lemma~\ref{lem:common} with $D_0=D_1=D_{\rm run}$,
$\epsilon=\epsilon_1$ and the two lower bounds just obtained.
This gives $D_{\rm run}\ge c_2d$ in every common bag for some fixed $c_2>0$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:width}]
Finally let $B$ be the least common ancestor bag of occurrences of any true pair.
The child intersections toward the endpoints are subsets of $B$. The separator
estimate yields $d(x,B),d(y,B)\le C E(x,y)$, using zero when an endpoint belongs
to $B$. Moving both to nearest representatives and applying the two triangle
inequalities gives
\[
c_2d(x,y)\le D_{\rm run}(x,y)+2(c_2+U)CE(x,y).
\]
Averaging the two laws gives the claimed positive lower factor, for instance
$c_2/(2\max(1,2(c_2+U)C))$. They both have prescribed one-mass differences, the
ball bound, and the same strict order. A single bag uses just the temporary
estimate. A singleton graph uses the empty law.

For reference, the order of choices is given below. The launch test
is uniform over the bump functions, so $b_0$ can be fixed before the
width of the bumps. No lower factor depends on the number of scales
or the number of bags.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lp{0.60\linewidth}@{}}
\hline
Parameters & What determines them \\ \hline
$M,A,m_{\rm grid},b,\epsilon,U$ & Bag size $k$ and order threshold $\alpha_{\rm ord}$
determine the cover, marker grid and variation bound.\\
$N$ and $L,a,\eta$ & Take enough slots for both schedules, the
record count, Lipschitz bounds and the density estimate.\\
$b_0$, then $K_0,H_0,\tau$ & The first avoidance estimate fixes
the retirement rule, then the bump width and the second test.\\
$\gamma$, then $\epsilon_1$ & The temporary pair fixes the scale
used in the common-bag law.\\
Random grids and $T$ & Meet all required mesh bounds, then enclose
the finitely many possible levels.\\ \hline
\end{tabular}
\end{center}

\section{Extension and localization}\label{sec:extension}

\subsection{Extension from a set of terminals}\label{sub:extend}

\begin{lemma}[Directed extension]\label{lem:extend}
Let $(X,d)$ be a finite metric space, $Z\subseteq X$ nonempty, and $h$ a real
contraction. Suppose $Z$ is realized among the vertices of a weighted
connected graph $G_Z$ of treewidth at most $k$ with $d\le d_{G_Z}\le \Lambda d$ on $Z$ and $\Lambda \ge1$.
There is a law on $X$ of height $h$ with $D\le d$ everywhere and
$D\ge c'd$ on $Z$, for some $c'>0$ depending only on $k,\Lambda$.
\end{lemma}

\begin{proof}
Extend $h|_Z$
to $G_Z$ by the scalar minimum formula if necessary. By Theorem~\ref{thm:width} with slope $1/(4\Lambda)$,
restriction gives a law $\mu$ of height $h|_Z$ with $D_\mu\ge c d$, variation on
every $Z$-ball of radius $r$ at most $U\Lambda r$, and
\[
i\in S,\ j\notin S\quad\Longrightarrow\quad h(j)-h(i)<d(i,j)/4
\]
for every positive nonconstant row $S$. The variation follows by including that
ball in a $d_{G_Z}$-ball of radius $\Lambda r$. There is no need to assume $D_\mu\le d$ on
$Z$.

Discard constant rows. For each remaining
row $S$, for $x\in X$ set
\[
a(x)=\min_{i\in S}\{h(i)-h(x)+d(i,x)\},\quad
b(x)=\min_{j\in Z\setminus S}\{h(x)-h(j)+d(j,x)\},\quad L=a+b .
\]
These are nonnegative by Lipschitzness. At any $x$, for minimizers $i,j$ the row
inequality gives $L(x)\ge3(d(i,x)+d(j,x))/4>0$. Define $g_S$ by clipping
$2b/L-1/2$ to $[0,1]$. At terminal points $g_S$ is the old bit. Put
$s=d(x,y)+h(x)-h(y)$. The one-sided differences $a(y)-a(x)$ and $b(x)-b(y)$ are
each at most $s$. Expand $b(x)a(y)-b(y)a(x)$ in the two possible ways to bound it
by both $sL(x)$ and $sL(y)$. Therefore
\[
(g_S(x)-g_S(y))_+\le\min\{1,2s/\max(L(x),L(y))\}.
\]
For distinct $x,y$ put $R=\max\{d(x,y),d(x,Z),d(y,Z)\}$ and pick nearest
$z_x,z_y\in Z$. Only rows varying within $16R$ of $z_x$ on $Z$ can give different
values at $x,y$. If the ball is all ones then both nearest points are active. For
$v=x,y$ we have $a(v)\le2R$. The inequality $g_S(v)<1$ would force $b(v)<3a(v)$,
hence $L(v)<8R$ and a minimizing zero at distance below $32R/3$ from $v$. This
contradicts the all-one ball since $d(v,z_x)\le2R$. For all zeros interchange the
roles.

If $\max(L(x),L(y))\ge R/8$ the directed loss is at most $16s/R$. Otherwise both
points are within $R/6$ of $Z$, so $R=d(x,y)$. Let $i$ minimize $a(x)$ and $j$
minimize $b(y)$. These \emph{row-specific} witnesses have distance to their respective
points at most $R/6$. Consequently $h(y)-h(x)\le R/3+d(i,j)/4\le2R/3$, and $s\ge
R/3$ gives the same loss bound. Multiplying by the relevant row mass at most
$16U\Lambda R$ gives directed loss at most $256U\Lambda s$.

Apply \eqref{eq:fractional} to the $g_S$ with their original
weights and $c_{\rm drop}=256U\Lambda$. Their values on $Z$ are the original
bits, so the lower bound on $Z$ is $c d/(512U\Lambda)$.
For a singleton terminal set use $[h]$.
\end{proof}

\subsection{Localization away from terminals}\label{sub:localize}

The proof adapts the localization argument of~\cite{SC}.

\begin{lemma}[Localization]\label{lem:loc}
Let $G$ be a connected weighted graph whose metric $d$ has padding
parameters $\alpha,\pi$. Fix a contraction $h$ and a nonempty set $Z$.
Suppose each component of $G-Z$ has a law of height $h$ satisfying
\eqref{eq:height} with factor $\beta$ in its intrinsic metric. Suppose
also that a law of height $h$ on $G$ is nonexpanding and has lower factor
$0<\gamma\le1$ on $Z$. Then a law of height $h$ satisfies
\eqref{eq:height} on $G$ with a positive factor depending only on
$\alpha,\pi,\beta,\gamma$.
\end{lemma}

\begin{proof}
We construct two laws to supplement the given ambient law.

Put $r(x)=d(x,Z)$ and use Lemma~\ref{lem:cells} on the whole graph
with $\rho=r$ and $\lambda_0=1$. Within every cell the intrinsic
component metric equals the
original one, since a shortest path between any two cell points has length at most
$R$ and the first point is more than $16R$ from $Z$.

Apply Lemma~\ref{lem:hit} in each cell to the component law. Denote the
bits by $Y_x$ and their means conditional on the cells by $p_x$. For
$l=d(x,y)$ within a cell we have
\[
e^{-4}\beta l/(2R)\le\Pr(Y_x\ne Y_y)\le2l/R,\qquad |p_x-p_y|\le2l/R .
\]
By \eqref{eq:directed} and \eqref{eq:hitdrop}, if $\Delta=h(y)-h(x)\ge0$
then $\Pr(Y_x>Y_y)\le(l-\Delta)/(2R)$.

Take $\widetilde h=h+\theta X$ with $\theta=1/256$ and $X$ from
Lemma~\ref{lem:center}. Within one cell $\widetilde h(x)-\widetilde h(y)$ equals
$-\Delta+\theta w_x(Y_x-Y_y)$ up to $3\theta l$.
For $\Delta\ge3\theta l$ the positive part has expectation at most
$\theta(l-\Delta)/2$, hence the expected absolute difference is at most
$\Delta+\theta(l-\Delta)\le l$. For smaller $\Delta$ it is at most $8\theta l$.
Across cells or with an omitted point each active weight is at most $l$. The error
has mean zero and magnitude at most $2\theta l$, so convexity bounds the expected
absolute difference by the average at the two extremes, $\max(|\Delta|,2\theta
l)\le l$. Thus the expected sweep is nonexpanding with the prescribed one-mass
differences.

If $l\le\tau r(x)$ with $\tau=\alpha/576$, the good event gives $l\le\alpha R/12$,
hence both points are in the cell. For $|\Delta|\ge\theta\alpha R/4$ the mean
alone gives at least $3\theta l$. Otherwise a bit difference gives a gap at least
$\theta\alpha R/2$, using the error bound above. Thus
$e^{-4}\pi\beta\theta\alpha/8$ is one lower factor in this range.

For $\eta l\le r(x)<l/\tau$ with $\eta=\gamma/8$ use the contraction
$f$ of Lemma~\ref{lem:cells} with fresh partitions and $\lambda_0=\tau$.
On its good event $\tau\eta l/48\le R<l$. By \eqref{eq:paired} the
paired sweeps of $h\pm f$ therefore have lower factor at least
$\pi\alpha\tau\eta/384$ after averaging.

If neither endpoint fits the previous ranges, both distances to $Z$ are less than
$\eta l$. The ambient law gives at least $\gamma(l-2\eta l)-2\eta l\ge\gamma
l/2$ after moving to nearest terminals. Average the three laws. If $Z=V$ use the
third law alone.
\end{proof}

\subsection{Unions of shortest paths}\label{sub:paths}

When $Z$ is a union of $s\ge1$ ambient geodesic vertex sets, the ambient law
required by Lemma~\ref{lem:loc} has a direct construction. Choose uniformly among
distance to each path
and distance to its initial vertex, and use the paired sweeps of $h\pm f$. For
$x$ on one path $P$ and $l=d(x,y)>0$, if $d(y,P)\ge l/4$ the first distance
suffices. Otherwise project $y$
to $z\in P$ and the absolute difference of distances from the initial vertex is at
least $d(x,z)-d(y,z)\ge l-2d(y,z)>l/2$. One can take $\gamma=1/(8s)$, including
singleton paths.

\section{Surfaces, vortices and the excluded minor}\label{sec:surface}

Throughout this section we assume the planar hypothesis of
Theorem~\ref{thm:reduction}. All lower factors may depend on
$c_{\rm pl}$. We use no details of its construction.

\subsection{The surface convention}\label{sub:convention}

A vortex consists of a graph and a cyclic order of designated vertices
called its perimeter. It has one bag for each perimeter vertex, containing
that vertex. Bags cover all vertices and edges and the indices of the bags
containing each vertex are cyclically consecutive. Width is maximum bag
size minus one. A path of bags in the given order also qualifies.
The base is drawn on a closed connected surface. The vortices are
pairwise vertex-disjoint. Each meets the base exactly in its perimeter,
lying in the indicated order on the boundary of a closed disc otherwise
disjoint from the base. The discs are pairwise disjoint.

Call the union of this base and its vortices a core. We allow empty
vortices. For fixed bounds on the Euler genus $g$, the number $p$ of
vortices and their width $w$, these graphs exclude a fixed complete minor
by Joret and Wood~\cite[Corollary 3.2]{JW}. In particular, at every
application of Lemma~\ref{lem:loc} we have uniform padding by
\eqref{eq:padding}. The same reasoning applies after bounded increases
in the parameters.

\subsection{One vortex on the sphere}\label{sub:vortex}

\begin{lemma}[One vortex]\label{lem:sphere}
A connected core on the sphere with at most one vortex of width at most
$w$ has $\HC(b_w)$ for some $b_w>0$ depending only on $w$.
\end{lemma}

\begin{proof}
Let $Z$ consist of the entire vortex, including its perimeter. If it
is empty, apply the planar hypothesis. Otherwise every component of
the embedded base has a terminal by connectedness. In each component
use the Steiner point removal theorem of Chang et
al.~\cite[Theorem~1.4 and \S2.1]{CCLMST} with excluded minor $K_5$
and the perimeter vertices as terminals. The planar version
appears in~\cite[Theorem~1.2 and \S2.1]{CCLMSTplanar}.
We use the contraction in their proof. Its connected
fibers contain one terminal each, and an edge of the quotient has
length equal to the distance between its terminals \emph{in that
base component}. By the triangle inequality and their stretch bound,
terminal distances do not decrease and grow by at most an absolute
factor $\Lambda$. For a single terminal just contract the component to it.

To preserve the cyclic order, before any contraction draw one auxiliary
cycle of new vertices inside the clean disc, with disjoint spokes to
the terminals in order. The cycle and spokes survive all contractions
since distinct terminals remain distinct. Delete the cycle and extend
its inside disc along the spokes by disjoint narrow strips up to the
terminals, then erase the spokes. This gives the required clean disc.
With fewer than three terminals the order presents no restriction.

Reinstall the original vortex vertices and edges to obtain $G_Z$. On $Z$, $d\le
d_{G_Z}\le \Lambda d$ by splitting a route into base stretches between terminals and vortex
stretches. In either direction replace the base stretches by routes in the other
graph using the two bounds of the terminal minor. This also proves connectedness.
The terminal minor with its perimeter cycle added is outerplanar in the specified
order. The noninterleaving diagonals among the boundary vertices can be completed
to a polygon triangulation. The dual tree of triangles gives bags of size three,
with one bag for fewer than three terminals. Replace each bag terminal by the full
vortex bag at its index. This covers both the minor edges and all vortex edges,
and each vortex vertex occurs on a connected subtree. In fact it occurs on the
union of triangle subtrees of its cyclic interval of indices, and consecutive
indices belong to a common triangle. The bag-size bound is $3(w+1)$. The added
cycle is used for the decomposition alone and carries no metric shortcuts.

Lemma~\ref{lem:extend} gives the required nonexpanding law with a positive
lower factor on $Z$. The components off $Z$ are planar, so apply
the planar hypothesis in their intrinsic metrics. Lemma~\ref{lem:loc}
now gives the result.
\end{proof}

\subsection{Cutting the surface along ambient shortest paths}\label{sub:cut}

\begin{proposition}[Surface reduction]\label{prop:surface}
For fixed $g,p,w$ there is a constant $b>0$ such that every core with
these bounds has $\HC(b)$, component by component.
\end{proposition}

We first treat a connected core. We will delete a union $Z$ of boundedly
many ambient shortest paths. After the deletion the remaining graph
is a subgraph of a core on the sphere with one vortex. We describe
how to repair its bags and then justify passage to subgraphs.

Take a connected apex-free piece with Euler genus at most $g$, at most $p$
vortices and width at most $w$. Ignore vortices with empty perimeter, as the
indexed bags could then cover no vertex. In their absence designate a single
vertex of the base with a trivial one-point vortex and tiny incident clean disc.
Let $q\le\max(1,p)$ be the resulting positive count.

Inside each disc add a pole with disjoint spokes to all its perimeter vertices.
The base plus spokes is connected even when the base is disconnected, because a
passage through a vortex between two terminals may be replaced by two spokes. For
this auxiliary drawing take a closed regular neighborhood of the connected graph
and cap each boundary circle by a disc. A complementary compact component with
$b'\ge1$ boundary circles has Euler characteristic at most $b'$, and circles have
Euler characteristic zero. Thus the new surface has Euler genus $g'\le g$. Local
rotations and the pole orders survive, and the embedding is cellular.

Let $\mathcal T$ be the union of the perimeters. Before first reaching $\mathcal T$, no route from
an ordinary base vertex can use the interior of a vortex. Hence base and full
distance to $\mathcal T$ agree. Every base component meets $\mathcal T$, by connectedness. Orient
one predecessor edge at every base vertex outside $\mathcal T$ on a shortest path toward
$\mathcal T$. Positive lengths give a strictly decreasing forest with one root at each
perimeter vertex. Every ordinary subpath of a root path is an ambient geodesic
since its length is exactly the change of the contraction $d(\cdot,\mathcal T)$. Adding all
spokes now gives $q$ trees rooted at the poles. Add $q-1$ ordinary edges joining
these trees to obtain a spanning tree $T$.

\subsubsection*{A disc complement}

The complementary dual edges have a spanning tree. Indeed the complement of an
embedded tree is connected, seen from its disc neighborhood, and a curve between
two face interiors avoiding the tree and transverse to all other edges gives a
dual walk. Euler's formula leaves precisely $g'$ edges $J$ in neither chosen tree,
counting dual-tree edges by their primal representatives. The complement of $T\cup
J$ is an open disc. One way to see this is to use the cut-open polygons of the
cellular faces and join them successively across the dual tree, each step
adjoining a fresh disc along an interval. This reasoning works on a nonorientable
surface too.

Within each of the original $q$ rooted trees retain paths from its pole to every
endpoint of one of the $q-1$ connecting edges or of $J$. Keep all poles,
connecting edges and $J$. The resulting $\Gamma$ is connected and retains the disc
complement. Pruning a pendant branch deletes a disc-shaped protrusion of a regular
neighborhood attached along one arc, preserving the complementary disc. The
degenerate case of one retained pole alone is a sphere punctured at that point.
Let $Z$ be all true vertices of $\Gamma$. They are covered by at most $2(q-1+g')$
ordinary geodesics, the retained root paths after their initial spokes. A path may
be one point. Each uses exactly one perimeter vertex. Those are exactly the
terminals whose spokes were retained.

\subsubsection*{Reordering the perimeter}

Use the closed complementary disc of a sufficiently small regular neighborhood of
$\Gamma$. Surviving base edges and vertices lie inside it. Every unused spoke yields a
disjoint arc to its terminal from the boundary of this disc, with interior missing
the surviving graph. Regard the disc as a disc in the sphere and enlarge its
exterior disc along thin strips following the arcs, tapering at their terminals.
This constructs a single clean disc and works also with one pole. Around each
pole, the unused spokes in one sector between consecutive retained spokes occur
consecutively on the regular-neighborhood boundary. Their order in a sector
follows the old order or its reverse. Let $m$ be the number of
retained spokes, so $m\le 2(q-1+g')$. At a pole with $j$ retained
spokes we have $\max(1,j)$ sectors. Thus at most $q+m$ intervals
of unused spokes occur on the new boundary.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\coordinate (P) at (0,0);
\coordinate (Q) at (4,0);
\draw[dashed,rounded corners=10pt] (-.6,-.65) rectangle (4.6,.65);
\foreach \a/\x/\y/\side in {A/-.7/1.2/above,B/-1.6/0/left,C/-.7/-1.2/below,
 D/4.7/-1.2/below,E/5.6/0/right,F/4.7/1.2/above}{
 \ifdim \x pt<2pt \draw (P) -- (\x,\y); \else \draw (Q) -- (\x,\y); \fi
 \fill (\x,\y) circle (1.6pt) node[\side] {$\a$};}
\draw[very thick] (P) -- (Q);
\foreach \x/\a/\side in {0/P/above right,1.3/p/above,2.7/q/above,4/Q/above left}{
 \fill (\x,0) circle (2pt) node[\side] {$\a$};}
\node[align=left] at (9,0) {One possible new order\\[4pt]
 $[A\,B\,C]\,[p^*]\,[D\,E\,F]\,[q^*]$};
\end{tikzpicture}
\caption{Two poles on the sphere. The thick path is $\Gamma$. Its dashed
neighborhood boundary meets the unused spokes in two sectors. The
removed terminals $p,q$ contribute one dummy position each.}
\label{fig:sectors}
\end{figure}

\smallskip
\noindent\emph{Repairing the bags.}
Delete the true vertices in $Z$ from every old bag. For each retained
spoke keep its missing index as a singleton interval. Place a new
isolated base vertex there between sectors of the new boundary, and
include it in that old bag. This costs no increase in size since the
old indexed vertex was removed. Open any unbroken circular list at an
arbitrary position. We now have at most
\[
           q+2m\le I:=q+4(q-1+g')
\]
intervals of old indices, possibly reversed and permuted, on one circle.

Cutting the old circles into these intervals breaks at most $I$
old adjacencies, counting the wrap at a chosen opening. For each
such adjacency put all surviving vertices common to its two bags
into \emph{every} new bag. Any vertex left unchanged had a connected
set of occurrences on its old circle and no cut between two of them.
Its occurrences therefore still form an interval, even after reversal.
All surviving edges retain their covering bags, and every position
has its indexed vertex. The new bag size is at most $(I+1)(w+1)$.

\subsection{Components and missing indices}\label{sub:components}

Two elementary observations let us work with connected cores even
when a component contains no perimeter vertex of a vortex it meets.

\smallskip
\noindent\emph{Heredity.}
If a graph has $\HC(b)$ component by component for all positive
lengths, so does each subgraph. Fix one component of the subgraph
and its lengths. Give every other edge of the larger graph a length
greater than that component's diameter. Its distances are unchanged.
Extend the prescribed contraction to the containing component by
the scalar minimum formula and restrict the resulting law.

\smallskip
\noindent\emph{Making the vortices connected.}
Complete each nonempty vortex by joining its indexed vertex in each
bag to every other member of that bag. Open the cyclic list at any
position and join consecutive indexed vertices along the resulting
path. These are vortex edges, so the base drawing is unchanged.
Add the preceding indexed vertex to each bag except the first.
Its occurrences extend by at most one adjacent position. This costs
at most one unit of width and connects the whole vortex. Every
component of the completed graph now contains each vortex it meets
in full, so it is itself a core on the same surface with the
corresponding subset of discs.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:surface}]
Fix a connected core with positive lengths and any given parameter
bounds. In the one-vortex core obtained after cutting, make
the vortex connected as above. Lemma~\ref{lem:sphere} applies to each
component for every weighting. By heredity the same uniform lower
factor works on the components off $Z$, including after the isolated
dummies are discarded. If $Z$ is empty we are done. Otherwise
\sect{sub:paths} supplies a nonexpanding law with a uniform lower
estimate on $Z$ in the original metric. Apply Lemma~\ref{lem:loc}.

For a disconnected core first make all its vortices connected. Apply
the connected result with width bound $w+1$ to each component and
use heredity once more.
\end{proof}

\subsection{Application of the graph minor structure theorem}\label{sub:gmst}

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
We may take $H$ nonempty and work in one connected component $G$ of the
host. The torso form of the Robertson--Seymour graph minor structure
theorem~\cite{RS}, as stated in \cite[Theorem 16]{Distel}, gives a tree
decomposition with adhesion size at most $k$. From each torso we can
delete at most $a$ vertices to leave an embedded base with at most $p$
vortices of width at most $w$ on a surface of Euler genus at most $g$.
All five parameters depend only on $H$. The path order of vortex bags in
that statement satisfies the circular convention above.

An edge with empty adhesion has an empty side by connectedness and edge
coverage. Prune these sides. In each bag take the torso, filling its adjacent intersections into
cliques. Give \emph{every} torso edge $uv$ the original distance $d_G(u,v)>0$. These
weights agree wherever shared. Every path in the resulting completion has length
at least its endpoints' original distance, by the triangle inequality. The
original paths remain available with edge lengths no greater than before, so the
whole metric is unchanged. Each torso sees precisely its restricted distance too,
since an excursion from the bag returns through the same neighboring intersection
and can be shortcut by its clique edge. See also \cite[p.~12]{Distel}.

By Proposition~\ref{prop:surface}, the components after the designated
deletions in every torso have $\HC(\beta)$ for one $\beta>0$ depending
only on $H$ and $c_{\rm pl}$. In particular this applies to the reweighted core metrics of
\sect{sub:core}. The original graph excludes $K_{|V(H)|}$, since a model
of this clique is a model of $H$ after ignoring unwanted adjacencies.
Its metric therefore has uniform padding, and this metric is unchanged
by the completion. Apply Theorem~\ref{thm:assembly} to obtain
\eqref{eq:height} with a factor $c_H>0$ independent of $G$, its edge
lengths and $h$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:height}]
Theorem~\ref{thm:planar} supplies the hypothesis of
Theorem~\ref{thm:reduction}.
\end{proof}

\section{Graph families and repeated clique sums}\label{sec:families}

For a family $\mathcal F$ of finite simple graphs, let
$c_1(\mathcal F)$ be the supremum of the least $L_1$ distortions over all
positive weightings of graphs of the family, treating connected components
separately.

\begin{corollary}\label{cor:family}
For any such family,
\[
 c_1(\mathcal F)<\infty\quad\Longleftrightarrow\quad
 \text{the graphs of }\mathcal F\text{ exclude some fixed complete minor}.
\]
Consequently, finiteness of $c_1$ persists under any finite number of
clique sums, with a uniform bound independent of the number of sums.
\end{corollary}

\begin{proof}
The implication from minor exclusion follows from Theorem~\ref{thm:gnrs}. We
include the necessity argument following \cite[Theorem 1.8]{LS} to
clarify the quantifier over weightings.

Suppose there is a uniform distortion bound but the graphs have arbitrarily
large clique minors. Every finite metric $d_0$ on $n\ge2$ points is a limit
of restrictions of positively weighted graph metrics from this family.
Take $n$ branch sets of a clique minor in one component of one graph.
Put length $\epsilon>0$ on the edges of a spanning tree in each branch set
and length $d_0(i,j)$ on one chosen edge between sets $i,j$. Give all other
edges length greater than twice the diameter of $d_0$. Between chosen
representatives the limits as $\epsilon\downarrow0$ are exactly $d_0$,
by the triangle inequality and the routes through the trees. Every finite
$L_1$ distance is a finite cut distance. Indeed for functions $f_i$ use
the weight
\[
        \int\big(\min_{i\in S} f_i-\max_{j\notin S} f_j\big)_+
\]
for each nontrivial $S$. The integrand is bounded by the absolute difference
of any pair across the cut. At each point the threshold intervals partition
the gap of each pair. Normalize the embeddings to be nonexpanding with
one common lower factor $c>0$, taking a little slack if necessary.
Each nontrivial cut weight on the representatives is bounded by their
diameter. Compactness thus supplies a cut distance between $c d_0$ and
$d_0$ for every $d_0$.

This is impossible. For arbitrarily large $n$ there are simple graphs
of degree at most 64 with at least $|S|/4$ edges leaving every set of
size $|S|\le n/2$. Indeed take 32 independent uniform permutations on
$n$ vertices, put an undirected edge from each vertex to each image,
and drop loops and repetitions. For $1\le s\le n/2$ failure implies
all images of some $s$-set are inside it and some $\lfloor s/4\rfloor$
further points. With $x=n/s$, the union bound is at most
\[
      \left[e x(4ex)^{1/4}\left(\frac{5}{4x}\right)^{32}\right]^s
\]
by the binomial bound and sampling without replacement. The bracket
decreases for $x\ge2$ and is below $1/4$ at two. Sum over $s$.
The resulting graphs are connected. For any cut distance $D$ on one
of them,
\[
       \sum_{\{x,y\}\subseteq V,\ x\ne y}D(x,y)
          \le 4n\sum_{\{x,y\}\in E}D(x,y)
\]
by applying expansion to the smaller side of each cut. If $d_0$ is
unit-edge graph distance and $D\le d_0$, the right hand side is
$O(n^2)$. Yet the mean of $d_0$ tends to infinity since every fixed
radius ball has bounded size. This contradicts $D\ge c d_0$.

In a clique sum two pieces are identified along equal-sized cliques,
possibly deleting some of the joining edges. Restore all such edges.
A complete minor localizes to a single piece. Indeed, branch sets
avoiding the common clique all lie on the same side since they are
pairwise adjacent. Restrict the model to that side, choosing either
side if all branch sets meet the clique. Any excursion of a branch set
into the other side can be replaced by a clique edge, and any adjacency
lost in the restriction is restored by the clique on the distinct
representatives of the two branch sets. Induction through the sums
preserves exclusion of the same clique. Apply Theorem~\ref{thm:gnrs}
once to this entire family.
\end{proof}

\section{Formalization in Lean}\label{sec:lean}

Theorem~\ref{thm:gnrs} is formalized in Lean~4 with Mathlib. The
file \texttt{GNRSTheorem.lean} contains the final theorem
\texttt{GNRS.gnrs}. Its statement, with no hypotheses, is the
proposition \texttt{GNRS.Problem.Conjecture}. Lean reports that it depends only on
three standard axioms: \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The formal statement chooses the constant after
the excluded graph and before the host graph and its edge lengths.
Minors are given by branch sets, distances are infima over walks, and the
target is a finite real $\ell_1$ space, represented by \texttt{PiLp} with exponent one.
The stronger Theorem~\ref{thm:height} is \texttt{GNRS.prescribed\_heights} in
\texttt{GNRSHeightTheorem.lean}, for every finite excluded graph and one component at a time.
The version of Theorem~\ref{thm:gnrs} for proper minor-closed classes, with edges of length
zero allowed, is \texttt{GNRS.Family.gnrs\_family} in \texttt{GNRSFamily.lean}. Its proof adds
a small length to every edge instead of contracting, and at most doubles the constant.
The Lean files and this article are available at
\url{https://github.com/akim330/gnrs}.

\subsection*{The same argument}
The formal proof follows Sections~\ref{sec:radial}--\ref{sec:surface}
and the dependencies in Figure~\ref{fig:proof}. As here, prescribed
heights come first and $h=0$ is used only at the end. The main correspondences are as follows,
with the prefix \texttt{GNRS} omitted from the names.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.40\linewidth}p{.55\linewidth}@{}}
\hline
Statement here & Lean \\ \hline
Property $\HC(c)$ & \texttt{Problem.Prescribed}\\
Whole-ball comparison \eqref{eq:comparison} & \texttt{Column.Run.comparison}\\
Radial law, Lemma~\ref{lem:radial} & \texttt{Column.radialLaw\_six}\\
Suffix criterion, Lemma~\ref{lem:suffix} & \texttt{Trace.PlanarRadial.suffixInput}\\
Record count, Lemma~\ref{lem:count} & \texttt{RecordBlocks.pointwise\_record\_bound}\\
Loss of length, Lemma~\ref{lem:loss} & \texttt{Changing.Setup.loss}\\
Signed potential, Lemma~\ref{lem:potential} & \texttt{Trace.Network.potential}\\
Transfer, Lemma~\ref{lem:transfer} & \texttt{Changing.Picked.local\_law}\\
Planar heights, Theorem~\ref{thm:planar} & \texttt{Problem.planar\_height}\\
Submodular extension, Lemma~\ref{lem:lift} & \texttt{Assembly.Law.Below.lift}\\
Assembly, Theorem~\ref{thm:assembly} & \texttt{Assembly.assembly}\\
Bounded treewidth, Theorem~\ref{thm:width} & \texttt{Extend.widthTheorem}\\
Terminal extension, Lemma~\ref{lem:extend} & \texttt{Extend.of\_width}\\
Localization, Lemma~\ref{lem:loc} & \texttt{Extend.localize}\\
One vortex, Lemma~\ref{lem:sphere} & \texttt{Vortex.sphere}\\
Surface reduction, Proposition~\ref{prop:surface} & \texttt{Vortex.Core.height}\\
Final combination, \sect{sub:gmst} & \texttt{Problem.StructureAt.uniform}\\ \hline
\end{tabular}
\end{center}

\smallskip
Some constants differ, and Lebesgue measure on thresholds is often replaced by a
finite sum. The suffix criterion is stated for graphs whose edges are tight for $U$,
the only case used here. In the treewidth argument the pointwise gluing of
\sect{sub:resample} is expressed by couplings of finite laws.

\subsection*{Differences in the inputs}
Where this article cites a theorem, Lean proves a version sufficient for the argument.
\begin{enumerate}
\item \emph{Graph minor structure.} \sect{sub:gmst} cites the
structure theorem. Lean proves a weaker form in which, after a bounded number of vertices are deleted
from a piece, each remaining component is a subgraph of a
connected core with bounded parameters. The proof starts from a
grid and a flat wall and then performs surgeries on a cellular drawing, by
an induction on a single weight. It draws on the methods of Kawarabayashi,
Thomas and Wollan~\cite{KTW}. This part of the formal proof has no
counterpart in this article.
\item \emph{Planar graphs.} The formal planar theorem concerns graphs with neither
$K_5$ nor $K_{3,3}$ as a minor. The column construction of~\cite{OP} and its separation
estimate are proved for this class. The order of the columns is obtained from the excluded
minors by induction instead of from a drawing.
\item \emph{Padding and covers.} Lean proves \eqref{eq:padding}
and the cover used in \sect{sub:markers} by the chopping method of Klein, Plotkin and
Rao~\cite{KPR}, with weaker constants.
\item \emph{Steiner points and cliques in cores.} A form of the terminal contraction
cited in the proof of Lemma~\ref{lem:sphere} is proved in Lean. The result of Joret and Wood
is not used. Reweighting a core along the deleted geodesics bounds its clique minors.
\item \emph{Surfaces.} Cores are described by combinatorial maps with an Euler count.
They are connected and cellular by definition. The passage from
an arbitrary embedding to a cellular one and the disconnected
case in \sect{sec:surface} are therefore not formalized. The formal structure theorem supplies
cores already in the required form.
\end{enumerate}

Corollary~\ref{cor:family} and Appendix~\ref{app:probes} are not formalized.

\appendix

\section{Checking the planar comparison}\label{app:charts}

This appendix identifies the inputs in \sect{sub:chart} and proves
\eqref{eq:comparison}. The section names below are those of the
planar preprint~\cite{OP}. File and line references point to the
linked revision of its \texttt{build/sections} directory. A copy of
that directory accompanies this article under
\texttt{Research/Sources/OpenAI-Planar}.

\begin{enumerate}
\item In \emph{Columns and thin bands}, the lemma on realization
and shortest paths and the proposition on planar column models
give the metric statement. The proof uses a shortest-path tree
from the chosen root, so its root paths are ascending
(\sfile{geometry} 13--145).
\item In \emph{Threshold sets and local coordinates}, the lemmas on
vertical control and component refinement give the nesting and
measurability statements (\sfile{sets} 56--91, 112--190). In
particular a switch between two columns is active somewhere exactly
when it is active at its greatest switching height.
\item In \emph{Preserving charts and assembling the embedding}, the
final sum over $m$ schedules gives $\beta_*=pb/(8m)$ in the notation
of that preprint (\sfile{assembly} 224--269). Each active component
in A contributes one cut. Each label in B contributes one cut.
Our normalization gives each system weight $1/2$.
\end{enumerate}

For the rest of this appendix we follow the preprint's letters
for its numerical constants. In particular $R$ is a fixed number,
$s$ is a scale and $P$ is the field in a chart.

\subsection{The last common coordinates}
Assume at least two columns and fix the execution and system. The label
space $\Omega$ is the real line with Lebesgue measure times a sequence
of independent fair signs. A chart identifier specifies the coordinate
functions and the field on its current region. Initially there is one
chart, with zero field. Recording a winning spatial formula keeps the
old coordinates. Recording a height-only formula changes coordinates
and resets the field to zero, an operation called \emph{rebasing}.

In system $i$ with band width $a_i$, \sfile{scale-setup} 30--60 gives
$D=10^{-3}$, $R=10^{-8}$, $g=10^{-14}$, $K=100$,
$\lambda=10^{-22}$ and $\kappa_i=a_i/10^6$. The scale ratio
$Q$ exceeds $2000/R$. All displacements below use original units.
A height branch $\psi$ in
the actual field orientation changes coordinates via
\[
   Z_1=\phi_{\sigma_0}^{-1}(Z_0),\qquad
   \phi_\sigma(t)=t+\sigma\kappa_i\psi(t).
\]
The new chart uses a fresh sign and has zero field. The equality of
comparisons under this rule holds for each label including threshold ties. These
are exactly the rules of \sfile{sets} 20--50, 56--91, 103--148,
\sfile{scale-setup} 52--60 and 111--138. In particular the assignment of charts
and winning branches is independent of the label functions' evaluated signs.

Here is the measure calculation behind property~2. The new coordinate
$Z_1$ has Lebesgue measure since the mean of the two lengths
$\phi_\sigma(v)-\phi_\sigma(u)$ is $v-u$ on every interval $[u,v]$.
The fresh sign restores the product distribution. For a fixed point,
a field update changes the activity indicator by a function of finite
integral in absolute value. Its signed integral is zero, since the
two signed changes in threshold cancel. Rebasing leaves the indicator
unchanged. Thus the signed integral of the difference of the two
endpoint indicators on a vertical segment is its initial height
increment. Nesting makes this the measure of changing labels on an
ascending segment, without subtracting two infinite masses.

Take $B=B_X(x,r)$, $r>0$, allowing any center in $X$. Call a step of scale $s\ge
10r$ coarse. If some coarse step first puts different points of $B$ in different
identifiers, take the comparison \emph{after that step's field update, in the
common old variables before any rebasing}. Otherwise take it at the end of all
coarse steps. This includes the initial chart if there were none. At comparison
the unrefined memberships on the ball are
\[
     Z_0<T_{\sigma_0}(v),\qquad T_\sigma(v)=\bar h(v)+\sigma\kappa_i P(v).
\]
The comparison variables are common even when different formulas won in the step.
For each $v\in B$ the geodesic from $x$ to $v$ stays in $B$, and
\begin{equation}\label{eq:old}
     |\kappa_i P(v)-\kappa_i P(x)|\le 10^{-4} d(x,v).
\end{equation}
To verify \eqref{eq:old}, recorded fields in each old band have vertical slope at
most five, with exact compatibility at switches. Ordered fields have form
$s+\lambda u$ with slope at most $4+\lambda K$ (\sfile{ordered} 385--406). The
interpolation is 1-Lipschitz on its band (\sfile{interpolation} 21--41,
222--234). In the main clip the updating cell uses a single old orientation. Its
proposal is clamped against the old value, agrees with that value after clamping
at frontiers and height seams, and respects switches (\sfile{main-packing}
24--47, 78--137). For secondary clipping all groups intersecting this ball
operate in its old identifier there, with one comparison orientation. Spatial
branches have slopes at most four. On each proposal domain the clamped branch
extends by the old field, agreeing at its boundary. On a vertical segment
intersecting such a boundary the Lipschitz bound follows by comparing at a
boundary point between any interior and exterior points. This also handles
disconnected intersections. Finite maxima and minima preserve the bound
(\sfile{secondary} 24--35, 63--87, 89--140). The only higher slopes are the
height shields $3/(0.09a_i)$, where $a_i$ denotes the corresponding band width.
Since $\kappa_i=a_i/10^6$, their product is $1/30000$. Converting back from
comparison orientation adds a constant or negates the field, preserving the slope
estimate. Thus summing along the finite vertical and switch path proves
\eqref{eq:old} across any number of winning formulas. The same calculation bounds
each increasing $\phi_\sigma$ by Lipschitz constant $1+1/30000<2$.

There are three updates to check below. Main clipping in A and
secondary clipping in B compare the old field with local proposals
and record the winning formulas. An ordered increment in B changes
the field inside an existing chart.
\subsubsection*{Displacement after the comparison}

If $B$ has split, no subsequent coarse clipping in this system can act anywhere
on it. A main cell touching it would need the entire closed $s$-neighborhood in
one chart. A secondary proposal touching it would need an eligible seed within
$Rs$ of the touching point and hence a single chart on the seed's $5s$-ball. Both
neighborhoods contain $B$, since $2r\le s/5$ and $R=10^{-8}$. See
\sfile{main-packing} 33--39, 236--243, 300--314, \sfile{scale-setup} 97--100, and
\sfile{secondary} 54--66. The other modes do not change identifiers. Hence the
split persists through coarse scales, by induction, and each $v\in B$ has
distance at most $2r$ to the complement of its identifier region. In particular
no post-comparison coarse rebase occurs, apart from recording the split itself.

For a remaining coarse ordered increment the change at $v$ in actual field units is bounded by
\[
     10\lambda s\min(1,2r/s)\le 20\lambda r.
\]
At most one such increment is nonzero there. The transverse field remains fixed
in original units for that identifier, and the support intervals
$0.005Rs<|t_s(v)|<10s$ for its fixed transverse value are disjoint by $Q>2000/R$.
This uses \sfile{secondary} 175--222, \sfile{ordered} 400--406 and
\sfile{assembly} 187--197. The no-split comparison has no remaining coarse steps.

At any finer step of scale $s$, in the coordinates immediately preceding that
step's recording or rebasing, the threshold changes at $v$ by at most $4\kappa_i
s$. In field units the bounds are $1+10D$ in the main case, $0.051R+5(R+10g)$ in
the secondary case and $10\lambda$ for an increment, all in scale units. The
secondary bound comes from the shallow branch in the minimum and comparison with
the seed field. Maximizing over groups costs nothing additional. See
\sfile{main-packing} 131--137, \sfile{secondary} 108--112, 136--140, 203--221,
and \sfile{scale-setup} 30--60.

Fix a point and a label. Compose the increasing maps $\phi$ in reverse order of
traversal, taking a threshold in the current variables back through all previous
rebases since comparison, using the actual signs of this label at the rebases. In
functional notation the first rebase is the outermost function. The resulting map
$\Phi$ satisfies $Z_0=\Phi(Z_{\rm current})$. For any update in the current
variables, a threshold displacement $\Delta$ costs at most
$\operatorname{Lip}(\Phi)|\Delta|$ in comparison variables. Recording a new
height branch does not add a displacement, because $\phi(\bar h)$ equals its threshold
just before rebasing. It multiplies the bound for \emph{future} displacements by
at most two. This pointwise calculation requires no conditional distribution for
a later sign. The comparison itself may incur the initial factor two in future
estimates if the split had a height winner.

Consequently the final membership at every $v$ can be tested against $Z_0$ with a
threshold differing from $T_{\sigma_0}(v)$ by at most
\begin{equation}\label{eq:displacement}
   40\kappa_i\lambda r+8\kappa_i\sum_{j\ge1}2^{j-1}s_j
   \le \kappa_i\left(40\lambda+\frac{80}{1-2/Q}\right)r<r/100 .
\end{equation}
Here $s_1<10r$, $s_{j+1}\le s_j/Q$, $Q\ge4$, $\lambda=10^{-22}$ and $\kappa_i\le
10^{-6}$. The final comparison threshold can depend on the label through later
signs, but \eqref{eq:displacement} holds pointwise and uniformly for all labels
and points. This proves the second bound in \eqref{eq:comparison}.

\section{A limitation of fixed scalar probes}\label{app:probes}

One might test a bounded number of fixed contractions, or a common random
contraction, hoping to see substantial variation on every geodesic window. Even
along geodesics on planar graphs that variation can be arbitrarily small on
average, uniformly over the contraction.

Start with one designated edge of length one. In each of $N$ rounds replace
each designated edge of length $l$ by $m+1$ two-edge parallel paths with
lengths $l/2,l/2$. Link consecutive midpoints $z_0,\ldots,z_m$ by edges of
length $l/m$. Designate just the new length-$l/2$ spokes for the next round.
Draw the midpoint path across the parallel paths in their order and use narrow
neighborhoods of the spokes for later substitutions. Each replacement preserves
distances on old vertices. The two old ends are at distance $l$ in the
replacement and the midpoint path is a geodesic. Any excursion to a pole
between midpoints costs at least $l$ on the two end spokes alone. These
geodesics persist through later rounds.

Choose a uniform round, a uniform replacement at that round, and its midpoint
path. For every real contraction $f$ the expected oscillation on that path
divided by its length is at most
\[
                       \sqrt{(m+1)/N}+2/m .
\]
To see this, start at the first edge and descend by a uniform spoke at each
replacement. The next edge is uniform at its depth since branching is constant.
For edge endpoints $x,y$ put $u=(f(x)+f(y))/2$. The conditional mean square of
the next normalized slope minus the square of the old normalized slope is
\[
                   \frac{4}{m+1}\sum_{j=0}^m
                                    \frac{(f(z_j)-u)^2}{l^2}.
\]
Each squared normalized slope is at most one. Average over rounds and
telescope. The expected square of the largest normalized midpoint deviation is
at most $(m+1)/(4N)$. The triangle inequality and Cauchy--Schwarz give the
claim, allowing the last $2/m$ for points in edge interiors. Take $N=m^3$ and
let $m$ grow. Summing individual estimates also defeats a bounded number of
probes.

A probe useful for the present window need not work on any smaller window. The
count in \sect{sub:records} uses transfer at the \emph{same} scale to a nearby, much smaller
demand. The price of many intervening scales is controlled by the block
restriction in \eqref{eq:available}.

\end{document}